\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\newcommand{\versiondate}{December 23, 2026}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A sharp Schanuel inequality for Drinfeld modules of every rank (Version 3.1)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3.1, \versiondate},
  pdfkeywords={Drinfeld modules, Schanuel's conjecture, algebraic independence, periods and quasi-periods, Anderson generating functions, Kummer theory, Drinfeld modular function}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem*{citedthm}{Theorem A of \cite{Bak26a}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}

\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\overline{k}}
\newcommand{\Tate}{\mathbb{T}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Aff}{\mathbb{A}}

\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\OT}{\mathcal{O}_T}
\newcommand{\KT}{K_T}
\newcommand{\QT}{Q_T}
\newcommand{\OmT}{\Omega_T}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\cV}{\mathcal{V}}

\newcommand{\fg}{\mathfrak{g}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bY}{\mathbf{Y}}
\newcommand{\pit}{\widetilde{\pi}}
\newcommand{\eC}{e_C}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\rk}{rank}

\title[A sharp Schanuel inequality for Drinfeld modules of every rank]{A sharp
Schanuel inequality for Drinfeld\\ modules of every rank}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}


\begin{document}

\begin{abstract}
Let $\phi$ be a Drinfeld $\Fq[T]$-module of rank $r\ge1$ over the algebraic
closure $\kbar$ of $k=\Fq(\theta)$, with exponential $e_\phi$, period lattice
$\Lambda_\phi$, and endomorphism field $E_\phi$ of degree $s$ over $k$, and let
$\cP_\phi$ be the field generated over $\kbar$ by its periods and
quasi-periods.  We prove that for all $u_1,\dots,u_n$ in $\Ci$,
\[
  \trdeg_k k\bigl(\cP_\phi,u_1,\dots,u_n,e_\phi(u_1),\dots,e_\phi(u_n)\bigr)
  \ \ge\ \frac{r^2}{s}+\dim_{E_\phi}\frac{k\Lambda_\phi+\sum_iE_\phi u_i}
  {k\Lambda_\phi},
\]
that the bound is sharp for every possible overlap of the $u_i$ with the
rational period space $k\Lambda_\phi$, that the second term is multiplied by
$r$ when the quasi-logarithms of the $u_i$ are adjoined, and that
$\trdeg_kk(u,e_\phi(u))\ge\dim_{E_\phi}\sum_iE_\phi u_i$.  The arguments may
be transcendental and $E_\phi/k$ may be inseparable.  In rank one the unframed
inequality is Denis's conjecture for the Carlitz module in Pellarin's form,
proved in earlier work.  In every rank we prove that the iterated values of the exponential and of the
quasi-periodic functions at algebraic points linearly independent over
$E_\phi$ form an algebraically
independent family over the algebraic closure of the field generated by the
logarithms of algebraic points and their quasi-logarithms.  For two or more
Drinfeld modules, the shared Carlitz period makes the pure sum
$\sum_ir_i^2/s_i$ too large.  After restriction of the coefficient ring, a purely inseparable
power map can identify logarithm directions.
We prove a sharp bound
with pure term $g_*$, the dimension of the Zariski closure of the joint
$T$-adic Galois image.  For a nonempty family of pairwise non-isogenous
modules without extra endomorphisms, $g_*=1+\sum_i(r_i^2-1)$.  The proofs compute the transcendence degree of the
Anderson generating functions of arbitrary arguments by Kummer theory at the
prime $T$, over finitely generated fields, and pass from functions to numbers
by the Frobenius incidence formula.  We also prove the rank-two
statements with the quasi-logarithms in projected form and, by the same method and Pink's open
image theorem, a modular Schanuel inequality and a modular
Lindemann--Weierstrass statement for the Drinfeld modular function $j$ and its
Hasse derivatives on nonempty tuples of free points.
\end{abstract}

\maketitle

\begin{center}
\small Version 3.1 (\versiondate)
\end{center}
\enlargethispage{-\baselineskip}

\section{Introduction}
\label{sec:intro}

\subsection{Setting}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$, $k=\Fq(\theta)$ and
$\ki=\Fq((1/\theta))$, and let $\Ci$ be the completion of an algebraic closure
of $\ki$.  We write $\kbar$ for the algebraic closure of $k$ in $\Ci$ and
$\tau$ for the $q$-th power map.  A Drinfeld $A$-module $\phi$ of rank $r\ge1$
over $\kbar$, with characteristic map $T\mapsto\theta$, is given by
\[
  \phi_T=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r,\qquad
  \kappa_1,\dots,\kappa_r\in\kbar,\quad \kappa_r\ne0 .
\]
Its exponential $e_\phi$ is an entire $\Fq$-linear function with
$e_\phi(\theta z)=\phi_T(e_\phi(z))$ and $e_\phi'=1$, and its kernel
$\Lambda_\phi$ is a discrete $A$-lattice of rank $r$ in $\Ci$
\cite[(2.1)--(2.6)]{Gek88}.  An endomorphism $b$ of $\phi$ acts on $\Ci$ through its
differential $db$, the constant coefficient of the additive polynomial $b$;
we write
\[
  E_\phi=\Frac\bigl(d\End_{\kbar}(\phi)\bigr)\subset\kbar,\qquad
  s=s_\phi=[E_\phi:k],\qquad h=h_\phi=r/s .
\]
For $1\le j<r$ the function
\[
  F_{\phi,j}(z)=\sum_{m\ge0}\theta^m e_\phi\bigl(z/\theta^{m+1}\bigr)^{q^j}
\]
is the entire quasi-periodic function of the biderivation $T\mapsto\tau^j$:
it is $\Fq$-linear, has no linear term, and satisfies
$F_{\phi,j}(\theta z)-\theta F_{\phi,j}(z)=e_\phi(z)^{q^j}$
\cite[(2.1)--(2.2), Remark~2.7(iii) and Example~2.8]{Gek89},
\cite[\S3, p.~243]{Yu90}.
Let
\[
 \cP_\phi=\kbar(\Lambda_\phi)
   \bigl(F_{\phi,j}(\lambda):\lambda\in\Lambda_\phi,\ 1\le j<r\bigr)
\]
be the field of periods and quasi-periods.  For $u=(u_1,\dots,u_n)\in\Ci^n$
put
\[
  \ell_\phi(u)=\dim_{E_\phi}\sum_iE_\phi u_i,\qquad
  d_\phi(u)=\dim_{E_\phi}\frac{k\Lambda_\phi+\sum_iE_\phi u_i}{k\Lambda_\phi}.
\]
Here $k\Lambda_\phi$ is the $k$-vector space spanned by the periods; it is an
$E_\phi$-vector space of dimension $h$.

Throughout, a list of quasi-periods or quasi-logarithms indexed by
$1\le j<r$ is appended to the other generators. For $r=1$ this list
is empty. We fix a fundamental Carlitz period $\pit$, so
$\Lambda_C=A\pit$.

\subsection{Drinfeld modules of every rank}

\begin{introthm}
\label{thm:A}
Let $\phi$ be a Drinfeld $A$-module of rank $r\ge1$ over $\kbar$, let
$n\ge0$, and let $u_1,\dots,u_n\in\Ci$ be arbitrary.  Write $e=e_\phi$,
$F_j=F_{\phi,j}$, $s=s_\phi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\trdeg_{\kbar}\cP_\phi=r^2/s$.
\item $\trdeg_kk\bigl(u,e(u)\bigr)\ge\ell_\phi(u)$ and
$\trdeg_k k\bigl(u,e(u)\bigr)
 \bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)\ge r\,\ell_\phi(u)$.
\item $\trdeg_k k\bigl(\cP_\phi,u,e(u)\bigr)\ge r^2/s+d_\phi(u)$.
\item $\trdeg_k k\bigl(\cP_\phi,u,e(u)\bigr)
 \bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)\ge r^2/s+r\,d_\phi(u)$.
\end{enumerate}
In particular, if $u_1,\dots,u_n$ are linearly independent over $E_\phi$, then
$\trdeg_kk(\cP_\phi,u,e(u))\ge r^2/s+\max(0,n-r/s)$, and if they are linearly
independent over $E_\phi$ modulo $k\Lambda_\phi$, then
$\trdeg_kk(\cP_\phi,u,e(u))\ge r^2/s+n$.  The bounds in \textup{(iii)} and
\textup{(iv)} are sharp: for every $n$ and every $c$ with
$0\le c\le\min(n,r/s)$ there are $u_1,\dots,u_n$, linearly independent over
$E_\phi$ with $\dim_{E_\phi}(k\Lambda_\phi\cap\sum_iE_\phi u_i)=c$, for which
both are equalities.
\end{introthm}

The correction term $d_\phi(u)$ cannot be replaced by $n$ under linear
independence over $E_\phi$ alone: for one nonzero period $u_1=\lambda$ the
field $k(\cP_\phi,u_1,e(u_1))$ is $k(\cP_\phi)$.  The independence in (ii)
is independence for the action of the endomorphisms on $\Ci$ through their
differentials; independence of the $u_i$ as points of the module is a
different condition and is not sufficient (Remark~\ref{rem:module-points}).
There is no hypothesis on the arithmetic nature of the $u_i$, and no
separability hypothesis on $E_\phi/k$.  Theorem~\ref{thm:A}(ii) is part of an
exact formula: if the $u_i$ are linearly independent over $E_\phi$, then
$\trdeg_kk(u,e(u),F_j(u_i))=rn+p$, where $p\ge0$ is the local dimension of an
analytic incidence set (Theorem~\ref{thm:exact}).

For $r=1$ every $\phi$ is isomorphic over $\kbar$ to the Carlitz module, and
Theorem~\ref{thm:A}(ii) is Denis's conjecture for the Carlitz module in the
form stated by Pellarin \cite[Conjecture~2.1, p.~849]{Pel17}, which we proved in
\cite[Theorem~1]{Bak26a};
parts (iii) and (iv) follow from it in rank one
(Section~\ref{subsec:rank-one}).  In rank $r\ge2$,
Theorem~\ref{thm:A} treats arbitrary arguments, with the bounds both
with and without the period field.

\subsection{Rank two}

For a Drinfeld module of rank two the field $\cP_\phi$ is generated by two
periods $\omega_1,\omega_2$ and their values under $F=F_{\phi,1}$, and
$s\in\{1,2\}$.  For a finite tuple $U$ in $\Ci$ and a subtuple $S\subseteq U$
write $r_U=\dim_{E_\phi}\langle U\rangle_{E_\phi}$ and
\[
  T(U;S)=\trdeg_kk\bigl(U,e_\phi(U),F(S)\bigr),
\]
where $e_\phi(U)$ and $F(S)$ denote the tuples of values.

\begin{introthm}
\label{thm:B}
Let $\phi$ be a Drinfeld $A$-module of rank two over $\kbar$, with $s=s_\phi$.
For every finite tuple $U$ in $\Ci$ there is an integer $p_U\ge0$, the local
dimension of an analytic incidence set \textup{(}Section~\ref{subsec:rank-two}\textup{)},
such that for every subtuple $S\subseteq U$
\[
  r_U+r_S+p_U\ \le\ T(U;S)\ \le\ r_U+r_S+\trdeg_kk\bigl(e_\phi(U)\bigr),
  \qquad T(U;U)=2r_U+p_U .
\]
Consequently, for $u=(u_1,\dots,u_n)$ with $b=d_\phi(u)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\trdeg_kk(\cP_\phi,u,e_\phi(u))\ge4/s+b$, and
$\trdeg_kk(\cP_\phi,u,e_\phi(u),F(u))=4/s+2b+p$ for an integer $p\ge0$;
\item if $J\subseteq\{1,\dots,n\}$ and
$b_J=\dim_{E_\phi}\bigl(k\Lambda_\phi+\sum_{j\in J}E_\phi u_j\bigr)/k\Lambda_\phi$,
then $\trdeg_kk(\cP_\phi,u,e_\phi(u),F(u_j):j\in J)\ge4/s+b+b_J$;
\item if $u_1,\dots,u_n$ are linearly independent over $E_\phi$, then
\begin{gather*}
  \trdeg_kk(u,e_\phi(u))\ge n,\qquad
  \trdeg_kk(u,e_\phi(u),F(u))\ge2n,\\
  \trdeg_kk(\cP_\phi,u,e_\phi(u))\ge 4/s+\max\bigl(0,n-2/s\bigr).
\end{gather*}
\end{enumerate}
\end{introthm}

\subsection{Iterated values}

Let $\cH_\phi=\{w\in\Ci:e_\phi(w)\in\kbar\}$, the space of logarithms of
algebraic points. It contains $k\Lambda_\phi$. Let $B_\phi$ be the
algebraic closure in $\Ci$ of
$\kbar(\cH_\phi)(F_{\phi,j}(w):w\in\cH_\phi,\ 1\le j<r)$.
It contains $\cP_\phi$.

\begin{introthm}
\label{thm:C}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\kbar$, and let
$a_1,\dots,a_n\in\kbar$ be linearly independent over $E_\phi$.  Form the
rooted trees with roots $a_1,\dots,a_n$ in which every vertex $x$ has the $r$
children $e_\phi(x),F_{\phi,1}(x),\dots,F_{\phi,r-1}(x)$.  Then the values at
all vertices other than the roots, at all finite depths, are algebraically
independent over $B_\phi$, in particular over $\cP_\phi$.
\end{introthm}

For the Carlitz module the tree with root $1$ is the chain $1$, $\eC(1)$,
$\eC(\eC(1))$, \dots.  The algebraic independence of its first two values
after the root over $k$ was proved in \cite[Corollary~1]{Bak26a}, and
the arbitrary-argument inequality in \cite[Theorem~1]{Bak26a} supplies
the rank-one estimate for iteration. Todorov studied a first layer of
Carlitz values at independent algebraic arguments over the Carlitz
period field \cite[Theorems~4--5]{Tod26}.  Theorem~\ref{thm:C} gives
algebraic independence over $B_\phi$ of the values of all nonempty
compositions of the exponential and quasi-periodic functions evaluated at
$a_1,\ldots,a_n$.

\subsection{Families}

Let $\phi_1,\dots,\phi_n$ be Drinfeld $A$-modules over $\kbar$ of ranks
$r_1,\dots,r_n$, and let $\cP$ be the compositum of the fields
$\cP_{\phi_i}$.  Let $K_0\subset\kbar$ be a finite extension of $k$ over which
the $\phi_i$ and all their endomorphisms are defined, and let
\[
  \rho_T\colon\Gal(K_0^{\rm sep}/K_0)\longrightarrow
  \prod_i\GL_{r_i}\bigl(\Fq((t))\bigr)
\]
be the representation on the $T$-adic Tate modules, written in bases of the
period lattices.  Let $g_*$ be the dimension of the Zariski closure of its
image; it does not change under finite extensions of $K_0$.  The naive count
$\sum_ir_i^2/s_{\phi_i}$ for $\trdeg\cP$ is false for every family of at
least two modules, because the Carlitz period $\pit$ lies in
every $\cP_{\phi_i}$. Even after this correction, restriction along
$T=S^p$ followed by a $p$-th power comparison can identify logarithm
directions (Section~\ref{subsec:counter}).

\begin{introthm}
\label{thm:D}
With this notation, $\trdeg_{\kbar}\cP=g_*$. For every choice of
finite lists $u_{i\bullet}=(u_{ij})_{1\le j\le N_i}$ in $\Ci$,
$N_i\ge0$, we have
\[
  \trdeg_kk\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)\ \ge\ g_*+d_*,
\]
where $d_*$ is the number of independent logarithm directions defined in
Section~\ref{subsec:normalize}.  With the quasi-logarithms of the $u_{ij}$
adjoined the bound is $g_*+R_*$, where $R_*$ is defined there.  Both bounds are
sharp.  If every $E_{\phi_i}/k$ is separable and the $\phi_i$ are pairwise
non-isogenous, then $d_*=\sum_id_{\phi_i}(u_{i\bullet})$, where
$u_{i\bullet}$ is the tuple of arguments of $\phi_i$.
\end{introthm}

Here $d_*$ counts the arguments that stay independent modulo the rational
period spaces after each $\phi_i$ is replaced, by the normalization of
Lemma~\ref{lem:normal}, by a module with separable endomorphism
field, and isogenous modules are identified; $R_*$ weights each such argument
by the rank of the module that carries it (Definition~\ref{def:normal}).

\begin{introthm}
\label{thm:E}
If $n\ge1$, the modules $\phi_1,\dots,\phi_n$ are pairwise non-isogenous,
and $\End_{\kbar}(\phi_i)=A$ for every $i$, then $g_*=1+\sum_i(r_i^2-1)$.
Consequently $\trdeg_{\kbar}\cP=1+\sum_i(r_i^2-1)$, and for
every choice of finite lists $u_{i\bullet}=(u_{ij})_{1\le j\le N_i}$
in $\Ci$, $N_i\ge0$, we have
\[
  \trdeg_kk\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)\ \ge\
  1+\sum_i(r_i^2-1)+\sum_id_{\phi_i}(u_{i\bullet}).
\]
\end{introthm}

For the empty family the product is trivial, $g_*=0$, and the compositum
over $\kbar$ is $\kbar$.  The displayed determinant formula would give $1$ in
that case.

\subsection{The Drinfeld modular function}

Let $\Omega=\Ci\setminus\ki$ be the Drinfeld upper half-plane and $j$ the
Drinfeld modular function.  For $m\ge0$ let $\partial^{[m]}$ be the $m$-th Hasse
derivative in the variable $z\in\Omega$, and put
$J_m=s_0^{-m}\partial^{[m]}j$ with a fixed normalization $s_0\in\{1,-\pit\}$.
Call $z=(z_1,\dots,z_n)\in\Omega^n$ \emph{free} if no $z_i$ is quadratic over
$k$ (separable or not) and $z_i\ne\gamma z_l$ for $i\ne l$ and every
$\gamma\in\GL_2(k)$.

\begin{introthm}
\label{thm:F}
Let $n\ge1$ and let $z\in\Omega^n$ be free.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m_i\ge2$ be integers, and let $F(z)$ be any subtuple, of length $N$,
of the $3n$ numbers $j(z_i)$, $J_1(z_i)$, $J_{m_i}(z_i)$, together with $\pit$
or without it.
Then $\trdeg_kk(z,F(z))\ge N$.  More precisely, for every irreducible
variety $Z$ over $\kbar$ containing $(z,F(z))$, every local irreducible
component through $z$ of the analytic set
\[
  \cI_Z=\{w\in\Omega^n:(w,F(w))\in Z\}
\]
has dimension $\dim Z-N$.
\item If every $z_i$ is algebraic over $k$, then for any integers
$1\le a_i<b_i$ the $3n+1$ numbers $\pit$, $j(z_i)$, $J_{a_i}(z_i)$,
$J_{b_i}(z_i)$, $1\le i\le n$, are algebraically independent over $k$.
\end{enumerate}
\end{introthm}

In part (a), the length $N$ counts $\pit$ if selected, and the selected
subtuple may be empty.

Ordinary second derivatives cannot be used in characteristic two, where
$d^2/dz^2$ vanishes identically, and the freeness hypothesis cannot be
weakened to distinctness, since $j(z+1)=j(z)$.  As functions on $\Omega$,
the higher Hasse derivatives are algebraic over $j,J_1,J_2$
(Proposition~\ref{prop:jet}).

\subsection{The method}

The proofs have a functional half and a numerical half.  For $z\in\Ci$ let
$f_z(t)=\sum_{m\ge0}e_\phi(z/\theta^{m+1})t^m$ be the Anderson generating
function \cite[(3.4.1)]{CP12}.  Its Taylor coefficients at $t=0$ form a compatible
system of $T$-power division points of $e_\phi(z)$, so the Galois group of a
finitely generated field containing the data acts on them through the $T$-adic
Tate module and the Kummer cocycle of $e_\phi(z)$.  The open image theorem of
Pink \cite{Pin97} gives the linear part, and a Kummer argument at the prime
$T$ over finitely generated fields, with a Northcott finiteness statement in
place of heights over global fields, gives the translations; no continuity of
the Galois action for the $\infty$-adic topology is used.  The result
(Theorem~\ref{thm:F-rank}) is that the twisted generating functions
$f_z^{(1)},\dots,f_z^{(r)}$ of arbitrary arguments $z_1,\dots,z_b$ have
transcendence degree $r\dim_{E_\phi}\sum_iE_\phi z_i$ over $\Ci(t)$.  The
numerical half is the Frobenius incidence formula of \cite[Theorem~A]{Bak26a},
applied to the Frobenius system satisfied by $f_z^{(1)},\dots,f_z^{(r)}$ with
the marking $t=\theta$; the shift by one twist makes the system regular along
the backward orbit $\theta^{1/q^N}$, $N\ge0$.  The input specific to positive
characteristic is the genericity of this backward orbit
\cite[Section~3.1]{Bak26a}.
For families the linear part is replaced
by the Zariski closure of the joint image, computed through a descent lemma for
rational Frobenius systems over finitely generated fields
(Lemma~\ref{lem:descent}), and for the modular function the Galois action
is on the comparison matrices of a moving family of rank-two modules.

\subsection{Related work}
\label{subsec:related}

\emph{Rank one.}  Denis conjectured an analogue of Schanuel's conjecture for
the Carlitz exponential, for arguments algebraic over $\ki$ and with the derivatives of
the exponential in $\theta$ \cite[p.~76]{Den95}; see \cite[Conjecture~2.2 and the
remark after it, p.~850]{Pel17}. Pellarin stated the form without
derivatives for arbitrary arguments \cite[Conjecture~2.1, p.~849]{Pel17}; it is proved in
\cite[Theorem~1]{Bak26a},
where the earlier cases due to Wade, Yu, Thiery,
Papanikolas, Denis and Todorov are recorded.

\emph{Algebraic arguments.} Yu's theorem on nonzero logarithms of
algebraic points \cite[Theorem~5.1, p.~514]{Yu86} gives the
transcendence of nonzero periods and of $e_\phi(a)$ for
$0\ne a\in\kbar$. For Yu's sub-$t$-module theorem \cite{Yu97}
see \cite[Theorem~5.1.1]{BP01}. For a $t$-module over $\kbar$
and a logarithm of an algebraic point, the smallest $\Ci$-linear
subspace defined over $\kbar$, stable under the differential of
the $t$-action and containing the logarithm, is the Lie algebra
of a sub-$t$-module.

In the Drinfeld case, let $u_1,\ldots,u_m$ be $E_\phi$-linearly
independent with $e_\phi(u_i)\in\kbar$. For biderivations
$\delta_1,\ldots,\delta_d$ defined over $\kbar$ whose classes
modulo inner biderivations are $\Ci$-linearly independent,
$1$, the $u_i$ and the $F_{\delta_j}(u_i)$ are linearly
independent over $\kbar$ (Brownawell and Yu \cite{Bro01,Yu97},
as stated in \cite[Theorem~1.2.1]{CP11}).
For $E_\phi$-linearly independent $a_1,\ldots,a_n\in\kbar$,
Thiery proved $r\,\trdeg_k k(e_\phi(a_1),\ldots,e_\phi(a_n))\ge ns$
\cite[p.~2]{Thi95}.

Papanikolas developed the Tannakian method for $t$-motives
\cite[\S\S3--5 and Theorem~1.1.7]{Pap08} using the linear
independence criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04}, restated as \cite[Theorem~5.1.1]{Pap08}. In rank two, for odd characteristic and
without complex multiplication, Chang and Papanikolas proved
the period and logarithm results of
\cite[Theorems~1.1.1 and~1.2.4]{CP11}. Our references to \cite{CP12} use arXiv:1005.5120v2 throughout.
For all ranks see
\cite[Theorems~1.2.2 and~1.2.3]{CP12}, with Conrad's appendix.
Here the de Rham space is the quotient by \emph{strictly} inner
biderivations, and the basis is defined over $\kbar$.
For a Drinfeld module over $\kbar$ one has
$\trdeg_{\kbar}\cP_\phi=r^2/s$.  If logarithms of algebraic points are
linearly independent over $E_\phi$ modulo $k\Lambda_\phi$, adjoin to
them periods forming an $E_\phi$-basis of $k\Lambda_\phi$.  Apply
Theorem~1.2.3 of \cite{CP12} to the combined tuple with the de Rham
basis of \cite[\S3.1, (3.1.2)--(3.1.4)]{CP12}.  Its first coordinate
$u-e_\phi(u)$ differs from $u$ by an algebraic number.  The $r^2/s$
coordinates supplied by the chosen periods already account for the
full transcendence degree of $\cP_\phi$.  Thus the logarithms and
their quasi-logarithms are algebraically independent over $\cP_\phi$.
Theorem~\ref{thm:A}(i) recovers the period degree. For $m$
logarithms as in the preceding relative assertion, part~(iv)
gives transcendence degree at least $rm$ over $\cP_\phi$ by
the tower formula.
The endpoints are algebraic, so the $rm$ arguments and
quasi-logarithms give the reverse bound and are algebraically
independent over $\cP_\phi$. For $E_\phi$-independent logarithms
without the condition modulo periods, part~(ii) gives the same
independence over $\kbar$ by the same count. These proofs use
no Tannakian input. A separate application of the Tannakian
method by Chang, Papanikolas and Yu treats Carlitz zeta values
\cite[Theorem~1.2.1]{CPY11}.
When $s=r$, Thiery's theorem above already gives the lower bound for
the degree of the exponential values at independent algebraic arguments.
Theorem~\ref{thm:A} gives the full bounds for arbitrary arguments,
including the relative bounds over $\cP_\phi$.

For the projected degree in Theorem~\ref{thm:B}, the case
$e_\phi(U)\subseteq\kbar$ gives $T(U;S)=r_U+r_S$ by the rank-two
specialization of \cite[Theorem~1.2.3]{CP12}. Theorem~\ref{thm:B}
uses one incidence dimension for all subtuples of a given tuple $U$.

\emph{Galois images.}  The open image theorem for one Drinfeld module is due to
Pink \cite{Pin97} at finitely many places and to Pink and R\"utsche
\cite{PR09} adelically.  In generic characteristic, for a Drinfeld module $\phi$ over a
finitely generated field $K$ with $\End_{K^{\rm sep}}(\phi)=A$,
Pink proved openness of the adelic Kummer image for finitely
generated torsion-free $A$-submodules of $K$ under $\phi$
\cite[Theorem~1.6(c)]{Pin16}.
Pink's general theorem also treats points satisfying the independence
condition over the endomorphism ring after normalization
\cite[Proposition~4.3(c) and Theorem~6.7]{Pin16}.
Lemma~\ref{lem:kummer} gives the one-prime form used here. Pink's theorem
supplies the translation openness for a single module with separable
endomorphism field. Theorem~\ref{thm:joint-kummer} determines the joint
translation kernel after normalization, including the different
inseparability levels.

\emph{Functional rank and specialization.} For the period and
algebraic-exponential cases of Theorem~\ref{thm:F-rank}, compare the
functional rank calculations of Chang and Papanikolas
\cite[\S\S3.4, 4.2 and 5.1]{CP12}. The Carlitz functional independence
statement is in \cite[Proposition~5.2(b)]{Bak26a}.
Theorem~\ref{thm:F-rank} obtains the exact rank for arbitrary arguments
by using the affine translations. The incidence formula and its
Carlitz application appear in \cite[Theorems~A and~5.1]{Bak26a},
and the numerical degree for independent logarithms of algebraic points
is given by \cite[Theorem~1.2.3]{CP12}. Theorem~\ref{thm:exact} uses the
shifted system with its local incidence dimension in arbitrary rank.

\emph{Families.} For the direct sum of the $t$-motives of finitely
many Drinfeld modules over $\kbar$, Papanikolas's theorem
\cite[Theorem~1.1.7]{Pap08} gives the dimension of its motivic
Galois group as the transcendence degree of the compositum of
their period and quasi-period fields. First normalize the leading
coefficients as in \cite[\S3.3]{CP12}. Conjugating by a scalar
$a$ with $a^{q^r-1}=\kappa_r$ multiplies the periods by $a$
and their $j$-th quasi-periods by $a^{q^j}$, preserving the
field over $\kbar$. In the convention of \cite{Pap08}
the polynomial matrices have determinants
$c_i(t-\theta)^{s_i'}$ with $c_i\in\kbar^\times$, and their
direct sum has determinant $(\prod_i c_i)(t-\theta)^{\sum_i s_i'}$.
The rigid analytic trivializations, which have entire entries
and are invertible over the Tate algebra, likewise combine blockwise.
The identification of the specialized fields is
\cite[Proposition~3.4.7(c) and its proof]{CP12}, which also
explains the change to such a trivialization.
The same method has been applied to arithmetic gamma values, whose
$t$-motives have complex multiplication by constant field extensions,
taken together with Carlitz zeta values \cite[Theorem~4.2.2]{CPTY10},
and to the period symbols of CM fields and their applications to
CM abelian $t$-modules
\cite[Theorems~1.3.1, 1.3.3 and~1.5.1]{BCPW22}.
Theorem~\ref{thm:pure} identifies the functional and specialized
period degrees with the dimension $g_*$ of the Zariski closure of the
$T$-adic Galois image by a direct argument.  Closely related are Stalder's
identification of the arithmetic monodromy group
\cite[Theorem~1.2(a)]{Sta10} and Papanikolas's specialization theorem
\cite[Theorem~1.1.7]{Pap08}.

Chen and Gezmi\c{s} give a period degree formula for families of CM modules
of ranks at least two whose endomorphism fields are Galois over $k$ and
have pairwise intersection $k$
\cite[Theorems~1.3.1 and~4.2.4]{CG25}. For normalized families under their
torsion-field intersection hypothesis, Maurischat and Namoijam compute
the period and quasi-period degree, including the degree in
Theorem~\ref{thm:E} when the endomorphism rings are $A$
\cite[Hypothesis~6.1, Theorem~6.3 and Corollary~6.5]{MN26}.
For the image in Theorem~\ref{thm:E}, compare the adelic image theorem
of Duan and Fang for a pair of modules
\cite[Theorem~1.2]{DF26}.  Tubbs gives an earlier bound for scaled
arrays of arguments and exponential values of non-isogenous modules
\cite[Theorem~2]{Tub96}. Theorem~\ref{thm:D} gives sharp bounds with
the normalized counts $d_*$ and $R_*$, and Theorem~\ref{thm:E}
includes the contribution of arbitrary lists of arguments.
The inclusion $\pit\in\cP_\phi$ follows from the determinant
(Legendre) relation. See \cite[Corollary~6.4]{Gek89b} in rank two
after normalizing the leading coefficient to $-1$, and
\cite[(8.1.2), Proposition~8.2.1 and Corollary~8.2.3]{GP19}
for $r\ge2$ with constant coefficients. Rank one follows by
scaling the Carlitz module. Remark~\ref{rem:legendre} gives
the consequence used here.

For the pairing attributed to van der Heiden \cite{vdH04} and
its explicit construction, see
\cite[pp.~2--3, Remark~1.1 and Theorems~4.2--4.3]{Kat20}.
Write $\psi_T=\theta+(-1)^{r-1}\kappa_r\tau$. At each level
$T^a$, $a\ge1$, the alternating multilinear Galois-equivariant
pairing induces a surjection
\[
 \bigwedge\nolimits^r_{A/(T^a)}\phi[T^a]\longrightarrow\psi[T^a].
\]
Here $T^a$ is prime to the characteristic. Both modules are
free of rank one over $A/(T^a)$, so this is an isomorphism.
Compatibility in $a$ identifies the determinant character on
$T_T\phi$ with the character on $T_T\psi$.

\emph{The modular function.} In analogy with Nesterenko's theorem
\cite[Theorem~1]{Nes96}, Bosser and Pellarin conjectured that for every
$z\in\Omega$ at least three of $u(z),E(z),g_{\rm mod}(z),h_{\rm mod}(z)$
are algebraically independent over $k$
\cite[arXiv v3, p.~3]{Pel14}. Here the modular generators use
the lattice $\pit(A+Az)$ as in \cite{Bak26b}.
For non-quadratic $z\in\Omega$, \cite[Theorem~A(i)]{Bak26b}
gives transcendence degree at least five over $k$ for
$\pit,z,u(z),E(z),g_{\rm mod}(z),h_{\rm mod}(z)$. For algebraic
such $z$ this gives independence of the five entries other than $z$.
Bosser and Pellarin give differential identities for the quasi-modular
generators \cite[(2)]{BosPel08}.
The functional Ax--Schanuel theorem of Binyamini, Novikov and Saettone
\cite[Theorem~A and Remark~1.1]{BNS26} is in odd characteristic,
and its weakly special loci allow a $j$-coordinate to be fixed at
any constant. Theorem~\ref{thm:F} gives arithmetic bounds for free
tuples, including higher Hasse derivatives, and the dimension of each
local component of the incidence set.

\emph{Characteristic zero.}  Schanuel's conjecture is proved in the preprint \cite[Theorem~1.1]{OAI26},
and Ax proved its functional analogue \cite{Ax71}.
Nesterenko's theorem \cite[Theorem~1 and Corollary~2]{Nes96} concerns one nome.
Waldschmidt \cite[Conjectures~3.24--3.25, p.~278]{Wal04}
records two conjectures of Bertrand concerning algebraic nomes
and refers there to \cite{Ber97}.  In recent preprints, Goel proves, for
every non-CM $\tau$ in the upper half-plane, that
$\trdeg_{\mathbb Q}\overline{\mathbb Q}
(e^{2\pi i\tau},\tau,\pi,E_2(\tau),E_4(\tau),E_6(\tau))\ge5$
\cite[Theorem~1.1]{Goe26a}.  For non-CM points
$\tau_1,\ldots,\tau_m$ in distinct $\GL_2^+(\mathbb Q)$-orbits,
\cite[Theorem~1.2(a)]{Goe26b} gives
\[
 \trdeg_{\mathbb Q}\mathbb Q
 \bigl(\tau_i,j(\tau_i),j'(\tau_i),j''(\tau_i):1\le i\le m\bigr)
 \ge 3m .
\]
There are also bounds allowing CM points and additional exponential
data \cite[Theorems~1.1 and~1.2]{Goe26b}.  For pairwise
multiplicatively independent algebraic nomes $q_i$ with $0<|q_i|<1$,
\cite[Theorem~1.3(b)]{Goe26b} gives algebraic independence of
$\pi$, logarithms of a maximal multiplicatively independent subtuple,
and all the $J(q_i),DJ(q_i),D^2J(q_i)$, with $D=q\,d/dq$.
This and the two-nome relation in \cite[Theorem~1.3(c)]{Goe26b}
address the respective conjectures in
\cite[Conjectures~3.24--3.25]{Wal04}.
Theorem~\ref{thm:F} is a function-field counterpart of the displayed multi-point bound.
No result of these preprints, or of \cite{OAI26}, is used here.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Notation}
\label{subsec:notation}

We normalize the absolute value of $\Ci$ by $|\theta|=q$.  For a field $M$
containing $\Fq$, an integer $j\ge0$ and $f=\sum_ma_mt^m\in M((t))$ we write
$f^{(j)}=\sum_ma_m^{q^j}t^m$ and $\sigma f=f^{(1)}$; when $M$ is perfect the
same formula defines $f^{(j)}$ for $j<0$.  The twist $\sigma$ fixes $t$, is
applied entrywise to vectors and matrices, and on $\Ci$ it is the $q$-th power
map.  Let $\Tate=\Ci\langle t\rangle$ be the Tate algebra of power series
converging on the closed unit disc and $\LL=\Frac\Tate$; then $\LL$ is
contained in $\Ci((t))$ and in the completion $\cG$ of $\Ci(t)$ for the Gauss
norm, and a transcendence degree of a finitely generated extension of $\Ci(t)$
inside $\LL$ does not depend on which of the two embeddings is used.

On the coefficient side we write $\OT=\Fq[[t]]$, $\KT=\Fq((t))$,
$\QT=\Fq(t)$, and $\OmT$ for an algebraic closure of $\KT$.  We identify $A$
with $\Fq[t]\subset\OT$ by $T\mapsto t$; this is the identification used for
Tate modules, and it is different from the characteristic map
$T\mapsto\theta$.  Accordingly a finite extension $E$ of $k=\Fq(\theta)$ gives
the $\KT$-algebra $E_T=E\otimes_k\KT$, where $k\to\KT$ is $\theta\mapsto t$.
For a field $K\subset\Ci$ we write $K^{\rm sep}$ for its separable closure in
$\Ci$ and $G_K=\Gal(K^{\rm sep}/K)$.  For a field $B$ and a point $\xi$ with
coordinates in an extension of $B$, $\Loc_B(\xi)$ is the Zariski closure of
$\xi$ over $B$, and $\dim\Loc_B(\xi)=\trdeg_BB(\xi)$.

\subsection{Drinfeld modules}

\begin{fact}[analytic uniformization
{\cite[Theorems~2.2 and~3.11, Proposition~2.3]{Poo21}}]
\label{fact:unif}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\Ci$ with characteristic
map $T\mapsto\theta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The exponential $e_\phi$ is an entire, surjective, $\Fq$-linear function
with $e_\phi(z)=z+O(z^q)$ and $e_\phi(a(\theta)z)=\phi_a(e_\phi(z))$ for
$a\in A$, and its kernel $\Lambda_\phi$ is a discrete $A$-submodule of $\Ci$,
free of rank $r$.  For $0\ne a\in A$,
$\phi[a]=e_\phi\bigl(a(\theta)^{-1}\Lambda_\phi\bigr)$.
\item Let $\psi$ be a second Drinfeld module of rank $r$.  The morphisms
$b\colon\phi\to\psi$, that is the $b\in\Ci\{\tau\}$ with
$b\phi_T=\psi_Tb$, correspond bijectively to the $c\in\Ci$ with
$c\Lambda_\phi\subseteq\Lambda_\psi$, by $c=db$ and
$e_\psi(cz)=b(e_\phi(z))$.  Every discrete $A$-submodule of $\Ci$ that is free
of rank $r$ is the period lattice of a Drinfeld module of rank $r$.
\end{enumerate}
\end{fact}

For the formulation over a finite extension of $\ki$ with
Galois-stable lattices, see \cite[\S3, Proposition~3.1]{Dri74}.

\begin{lemma}
\label{lem:endo}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ over $\kbar$ and
$R=\End_{\kbar}(\phi)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The differential $d\colon R\to\kbar$ is an injective ring homomorphism,
every endomorphism of $\phi$ over $\Ci$ has its coefficients in $\kbar$, and
the same holds for every morphism between Drinfeld modules over $\kbar$.
\item $R$ is a free $A$-module of finite rank, $E_\phi=dR\otimes_Ak$ is a field
acting on $k\Lambda_\phi$, and $r=s_\phi h_\phi$ with
$h_\phi=\dim_{E_\phi}k\Lambda_\phi$.
\item The $\ki$-algebra $E_\phi\otimes_k\ki$ is a field.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $b=\sum_{\ell\ge0}b_\ell\tau^\ell$ be a nonzero morphism from $\phi$
to a Drinfeld module $\psi$, $\psi_T=\theta+\sum_i\kappa'_i\tau^i$.  Comparing
the coefficients of $\tau^\ell$ in $b\phi_T=\psi_Tb$ gives
\begin{equation}\label{eq:endo-rec}
  (\theta^{q^\ell}-\theta)\,b_\ell
  =\sum_{i=1}^{\min(r,\ell)}\bigl(\kappa'_i\,b_{\ell-i}^{q^i}
     -b_{\ell-i}\,\kappa_i^{q^{\ell-i}}\bigr).
\end{equation}
If $b_0=0$ and $\ell$ is the least index with $b_\ell\ne0$, then
\eqref{eq:endo-rec} gives $(\theta^{q^\ell}-\theta)b_\ell=0$ with $\ell>0$,
which is impossible because $\theta$ is transcendental over $\Fq$.  So
$db=b_0\ne0$, and $d$ is injective.  For algebraicity, let $n$ be the
$\tau$-degree of $b$ and compare the coefficients of $\tau^{n+r-i}$ in
$b\phi_T=\psi_Tb$ for $i=0,1,\dots,n$.  For $i=0$ this gives
$b_n\kappa_r^{q^n}=\kappa'_rb_n^{q^r}$, so $b_n$ is algebraic over
$\kbar$; for $i\ge1$ it gives
$\kappa'_rb_{n-i}^{q^r}-\kappa_r^{q^{n-i}}b_{n-i}=c_i$, where $c_i$ is a
polynomial in $b_{n-i+1},\dots,b_n$ and the coefficients of $\phi,\psi$, a
nonzero polynomial equation for $b_{n-i}$ over the field generated by the
previous coefficients.  Hence every $b_\ell$ is algebraic over $\kbar$, that is,
lies in $\kbar$.  The same argument applies to endomorphisms over $\Ci$.

(b) By Fact~\ref{fact:unif}(b), $dR$ is a subring of
$\{c\in\Ci:c\Lambda_\phi\subseteq\Lambda_\phi\}$, which acts faithfully on
$\Lambda_\phi\cong A^r$; so $R$ is an $A$-submodule of a free $A$-module of
finite rank, hence free of finite rank.  As $dR$ is a domain finite over $A$,
$dR\otimes_Ak$ is a field $E_\phi$, and it acts on $k\Lambda_\phi$, which is
therefore an $E_\phi$-vector space; comparing dimensions over $k$ gives
$r=s_\phi h_\phi$.

(c) An $A$-basis $\lambda_1,\dots,\lambda_r$ of $\Lambda_\phi$ is linearly
independent over $\ki$.  Otherwise its $\ki$-span $W$ has dimension $b<r$; the
$q^{Nr}$ elements $\sum_ia_i\lambda_i$ with $\deg a_i<N$ lie in a ball of
radius $O(q^N)$ of $W$, which is covered by $O(q^{Nb})$ balls of any fixed
radius $\epsilon>0$, so for large $N$ two of them are within $\epsilon$, and
their difference is a nonzero period of absolute value less than $\epsilon$,
against discreteness.  Hence $k\Lambda_\phi\otimes_k\ki\to\Ci$ is injective.
For $0\ne\lambda\in\Lambda_\phi$ we have $E_\phi\lambda\subseteq k\Lambda_\phi$,
so the ring homomorphism $E_\phi\otimes_k\ki\to\Ci$,
$x\otimes c\mapsto cx$, is injective after multiplication by $\lambda$; its
source is therefore a domain, finite over $\ki$, hence a field.
\end{proof}

\subsection{Anderson generating functions}
\label{subsec:anderson}

Fix $\phi$ as above, write $e=e_\phi$, $\Lambda=\Lambda_\phi$, and for
$z\in\Ci$ put
\[
  f_z(t)=\sum_{m\ge0}e\bigl(z/\theta^{m+1}\bigr)t^m,\qquad
  \bG_z=\bigl(f_z^{(1)},\dots,f_z^{(r)}\bigr)^{\mathsf t},\qquad
  F_j(z)=f_z^{(j)}(\theta)\quad(j\ge1).
\]

\begin{lemma}
\label{lem:anderson}
Let $z\in\Ci$ and $\alpha=e(z)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $j\ge0$ the series $f_z^{(j)}$ converges on $|t|<|\theta|^{q^j}$,
locally uniformly in $z$; in particular every $f_z^{(j)}$ lies in $\Tate$, and
for $j\ge1$ it is analytic on a disc of radius larger than $|\theta|$.
\item $(t-\theta)f_z=\sum_{j=1}^r\kappa_jf_z^{(j)}-\alpha$, and for $j\ge1$
\begin{equation}\label{eq:rec}
  \kappa_r^{q^j}f_z^{(r+j)}=(t-\theta^{q^j})f_z^{(j)}+\alpha^{q^j}
  -\sum_{\ell=1}^{r-1}\kappa_\ell^{q^j}f_z^{(\ell+j)} .
\end{equation}
\item For $j\ge1$, $F_j(z)=\sum_{m\ge0}\theta^me(z/\theta^{m+1})^{q^j}$; $F_j$
is an entire $\Fq$-linear function without linear term,
$F_j(\theta z)-\theta F_j(z)=e(z)^{q^j}$, and $F_j=F_{\phi,j}$ for $1\le j<r$.
\item $\sum_{j=1}^r\kappa_jF_j(z)=e(z)-z$.
\item Put $\bY(z)=(z,F_1(z),\dots,F_{r-1}(z))$.  Then
$\kbar(\alpha,\bG_z(\theta))=\kbar(\alpha,\bY(z))$; more precisely the passage
between $\bG_z(\theta)=(F_1(z),\dots,F_r(z))$ and $\bY(z)$ is an invertible
affine map with coefficients in $\kbar(\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z\ne0$, $e(w)=w+O(w^q)$ gives $|e(z/\theta^{m+1})|=|z|q^{-m-1}$ for
large $m$, so the coefficients of $f_z^{(j)}$ have absolute value
$|z|^{q^j}q^{-(m+1)q^j}$ for large $m$, uniformly for $z$ in a bounded set.

(b) Since $e(\theta w)=\phi_T(e(w))$,
\[
  f_{\theta z}=\sum_{m\ge0}e(z/\theta^m)t^m=\alpha+tf_z,\qquad
  f_{\theta z}=\sum_{m\ge0}\phi_T\bigl(e(z/\theta^{m+1})\bigr)t^m
  =\theta f_z+\sum_{j=1}^r\kappa_jf_z^{(j)} .
\]
Comparing the two expressions gives the first identity, and twisting it $j$
times gives \eqref{eq:rec}.

(c) Evaluating the series of $f_z^{(j)}$ at $t=\theta$, inside its disc of
convergence, gives the formula.  The terms converge locally uniformly in $z$,
and each is a power series in $z$ whose exponents are powers $q^n$ with $n\ge
j\ge1$; this gives the first assertions.  The functional equation is
\[
  F_j(\theta z)=\sum_{m\ge0}\theta^me(z/\theta^m)^{q^j}
  =e(z)^{q^j}+\theta\sum_{m\ge0}\theta^me(z/\theta^{m+1})^{q^j}.
\]
An entire $\Fq$-linear function $G$ without linear term with
$G(\theta z)=\theta G(z)$ vanishes, since its coefficient $c_n$ of $z^{q^n}$
satisfies $c_n\theta^{q^n}=\theta c_n$; hence $F_j=F_{\phi,j}$.

(d) Since $\sum_j\kappa_je(w)^{q^j}=e(\theta w)-\theta e(w)$, the partial sums
telescope:
\[
  \sum_{m=0}^N\theta^m\sum_{j=1}^r\kappa_je(z/\theta^{m+1})^{q^j}
  =e(z)-\theta^{N+1}e(z/\theta^{N+1}),
\]
and the right side tends to $e(z)-z$.

(e) This is (d) solved for $F_r(z)$, using $\kappa_r\ne0$.
\end{proof}

\begin{lemma}
\label{lem:change}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $b=\sum_\ell b_\ell\tau^\ell\in\End(\phi)$ and $z\in\Ci$,
$f_{db\cdot z}=\sum_\ell b_\ell f_z^{(\ell)}$, and
$\bG_{db\cdot z}=M_b(t)\bG_z+P_b\bigl(t,e(z)\bigr)$, where $M_b$ has entries in
$\kbar[t]$ and $P_b$ is polynomial in $t$ and in the powers $e(z)^{q^i}$,
with coefficients in $\kbar$.  The same holds for a morphism $b\colon\phi\to\psi$
of Drinfeld modules over $\kbar$, with $f^\psi_{db\cdot z}=\sum_\ell
b_\ell(f^\phi_z)^{(\ell)}$.
\item For $a=\sum_{i=0}^ma_iT^i\in A$,
$f_{a(\theta)z}=a(t)f_z+R_a\bigl(t;e(z)\bigr)$ with
\[
  R_a(t;X)=\sum_{j=0}^{m-1}t^j\sum_{i=j+1}^ma_i\,\phi_{T^{i-1-j}}(X);
\]
hence $\bG_{a(\theta)z}=a(t)\bG_z+P_a(t,e(z))$.
\item Let $z_1,\dots,z_b\in\Ci$ and $w\in\sum_iE_\phi z_i$.  Then $e(w)$ is
algebraic over $\kbar(e(z_i):i)$, $\bG_w\in\Ci(t)(\bG_{z_i}:i)$, and
$\bY(w)$ is algebraic over $\kbar\bigl(e(w),e(z_i),\bY(z_i):i\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Fact~\ref{fact:unif}(b), $e(db\cdot w)=b(e(w))$; applied to
$w=z/\theta^{m+1}$ this gives the first identity coefficientwise.  After
$j\ge1$ twists every index on the right is at least one, and the indices
larger than $r$ are removed by repeated use of \eqref{eq:rec}.  The same
computation applies to a morphism.

(b) By induction on $i$, $f_{\theta^iz}=t^if_z+\sum_{j=0}^{i-1}t^je(\theta^{i-1-j}z)$,
from $f_{\theta w}=e(w)+tf_w$; and $e(\theta^cz)=\phi_{T^c}(e(z))$.  The map
$z\mapsto f_z$ is $\Fq$-linear.

(c) Clearing denominators, there are $0\ne a\in A$ and $b_i\in\End(\phi)$ with
$a(\theta)w=\sum_idb_i\cdot z_i$.  Then $\phi_a(e(w))=\sum_ib_i(e(z_i))$, so
$e(w)$ is algebraic over $\kbar(e(z_i))$.  By (a), (b) and additivity of
$z\mapsto\bG_z$,
\[
  a(t)\bG_w+P_a\bigl(t,e(w)\bigr)=\sum_i\Bigl(M_{b_i}(t)\bG_{z_i}
  +P_{b_i}\bigl(t,e(z_i)\bigr)\Bigr),
\]
which gives $\bG_w\in\Ci(t)(\bG_{z_i})$, and at $t=\theta$, where
$a(\theta)\ne0$, it gives $\bG_w(\theta)$ in
$\kbar(e(w),e(z_i),\bG_{z_i}(\theta))$.  Lemma~\ref{lem:anderson}(e) converts
this into the statement for $\bY$.
\end{proof}

By Lemma~\ref{lem:change}(c) applied to periods, for an $E_\phi$-basis
$\omega_1,\dots,\omega_h$ of $k\Lambda_\phi$ consisting of periods,
\begin{equation}\label{eq:period-gen}
  \cP_\phi\subseteq\kbar\bigl(\bY(\omega_1),\dots,\bY(\omega_h)\bigr)^{\rm alg},
\end{equation}
so $\trdeg_{\kbar}\cP_\phi\le rh=r^2/s$.

\begin{remark}
\label{rem:module-points}
Linear independence over $E_\phi$ in Theorem~\ref{thm:A} is independence for
the action of endomorphisms through their differentials.  Independence of
the $u_i$ as points of the module $\phi$, that is $\sum_ib_i(u_i)=0$ with
$b_i\in\End(\phi)$ only for $b_i=0$, is not sufficient.  For the Carlitz
module and the fixed generator $\pit$, the numbers $u_i=\theta^{i-1}\pit$,
$1\le i\le n$, are periods, so $k(u,\eC(u))=k(\pit)$ has transcendence degree
one; but a relation $\sum_iC_{a_i}(u_i)=0$ with $m=\max_i\deg a_i$ would be a
polynomial equation for $\pit$ over $k$ with leading coefficient
$\sum_{\deg a_i=m}\mathrm{lc}(a_i)\theta^{(i-1)q^m}\ne0$, which is impossible
since $\pit$ is transcendental.
\end{remark}

\subsection{Galois images}
\label{subsec:galois}

For a Drinfeld module $\phi$ over a field $K\subset\Ci$ let
$T_T\phi=\varprojlim_m\phi[T^m]$, with transition maps $\phi_T$, and
$V=V_T\phi=T_T\phi\otimes_{\OT}\KT$.  The group $G_K$ acts on $T_T\phi$ through
$\rho_T\colon G_K\to\Aut_{\OT}(T_T\phi)$, and endomorphisms defined over $K$
act on it commuting with $\rho_T$.  By Fact~\ref{fact:unif}(a) the map
$\lambda\mapsto(e(\lambda/\theta^m))_{m\ge1}$ identifies $\Lambda\otimes_A\OT$
with $T_T\phi$, compatibly with endomorphisms, so that by
Lemma~\ref{lem:endo}(b) $V$ is a free $E_T$-module of rank $h$, where
$E_T=E_\phi\otimes_k\KT$.  The ring $E_T$ is reduced, since $\KT/\QT$ is
separable.  We write elements of $T_T\phi$ as sequences $v=(v_m)_{m\ge1}$; then
$(av)_m=\phi_a(v_m)$ for $a\in A$, and an element of $R\otimes_A\OT$ acts on
$v_m$ through any representative in $R$ modulo $T^mR$.

\begin{fact}[Pink {\cite[Theorem~0.2, pp.~393--394]{Pin97}}]
\label{fact:pink}
Let $K$ be a field finitely generated over $k$ and $\phi$ a Drinfeld $A$-module
over $K$ with characteristic map $T\mapsto\theta$, all of whose endomorphisms
over an algebraic closure of $K$ are defined over $K$.  Then $\rho_T(G_K)$ is
open in the centralizer of $\End_K(\phi)$ in $\Aut_{\KT}(V_T\phi)$.
\end{fact}

These are the hypotheses of \cite[Theorem~0.2]{Pin97} as we use them.  Pink
works with a Drinfeld module of generic characteristic over a finitely
generated field, that is, one whose characteristic homomorphism from $A$ to
the field is injective; here it is $T\mapsto\theta$, which is injective
because $\theta$ is transcendental over $\Fq$.  His theorem concerns the image
of Galois on the Tate modules at any finite set of primes of $A$, and we use it
for the single prime $(T)$, for which the completed local ring and field are
$\OT$ and $\KT$.  Once the geometric endomorphisms are defined over $K$, neither
$\End_K(\phi)=A$ nor separability of its fraction field over $k$ is
required.  The transcendence degree of $K$ over $k$ may be any
nonnegative integer.

For $\End=A$ this is also contained in the adelic theorem of Pink and R\"utsche
\cite[Theorem~0.1]{PR09}, and for the Carlitz module over $k$ the image is all of
$\OT^\times$, by projecting the surjective adelic character to
the factor at $(T)$ \cite[\S\S1.4 and~5.0.1]{Zyw11}.
For the historical contributions of Carlitz and Hayes see
\cite[\S1.1]{Zyw11}.

\begin{corollary}
\label{cor:open}
Let $\phi$ be a Drinfeld module over $\kbar$, and let $K\subset\Ci$ be a field
finitely generated over $k$ that contains the coefficients of $\phi$ and of an
$A$-basis of $\End(\phi)$.  Then $\Gamma=\rho_T(G_K)$ is open in
$\Aut_{E_T}(V)$, there is $b\ge1$ with $(1+t^b\OT)\cdot I\subseteq\Gamma$, and
the same holds for every finitely generated extension of $K$.  The field $K$
may have any transcendence degree over $k$.
\end{corollary}

\begin{proof}
The centralizer of $\End(\phi)$ in $\Aut_{\KT}(V)$ is $\Aut_{E_T}(V)$, and
Fact~\ref{fact:pink} applies to $K$ and to every finitely generated extension
of it.  An open subgroup of $\Aut_{E_T}(V)$ contains every element congruent to
the identity modulo a high power of $t$ on $T_T\phi$, in particular the scalars
$1+t^bc$, $c\in\OT$, for large $b$.
\end{proof}

\subsection{The Frobenius incidence formula}
\label{subsec:incidence}

We use Theorem~A of \cite{Bak26a}, the Frobenius incidence formula, in the
case of the projective line.  We recall the setting of
\cite[Section~4.1]{Bak26a}, where the curve variable is written $T$; we write
it $t$.

Let $\mathbb F$ be a finite field with $Q$ elements and $C/\mathbb F$ a smooth
projective geometrically integral curve with full constant field $\mathbb F$;
fix an embedding of $\mathbb F(C)$ into $\Ci$, and let $a$ be the
corresponding point of $C$, which is generic over $\mathbb F$, with backward
orbit $a_i=a^{1/Q^i}$, $i\ge0$.  For a complete field $M\supseteq\mathbb F$ let
$\cG_M(C)$ be the completion of $M(C)$ for the constant-curve Gauss norm; the
coefficient twist $\sigma$ fixes $\mathbb F(C)$ and acts on $M$ by the $Q$-th
power.  An observation, flattened into a column, satisfies
\begin{equation}\label{eq:frob-system}
  g=\Phi(x,t)^{-1}\sigma g,\qquad \sigma g=\Phi(x,t)g,
\end{equation}
where at the marked tuple $x=\xi$ the matrices are rational over the field of
the coefficient data; affine equations are allowed by appending the constant
coordinate $1$, and direct sums of solution columns are allowed.  The marking
is \emph{good} for \eqref{eq:frob-system} at $\xi$ if $\Phi(\xi,t)$ and
$\Phi(\xi,t)^{-1}$ are regular at every $a_i$, $i\ge0$.  For a closed subset
$X_0$ of the tuple space containing $\xi$, a \emph{regular parameter
presentation} consists of matrices $\Phi(x,t),\Psi(x,t)$ rational
in $x,t$ over $\mathbb F$, with $\Phi\Psi=\Psi\Phi=I$ on $X_0$,
and a common denominator $Q_0(x,t)$ such that $Q_0(\xi,a_i)\ne0$
and $\Phi(\xi,a_i)$ is invertible for every $i\ge0$. The branch on
$X_0$ is given by local continuation
\cite[Definitions~4.1--4.2]{Bak26a}. Namely, for the chosen
Gauss-field solution $g_\xi$, take a fixed seed $H=\sum_k h_k e_k$,
a finite sum of constant columns times elements of a fixed
$\mathbb F$-basis of $\mathbb F(C)$, sufficiently close to $g_\xi$
in the Gauss norm. Near $\xi$ in $X_0$, iterate
\[
 R_{0,x}=H,\qquad R_{j+1,x}=\Psi(x,t)\sigma R_{j,x}.
\]
The branch $g_x$ is the Gauss limit, and its values at $a_i$ are
the limits of $R_{j,x}(a_i)$. Sufficiently close seeds give the
same local branch. In our applications one can also carry the
seed coefficients as additional parameters, as explained in
Proposition~\ref{prop:system}.

\begin{citedthm}[the Frobenius incidence formula]
Assume the marking is good.  Let $\xi$ be a finite numerical tuple containing
the coordinates of the marking, all the coefficient data in
\eqref{eq:frob-system}, any finite list of additional numerical parameters, and
the observation $y=g_\xi(a)$.  Let $X$ be the locus of $\xi$ over $\mathbb F$,
and put $m=\dim X$ and $D=\trdeg_{\Ci(C)}\Ci(C)(g_\xi)$.  Let $X_a$ be the
fixed-marking fibre of $X$.  On a neighbourhood of $\xi$ in $X_a$ put
$E(x)=y(x)-g_x(a)$ and $\cI=\{x\in X_a^{\rm an}:E(x)=0\}$.  Then every local
irreducible component of $\cI$ through $\xi$ has dimension $m-1-D$; in
particular, with $p_0=\dim_\xi\cI$,
\begin{equation}\label{eq:frob-main}
  m=1+D+p_0 .
\end{equation}
If $X_0$ is an algebraic locus over $\mathbb F$ containing the point, with a
regular parameter presentation of the branch, then
\begin{equation}\label{eq:frob-ineq}
  \dim X_0\ \ge\ 1+D+\dim_\xi\{x\in(X_0)_a^{\rm an}:E(x)=0\} .
\end{equation}
\end{citedthm}

These are \cite[(4.3) and (4.4)]{Bak26a}.  We use the theorem only for
$\mathbb F=\Fq$, $C=\PP^1$ with affine coordinate $t$, the embedding
$\Fq(t)\to\Ci$, $t\mapsto\theta$, and the marking $a=\theta$, so that
$a_i=\theta^{1/q^i}$; this is the setting of \cite[Theorem~5.1]{Bak26a}.  By
the remark in Section~\ref{subsec:notation}, $D$ may be computed in
$\LL\subset\Ci((t))$.

Of this theorem we use exactly two assertions: the formula
\eqref{eq:frob-main} for the locus $X$ of the tuple itself, in the proofs of
Theorems~\ref{thm:exact} and~\ref{thm:pure} and of Theorem~\ref{thm:F}; and the
inequality \eqref{eq:frob-ineq} with $X_0=X$, in the proof of
Theorem~\ref{thm:D}.  The statement of \cite[Theorem~A]{Bak26a} contains a
further assertion, that near $\xi$ the incidence set is cut out by $D$ of the
observation coordinates, which we do not use.  The proof of the theorem is
given in full in \cite[Appendix~E]{Bak26a}.

\section{Bounded division over finitely generated fields}
\label{sec:northcott}

Throughout this section $K$ is a field finitely generated over $\Fq$, of any
transcendence degree.  Choose a transcendence basis $Z_1,\dots,Z_N$ of
$K/\Fq$ and put $K_b=\Fq(Z_1,\dots,Z_N)$; the extension $K/K_b$ is finite, and
need not be separable. For $N=0$ take $\cV=\varnothing$.
For $N>0$ let $\cV$ consist of the valuations of $K_b$ attached to
irreducible affine hypersurfaces and the hyperplane at infinity in
$\PP^N_{\Fq}$, normalized to have group $\mathbb Z$. For each
$v\in\cV$ fix an extension $|\cdot|_v$ of $\exp(-v)$ to an algebraic
closure $\overline{K_b}$.  For $x\in\overline{K_b}$ put
$h_v(x)=\log^+|x|_v$.  By the \emph{conjugates} of $x\in K$ we mean the images
$\iota(x)$ under the $K_b$-embeddings $\iota\colon K\to\overline{K_b}$.

\begin{lemma}
\label{lem:northcott}
Let $S\subset\cV$ be finite and $c_v\ge0$ for $v\in S$.  The set of $y\in K$
all of whose conjugates satisfy $h_v\le c_v$ for $v\in S$ and $h_v=0$ for
$v\notin S$ is finite.
\end{lemma}

\begin{proof}
If $N=0$, then $K$ is a finite extension of the finite field $\Fq$,
so the assertion is immediate. Assume $N>0$.
The monic minimal polynomial of such a $y$ over $K_b$ has degree at most
$n_0=[K:K_b]$, and its coefficients are symmetric functions of the conjugates
counted with their inseparable multiplicities.  Each coefficient $a\in K_b$
therefore satisfies $v(a)\ge-n_0c_v$ for $v\in S$ and $v(a)\ge0$ for
$v\notin S$.  The affine conditions show that $a\prod_PP^{\lceil
n_0c_{v_P}\rceil}$ is a polynomial, the product running over the affine
hypersurfaces $P$ in $S$, and the condition at infinity bounds its total
degree.  As $\Fq$ is finite there are finitely many such $a$, hence finitely
many minimal polynomials and finitely many $y$.
\end{proof}

\begin{lemma}[bounded division]
\label{lem:division}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ whose coefficients lie in $K$,
put $Q=q^r$, and fix $\beta_1,\dots,\beta_M\in K$ and $b\ge0$.  Then the set of
$y\in K$ for which there are $m\ge1$ and $d_{\ell j}\in\Fq$ with
\begin{equation}\label{eq:division}
  \phi_{T^m}(y)=\sum_{\ell=1}^M\sum_{j=0}^{m-1}d_{\ell j}\,
  \phi_{T^{j+b}}(\beta_\ell)
\end{equation}
is finite.
\end{lemma}

\begin{proof}
For a conjugate $\iota$ write $\phi^\iota$ for the module with conjugate
coefficients.  For every $v\in\cV$ there is $C_v\ge0$ with
\begin{equation}\label{eq:local-height}
  \bigl|h_v(\phi^\iota_T(x))-Q\,h_v(x)\bigr|\le C_v
  \qquad(x\in\overline{K_b},\ \text{all }\iota):
\end{equation}
for $|x|_v$ large the term of degree $Q$ dominates, on the complementary
bounded range both quantities are bounded, and there are finitely many
$\iota$.  Moreover $C_v=0$ outside a finite set $S\subset\cV$, namely where all
conjugate coefficients are integral and the leading one is a unit; enlarge
$S$ so that every conjugate of every $\beta_\ell$ is integral outside $S$.
Iterating \eqref{eq:local-height},
\[
  \bigl|h_v(\phi^\iota_{T^m}(x))-Q^mh_v(x)\bigr|\le C_v\frac{Q^m-1}{Q-1}.
\]
The terms on the right of \eqref{eq:division} have index $j+b\le m-1+b$, so by
the ultrametric inequality the conjugates of the right side have $h_v$ at most
$C'_vQ^m$, with $C'_v$ independent of $m$ and of the digits $d_{\ell j}$.
Hence every conjugate of $y$ satisfies $h_v(\iota y)\le C''_v$, independently
of $m$.  For $v\notin S$ the right side is integral, and an element $x$ with
$|x|_v>1$ has $|\phi^\iota_{T^m}(x)|_v=|x|_v^{Q^m}>1$; so $h_v(\iota y)=0$.
Lemma~\ref{lem:northcott} concludes.
\end{proof}

No height theory over global fields is used, and the argument does not reduce
a transcendental $y$ to an algebraic one.

\section{Kummer theory at the prime \texorpdfstring{$T$}{T} and the functional rank}
\label{sec:functional}

In this section, except in Lemma~\ref{lem:tower} and its setup,
$\phi$ is a Drinfeld module of rank $r$ over $\kbar$,
$R=\End(\phi)$, $E=E_\phi$, $s=[E:k]$, $h=r/s$, $V_0=T_T\phi$, $V=V_T\phi$ and
$E_T=E\otimes_k\KT$, so that $V\cong E_T^h$ (Section~\ref{subsec:galois}).  We
fix an $A$-basis $b_1,\dots,b_s$ of $R$ and put $R_T=R\otimes_A\OT$, a free
$\OT$-module with basis $b_1,\dots,b_s$.

\subsection{The Kummer lemma}

\begin{lemma}
\label{lem:kummer}
Let $K\subset\Ci$ be finitely generated over $k$ and contain the coefficients
of $\phi$ and of $b_1,\dots,b_s$, and let $\alpha_1,\dots,\alpha_d\in K$ satisfy
\begin{equation}\label{eq:R-indep}
  \sum_ic_i(\alpha_i)=0,\ c_i\in R\quad\Longrightarrow\quad c_i=0
  \text{ for all }i .
\end{equation}
Choose $x_{i,m}\in K^{\rm sep}$ with $\phi_{T^m}(x_{i,m})=\alpha_i$ and
$\phi_T(x_{i,m+1})=x_{i,m}$, and for $\gamma\in G_K$ put
$c_i(\gamma)=(\gamma x_{i,m}-x_{i,m})_{m\ge1}\in V_0$ and
$c(\gamma)=(c_i(\gamma))_i\in V_0^d$.  Then
$W=c(\ker\rho_T)$ contains an open $\OT$-lattice of $V^d$.
\end{lemma}

The division points are separable over $K$ because the derivative of
$\phi_{T^m}$ is $\theta^m\ne0$.

\begin{proof}
Let $\Gamma=\rho_T(G_K)$, open in $\Aut_{E_T}(V)$ by Corollary~\ref{cor:open}.
The map $c$ is a continuous cocycle, $c(\gamma\eta)=c(\gamma)+\rho_T(\gamma)c(\eta)$,
and its restriction to $\ker\rho_T$ is a homomorphism.  For $\eta\in\ker\rho_T$
one has $c(\gamma\eta\gamma^{-1})=\rho_T(\gamma)c(\eta)$, so $W$ is a
$\Gamma$-stable subgroup.

\emph{Step 1: a deficient span gives a relation.}  Let $S$ be the $\KT$-span of
$W$ in $V^d$.  For $X\in\cD=\End_{E_T}(V)$ the element $1+t^NX$ lies in $\Gamma$
for large $N$, so $(1+t^NX)S\subseteq S$ and $XS\subseteq S$.  Suppose
$S\ne V^d$.  Choose a nonzero $k$-linear map $l\colon E\to k$; the pairing
$(x,y)\mapsto l(xy)$ on $E$ is nondegenerate, since for $x\ne0$ one may take
$y=x^{-1}z$ with $l(z)\ne0$, and so is its extension $l_T(xy)$ to $E_T$.
Writing elements of $V^d$ as matrices $Z=(Z_{ji})\in M_{h,d}(E_T)$, a nonzero
$\KT$-linear form vanishing on $S$ has the shape
$Z\mapsto\sum_{j,i}l_T(c_{ji}Z_{ji})$ with $(c_{ji})\ne0$.  Choose $j_0$ with
$(c_{j_0i})_i\ne0$ and apply the form to $xe_{j_0j}Z\in S$, where $e_{j_0j}$ is a
matrix unit and $x\in E_T$: this gives $l_T\bigl(x\sum_ic_{j_0i}Z_{ji}\bigr)=0$
for all $x$, hence $\sum_ic_{j_0i}Z_{ji}=0$ for all $j$.  With
$a_i=c_{j_0i}$ we obtain $a_i\in E_T$, not all zero, with
\begin{equation}\label{eq:annihilator}
  \sum_ia_iw_i=0\qquad\text{for every }(w_i)_i\in W .
\end{equation}
Multiplying by a power of $t$ we may assume $a_i\in R_T$.  No trace form is used,
so this step applies when $E/k$ is inseparable.

\emph{Step 2: a central element converts the relation into divisibility.}
Since endomorphisms commute with $\Gamma$, $z=\sum_ia_ic_i$ is a cocycle; by
\eqref{eq:annihilator} it vanishes on $\ker\rho_T$ and so factors through
$\Gamma$.  Let $g_0=(1+t^b)I\in\Gamma$ (Corollary~\ref{cor:open}).  Comparing
$z(g_0g)$ and $z(gg_0)$ for $g\in\Gamma$ gives
\begin{equation}\label{eq:sah}
  t^bz(g)=(g-1)z(g_0).
\end{equation}
Write $a_i=\sum_\ell p_{i\ell}(t)b_\ell$ with $p_{i\ell}\in\OT$, and let
$a_{i,m}=\sum_\ell P_{i\ell,m}(T)b_\ell\in R$, where $P_{i\ell,m}$ is the
truncation of $p_{i\ell}$ in degrees less than $m$.  Then $a_{i,m}$ acts on
$\phi[T^m]$ as $a_i$ does.  Let $\zeta_m\in\phi[T^m]$ be the $m$-th component of
$z(g_0)$.  The $m$-th component of \eqref{eq:sah} for $g=\rho_T(\gamma)$ says
that
\[
  y_m=\phi_{T^b}\Bigl(\sum_ia_{i,m}(x_{i,m})\Bigr)-\zeta_m
\]
is fixed by $G_K$, so $y_m\in K$, and applying $\phi_{T^m}$,
\begin{equation}\label{eq:ym}
  \phi_{T^m}(y_m)=\phi_{T^b}\Bigl(\sum_ia_{i,m}(\alpha_i)\Bigr)
  =\sum_{i,\ell}\sum_{j<m}d_{i\ell j}\,\phi_{T^{j+b}}\bigl(b_\ell(\alpha_i)\bigr),
\end{equation}
where $d_{i\ell j}\in\Fq$ are the coefficients of $P_{i\ell,m}$.

\emph{Step 3: bounded division.}  The right side of \eqref{eq:ym} has the form
\eqref{eq:division} with the fixed elements $\beta=b_\ell(\alpha_i)$ of $K$.
By Lemma~\ref{lem:division} the $y_m$ take finitely many values.

\emph{Step 4: contradiction.}  Choose $i$ with $a_i\ne0$ and let $c$ be the
$t$-adic order of $a_i$ in $R_T$.  Choose $c<m'<m''$ with $y_{m'}=y_{m''}$.
Applying \eqref{eq:ym} at the two indices and subtracting
$\phi_{T^{m''-m'}}$ of the first from the second gives
$\sum_i\bigl[T^b\bigl(a_{i,m''}-T^{m''-m'}a_{i,m'}\bigr)\bigr](\alpha_i)=0$, so by
\eqref{eq:R-indep}, and since $R$ has no $A$-torsion,
$a_{i,m''}=T^{m''-m'}a_{i,m'}$ for every $i$.  But for our $i$ both truncations
have $t$-adic order exactly $c$, while the right side has order
$c+m''-m'>c$.  This contradiction shows $S=V^d$.

\emph{Step 5: an open lattice.}  Choose a $\KT$-basis $w_1,\dots,w_{rd}$ of
$V^d$ inside $W$.  For $c\in\OT$, $(1+t^bc)I\in\Gamma$, so
$t^bcw_j=(1+t^bc)w_j-w_j\in W$.  Hence $\sum_jt^b\OT w_j\subseteq W$, an open
lattice.
\end{proof}

In rank one, after a finite extension $K'/K$ defining a Carlitz
isomorphism, the openness input also follows from the surjective
Carlitz character \cite[\S\S1.4 and~5.0.1]{Zyw11}.
Indeed, for a transcendence basis $\mathbf u$ of $K'/k$,
every finite extension $L/k$ in $K'\cap k^{\rm sep}$ satisfies
$[L:k]=[L(\mathbf u):k(\mathbf u)]\le[K':k(\mathbf u)]$.
Thus $K'\cap k^{\rm sep}$ is finite over $k$. It is the fixed
field in $k^{\rm sep}$ of the compact restriction image of
$G_{K'}$, which consequently has finite index in $G_k$.
The restricted character therefore has compact finite-index
image in $\OT^\times$, hence open image. The original image
contains this open subgroup.

\subsection{Taylor coefficients as division towers}

For this subsection alone allow any Drinfeld $A$-module $\phi$
over $\Ci$ with characteristic $T\mapsto\theta$, and write
$e=e_\phi$, $\Lambda=\Lambda_\phi$. The convergence estimate
of Lemma~\ref{lem:anderson}(a) and the calculation
$f_{\theta z}=e(z)+tf_z$ apply over $\Ci$ by
Fact~\ref{fact:unif}(a). In particular Lemma~\ref{lem:change}(b)
for periods holds in this generality.
Choose an $A$-basis $\lambda_1,\dots,\lambda_r$ of $\Lambda$ and put
$U(t)=(\bG_{\lambda_1}(t)\ \cdots\ \bG_{\lambda_r}(t))$, an $r\times r$ matrix
with entries in $\Tate$.  We write $\rho_T(\gamma)\in\GL_r(\OT)$ for the matrix
of $\gamma$ in the basis of $T_T\phi$ attached to $\lambda_1,\dots,\lambda_r$.

\begin{lemma}
\label{lem:tower}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U(0)=\bigl(e(\lambda_j/\theta)^{q^i}\bigr)_{1\le i,j\le r}$ is invertible,
so $U\in\GL_r(\Ci[[t]])$ and $\det U$ is a unit of $\LL$.
\item Let $K\subset\Ci$ contain the coefficients of $\phi$, let $\nu\in\Ci$ with
$e(\nu)\in K$, and put $\bG=\bG_\nu$.  All Taylor coefficients at $t=0$ of the
entries of $U$ and $\bG$ lie in $K^{\rm sep}$, and for $\gamma\in G_K$, acting
on coefficients,
\[
  \gamma U=U\rho_T(\gamma),\qquad \gamma\bG=\bG+U\,c_\nu(\gamma),
\]
where $c_\nu(\gamma)$ is the torsion tower
$(\gamma x_m-x_m)_{m\ge1}$ for $x_m=e(\nu/\theta^m)$,
written in the basis attached to the $\lambda_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The points $e(\lambda_j/\theta)$ form an $\Fq$-basis of $\phi[T]$.  If the
rows of the Moore matrix were dependent, taking a $q$-th root of a row
relation would give a nonzero additive polynomial of degree at most $q^{r-1}$
vanishing on the $q^r$ elements of $\phi[T]$.

For part (b), the polynomials $\phi_{T^m}(W)$ and
$\phi_{T^m}(W)-e(\nu)$ over $K$ have derivative $\theta^m\ne0$.
Thus the tower entries and their positive $q$-power twists
belong to $K^{\rm sep}$.
(b) The coefficient of $t^m$ in $f_\lambda$ is $e(\lambda/\theta^{m+1})$, the
$(m+1)$-st term of the tower of $\lambda$ in $T_T\phi$.  For
$\lambda=\sum_ja_j(\theta)\lambda_j$ with $a_j\in A$, Lemma~\ref{lem:change}(b)
gives $f_\lambda=\sum_ja_j(t)f_{\lambda_j}$, since $e(\lambda_j)=0$; and an
element $a=\sum_ic_it^i$ of $\OT$ acts on a tower $(v_m)$ by
$(av)_m=\sum_{i<m}c_iv_{m-i}$, which is the convolution of generating series.
Hence the action of $\gamma$ on the coefficients of $f_{\lambda_j}$ is the
matrix $\rho_T(\gamma)$ acting on generating series, and the twists, which fix
the digits in $\Fq$, commute with it.  For $\nu$, the two towers
$(\gamma x_m)_m$ and $(x_m)_m$ above $e(\nu)$ differ by the torsion tower
$c_\nu(\gamma)$, whose generating series is $\sum_jc_{\nu,j}(\gamma)(t)f_{\lambda_j}$.
\end{proof}

These are identities of formal power series with coefficients in
$K^{\rm sep}$; no continuity of the Galois action for the $\infty$-adic
topology is used.

\subsection{Descent of functional relations}

\begin{lemma}
\label{lem:descent-coef}
Let $Y$ be a finite tuple of power series in $t$ whose coefficients lie in
$K^{\rm sep}$, for a field $K\subset\Ci$.  For every finite set of monomials in
$t$ and the entries of $Y$, the $\Ci$-vector space of linear relations among
them is spanned by relations with coefficients in $K^{\rm sep}$.  In
particular, if the entries of $Y$ are algebraically dependent over $\Ci(t)$,
there is a nonzero polynomial relation among them whose coefficients lie in
$K'[t]$ for a finite separable extension $K'$ of $K$ inside $K^{\rm sep}$.
\end{lemma}

\begin{proof}
The coefficients of an unknown relation supported on the given monomials
satisfy a homogeneous system of linear equations, one for each power of $t$,
with entries in $K^{\rm sep}$.  The number of unknowns is finite, so finitely
many equations span the row space, and the solution space over $\Ci$ is the
extension of scalars of the solution space over $K^{\rm sep}$.  A polynomial
relation over $\Ci(t)$ becomes one over $\Ci[t]$ after clearing denominators.
\end{proof}

\subsection{The functional rank theorem}

\begin{theorem}
\label{thm:F-rank}
For all $z_1,\dots,z_b\in\Ci$, inside $\LL$,
\[
  \trdeg_{\Ci(t)}\Ci(t)\bigl(\bG_{z_1},\dots,\bG_{z_b}\bigr)
  =r\,\dim_E\sum_{i=1}^bEz_i .
\]
In particular, if $z_1,\dots,z_b$ are linearly independent over $E$, the $rb$
functions $f_{z_i}^{(j)}$, $1\le i\le b$, $1\le j\le r$, are algebraically
independent over $\Ci(t)$.
\end{theorem}

The field $\Ci(t)(\bG_{z_i})$ lies in $\LL$, which is contained in $\Ci((t))$
and in the Gauss field $\cG$; the transcendence degree is the same in both.

\begin{proof}
Let $B=\sum_iEz_i$.  By Lemma~\ref{lem:change}(c) the field
$\Ci(t)(\bG_{z_i}:i)$ depends only on $B$ and is generated by the entries of
$\bG_w$ for $w$ in an $E$-basis of $B$; this gives the upper bound.

For the lower bound choose periods $\omega_1,\dots,\omega_c$ forming an
$E$-basis of $B\cap k\Lambda$, complete them to an $E$-basis
$\omega_1,\dots,\omega_h$ of $k\Lambda$ by periods, and choose
$\nu_1,\dots,\nu_d\in B$ whose images form an $E$-basis of $B/(B\cap k\Lambda)$.
Then $\omega_1,\dots,\omega_c,\nu_1,\dots,\nu_d$ is an $E$-basis of $B$, and it
suffices to show that the entries of
\[
  U_\omega=(\bG_{\omega_1}\ \cdots\ \bG_{\omega_h}),\qquad
  H=(\bG_{\nu_1}\ \cdots\ \bG_{\nu_d})
\]
are $r(h+d)$ algebraically independent functions over $\Ci(t)$.

Put $\alpha_i=e(\nu_i)$.  These satisfy \eqref{eq:R-indep}: a relation
$\sum_ic_i(\alpha_i)=0$ gives $e(\sum_idc_i\cdot\nu_i)=0$, so
$\sum_idc_i\cdot\nu_i\in\Lambda$, and independence modulo $k\Lambda$ forces
$c_i=0$.  Let $K\subset\Ci$ be finitely generated over $k$ and contain the
$\alpha_i$ and the coefficients of $\phi$ and of an $A$-basis of $R$.  Write
$\omega_a=\sum_jc_{ja}(\theta)\lambda_j$ with $c_{ja}\in A$; by
Lemma~\ref{lem:change}(b), $U_\omega=UC$ with $C=(c_{ja}(t))$, and in
$V=V_T\phi$ the columns of $C$ form an $E_T$-basis.

Suppose $P(t,U_\omega,H)=0$ for a nonzero polynomial $P$ over $\Ci(t)$.  By
Lemmas~\ref{lem:tower}(b) and~\ref{lem:descent-coef} we may assume that the
coefficients of $P$ lie in $K'[t]$ for a finite separable extension $K'$ of
$K$; replace $K$ by $K'$, which keeps Corollary~\ref{cor:open} and
Lemma~\ref{lem:kummer} available.  Every $\gamma\in G_K$ then fixes the
coefficients of $P$.

\emph{The point block.}  For $\gamma\in\ker\rho_T$, Lemma~\ref{lem:tower}(b)
gives $P(t,U_\omega,H+Uc(\gamma))=0$.  By Lemma~\ref{lem:kummer} the
$c(\gamma)$ contain an open lattice of $M_{r,d}(\KT)$, which contains
$t^NM_{r,d}(\OT)$ for some $N$, a product of infinite sets in the matrix
coordinates; repeated use of the one-variable zero bound shows that a
polynomial over $\Ci((t))$ vanishing on it vanishes identically.  Hence
$P(t,U_\omega,H+UZ)=0$ as a polynomial in a matrix of indeterminates $Z$, and
since $U$ is invertible, $P(t,U_\omega,Z)=0$ identically in $Z$.  Writing
$P(t,X,Z)=\sum_\beta P_\beta(t,X)Z^\beta$, some $P_\beta\ne0$ satisfies
$P_\beta(t,U_\omega)=0$.

\emph{The period block.}  The map $\End_{E_T}(V)\to V^h$, $X\mapsto XC$, is a
$\KT$-linear isomorphism, since an $E_T$-linear map is determined by its values
on an $E_T$-basis; both sides have dimension $sh^2=rh$ over $\KT$, the number of
entries of $U_\omega$.  For $\gamma\in G_K$, Lemma~\ref{lem:tower}(b) gives
$P_\beta(t,U\rho_T(\gamma)C)=0$.  Since $\rho_T(G_K)$ is open in
$\Aut_{E_T}(V)$, the matrices $\rho_T(\gamma)C$ fill an open subset of
$V^h=M_{r,h}(\KT)$, so the polynomial $Y\mapsto P_\beta(t,UY)$ vanishes
identically, and so does $P_\beta$, because $U$ is invertible.  This
contradiction proves the lower bound.
\end{proof}

\begin{remark}
\label{rem:F-rank-r1}
For $r=1$, Theorem~\ref{thm:F-rank} is the statement that the Anderson
generating functions of arguments linearly independent over $k$ are
algebraically independent over $\Ci(t)$, which is
\cite[Proposition~5.2(b)]{Bak26a}, proved there by a difference-algebra
argument.  The proof above is a different one, by Kummer theory at $T$.  Its
new content is the case $r\ge2$.
\end{remark}

\section{From functions to numbers}
\label{sec:numbers}

We keep the notation of Section~\ref{sec:functional}.

\subsection{The shifted system}

Let $z_1,\dots,z_b\in\Ci$, $\alpha_i=e(z_i)$, and form the column
\[
  \fg(t)=\bigl(1,\bG_{z_1}(t)^{\mathsf t},\dots,\bG_{z_b}(t)^{\mathsf t}
  \bigr)^{\mathsf t}.
\]
By \eqref{eq:rec} with $j=1$ we have $\sigma\fg=\cA(t)\fg$.
The augmented matrix is block lower triangular with initial
diagonal block $(1)$ and block diagonal linear part on the other
coordinates. In the block for $z_i$ the first $r-1$ rows are
$\sigma G_\ell=G_{\ell+1}$. In its last row the first column of
the augmented matrix contributes $\kappa_r^{-q}\alpha_i^q$ times
the constant coordinate, giving
\begin{equation}\label{eq:last-row}
  \sigma G_r=\kappa_r^{-q}\Bigl((t-\theta^q)G_1
  -\sum_{\ell=1}^{r-1}\kappa_\ell^qG_{\ell+1}+\alpha_i^q\Bigr).
\end{equation}

\begin{proposition}
\label{prop:system}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The entries of $\cA$ are polynomials in $t$ with coefficients in
$\kbar(\alpha_1,\dots,\alpha_b)$, the determinant of the linear part of each
block is $(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$, and $\det\cA$ is their product.
Both $\cA$ and $\cA^{-1}$ are regular and invertible at every
$\theta^{1/q^N}$, $N\ge0$; so the marking $\theta$ is good.
\item The entries of $\fg$ lie in $\Tate$, so $\fg$ lies in the Gauss field,
and the value at the marking of the branch defined by the local Frobenius
continuation is the ordinary value $\fg(\theta)$.
\item On the locus $X$ over $\Fq$ of the tuple
$\xi=(\theta,\kappa_1,\dots,\kappa_r,\alpha_1,\dots,\alpha_b,\bG_{z_1}(\theta),
\dots,\bG_{z_b}(\theta))$, the matrices $\cA^{\pm1}$, with $\theta,\kappa,\alpha$
replaced by the corresponding coordinates, form a regular parameter
presentation of the branch. We suppress the constant observation
coordinate $1$ in $\xi$. Adjoining it identifies the locus with
its graph under the constant function $1$ and adds the identically
zero incidence equation $1-1=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The linear part of a block is a companion matrix whose last row is
\[
  \kappa_r^{-q}\bigl(t-\theta^q,-\kappa_1^q,\dots,-\kappa_{r-1}^q\bigr),
\]
so its determinant is $(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$.  The entries of $\cA^{-1}$
lie in $\kbar(\alpha)[t,(t-\theta^q)^{-1}]$, and $\theta^{1/q^N}\ne\theta^q$
because $\theta$ is transcendental over $\Fq$.

(b) The first assertion is Lemma~\ref{lem:anderson}(a).  Put $R_0=|\theta|$ and
write $\|\cdot\|$ for the supremum norm on the closed disc $|t|\le R_0$; for a
power series $h$ converging there, $\|\sigma^jh\|\le\|h\|^{q^j}$, since $R_0\ge1$.
The entries of $\fg$ converge on a larger disc, and so do those of
$\cB=\cA^{-1}$ and of all $\sigma^j\cB$, whose only poles are at
$\theta^{q^{j+1}}$. Let $M_0=\max(1,\|\cB\|)$ and choose a polynomial
truncation $H$ of $\fg$, with first coordinate $1$, sufficiently
close for \cite[Definition~4.2]{Bak26a} and with
$\delta=\|\fg-H\|<M_0^{-1/(q-1)}$. This is possible since convergence
in the disc norm implies convergence in the Gauss norm, and we may
include the monomials in the chosen $\Fq$-basis of $\Fq(t)$.
From $\fg=\cB\,\sigma\fg$,
\[
  \fg-\cB\,\sigma\cB\cdots\sigma^{N-1}\cB\,\sigma^NH
  =\cB\,\sigma\cB\cdots\sigma^{N-1}\cB\,\sigma^N(\fg-H),
\]
whose norm is at most $M_0^{(q^N-1)/(q-1)}\delta^{q^N}\to0$.  So the iteration
started at the rational seed $H$ converges to $\fg$ uniformly on the disc of
radius $|\theta|$, which contains every $\theta^{1/q^N}$, and the branch value
at $\theta$ is $\fg(\theta)$.

The same estimate holds at the points $x$ near $\xi$ on the fixed-marking
fibre, so the iteration defines the branch $g_x$ there.  Indeed, on that fibre
the marking coordinate is $\theta$, and the entries of
$\cB_x=\cA(x,t)^{-1}$ are polynomials in $t$ and $(t-\theta^q)^{-1}$ whose
coefficients are polynomials in the coordinates of $x$ and in the inverse of
the coordinate $\kappa_r$; as each entry is a finite sum of such coefficients
times fixed functions of $t$, the number $M_x=\max(1,\|\cB_x\|)$ depends
continuously on $x$. Use $H_x=H$ on the original locus. On the
enlarged locus below take $H_x$ with the same monomials and the
corresponding seed coordinates as coefficients. Put
$\Delta_x=\cB_x\,\sigma H_x-H_x$, which also depends continuously on $x$.  At
$x=\xi$ the
identity $\fg=\cB\,\sigma\fg$ gives $\Delta_\xi=\cB\,\sigma(H-\fg)+(\fg-H)$, so
$\|\Delta_\xi\|\le\max(M_0\delta^q,\delta)=\delta<M_0^{-1/(q-1)}$, and by
continuity $\|\Delta_x\|<M_x^{-1/(q-1)}$ for $x$ near $\xi$.  The iterates
$g_{x,N}=\cB_x\,\sigma\cB_x\cdots\sigma^{N-1}\cB_x\,\sigma^NH_x$ satisfy
\[
  g_{x,N+1}-g_{x,N}=\cB_x\,\sigma\cB_x\cdots\sigma^{N-1}\cB_x\,\sigma^N\Delta_x,
\]
of norm at most
$M_x^{(q^N-1)/(q-1)}\|\Delta_x\|^{q^N}
=M_x^{-1/(q-1)}\bigl(M_x^{1/(q-1)}\|\Delta_x\|\bigr)^{q^N}\to0$.  So they
converge uniformly on the disc of radius $|\theta|$ to a solution $g_x$ of
$g_x=\cB_x\,\sigma g_x$. Write $d_x=M_x^{-1/(q-1)}$.
The ultrametric inequality gives $\|g_x-H_x\|\le\|\Delta_x\|<d_x$.
For two solutions $g,g'$ at distance less than $d_x$ we have
$\|g-g'\|\le M_x\|g-g'\|^q$, hence $g=g'$. Thus the solution
in this open ball about $H_x$ is unique. Any other seed at
distance less than $d_x$ from $H_x$ is within $d_x$ of $g_x$,
and iteration from it converges to $g_x$ by the same estimate.

Apart from the constants $0,1$, the coefficients of $H$ are
$e(z_i/\theta^{m+1})^{q^j}$. They are separable algebraic over the
field generated by the marked coordinates, by the equations below.
Carrying them as
additional parameters replaces $\xi$ by a tuple $\xi'$ whose extra
coordinates are algebraic over the field generated by the coordinates of
$\xi$, so the locus $X'$ of $\xi'$ over $\Fq$ has the same dimension as $X$.
The point $\xi$ is a generic point of $X$ over $\Fq$, so it lies outside the
singular locus of $X$, which is a proper closed subset defined over $\Fq$; the
same holds for $\xi'$ and $X'$.

To treat the actual seed coordinates, write $x_0$ for the marking
coordinate and
\[
 \phi_{T^{m+1},x}(W)=\sum_{\ell\ge0}a_\ell(x)W^{q^\ell},
 \qquad a_0(x)=x_0^{m+1},
\]
where the coefficients are obtained by composition from the
coordinates of $x$.  For a seed coordinate $Y$ with marked value
$e(z_i/\theta^{m+1})^{q^j}$ the equation
\[
 P_Y(x,Y)=\sum_{\ell\ge0}a_\ell(x)^{q^j}Y^{q^\ell}
            -\alpha_i(x)^{q^j}=0
\]
holds on $X'$ because it is defined over $\Fq$ and holds at $\xi'$.
Its derivative in $Y$ at the marked point is
$\theta^{(m+1)q^j}\ne0$.  Collect these equations in $P$, omitting
the constant entries $0,1$.  The map $(x,Y)\mapsto(x,P(x,Y))$ in ambient affine
coordinates has invertible derivative there, with diagonal lower
right block.  On a sufficiently small ball its inverse is analytic
\cite[Theorem~2.4 and Remark~2.5(d)]{Glo08}.  Thus the simultaneous
zero germ over $X$ is the graph of analytic functions of $x$.
It contains $X'$ as a germ at $\xi'$.  The graph is smooth of
dimension $\dim X$, and $X'$ is smooth of the same dimension there,
so the germs coincide.  Indeed a proper closed subgerm of the smooth
graph would have smaller dimension.

Projection preserves the marking coordinate and therefore identifies
the fixed-marking fibres locally.  On this fibre compare the seed
$H_{x'}$ on the graph with the fixed seed $H$.  After shrinking,
$\|H_{x'}-H\|<M_x^{-1/(q-1)}$ by continuity.  For either seed the
successive-difference estimate above bounds the distance of its limit
from that seed by the norm of its first difference, strictly less than
$M_x^{-1/(q-1)}$.  The two limits are therefore within this same
strict bound of one another and coincide by uniqueness.  Projection
thus identifies the incidence germs as well, preserving their local
dimensions.

(c) In tuple coordinates with marking $x_0$, the entries of
$\cA^{\pm1}$ are rational over $\Fq$. Solving the shift rows and
then the last row for the first entry of each block gives a
two-sided inverse over the localization inverting $\kappa_r$ and
$t-x_0^q$. A product of powers of these two factors is a common
denominator nonzero at every $(\xi,\theta^{1/q^N})$. Part (a)
gives invertibility there and (b) identifies the required branch.
\end{proof}

The choice of the twisted functions $f^{(1)},\dots,f^{(r)}$ rather than
$f,\dots,f^{(r-1)}$ is what makes the marking good: the unshifted system has
determinant proportional to $t-\theta$, which vanishes at the marking.

\subsection{The exact formula}

\begin{theorem}
\label{thm:exact}
Let $z_1,\dots,z_b\in\Ci$ be linearly independent over $E$, and let $\xi$ and
$X$ be as in Proposition~\ref{prop:system}(c).  Let $p(z)$ be the local
dimension at $\xi$ of the incidence set $\cI$ of Theorem~A of
\cite{Bak26a} for the system $\sigma\fg=\cA\fg$.  Then
\[
 \trdeg_k k\bigl((z_i,e(z_i))_{i=1}^b\bigr)
 \bigl(F_j(z_i):1\le i\le b,\ 1\le j<r\bigr)=rb+p(z).
\]
In particular the left side is at least $rb$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:system}, Theorem~A of \cite{Bak26a} applies.  Its
functional degree is
\[
  D=\trdeg_{\Ci(t)}\Ci(t)(\fg)
  =\trdeg_{\Ci(t)}\Ci(t)(\bG_{z_1},\dots,\bG_{z_b})=rb
\]
by Theorem~\ref{thm:F-rank}.  Since $\theta$ is transcendental over $\Fq$ and
the $\kappa_\ell$ are algebraic over $k$,
\[
  m=\dim X=1+\trdeg_kk\bigl(\alpha,\bG_{z_i}(\theta):i\bigr)
  =1+\trdeg_kk\bigl(\alpha,\bY(z_i):i\bigr),
\]
the last step by Lemma~\ref{lem:anderson}(e).  Formula \eqref{eq:frob-main}
gives $m=1+rb+p(z)$.
\end{proof}

\begin{corollary}
\label{cor:unframed}
For all $u_1,\dots,u_n\in\Ci$,
\[
 \trdeg_k k(u,e(u))\bigl(F_j(u_i):1\le i\le n,\ 1\le j<r\bigr)
 \ge r\,\ell_\phi(u),\qquad
  \trdeg_kk\bigl(u,e(u)\bigr)\ge\ell_\phi(u).
\]
\end{corollary}

\begin{proof}
Choose a subtuple $z$ of $u$ forming an $E$-basis of $\sum_iEu_i$, so that
$z$ has $b=\ell_\phi(u)$ entries.  The field on the left of the first
inequality contains the field of Theorem~\ref{thm:exact} for $z$.  Forgetting
the $(r-1)b$ quasi-logarithms $F_j(z_i)$ lowers the transcendence degree by at
most $(r-1)b$, so $\trdeg_kk(z,e(z))\ge b$, and $k(u,e(u))$ contains $k(z,e(z))$.
\end{proof}

This deduction uses the functional rank of the list $z$ itself; no period
matrix that is not observed is inserted.

\begin{proposition}
\label{prop:periods}
Let $\omega_1,\dots,\omega_h$ be periods forming an $E$-basis of $k\Lambda$.
Then $\cP_\phi$ is generated over $\kbar$ by the coordinates of
$\bY(\omega_1),\dots,\bY(\omega_h)$, and these $rh=r^2/s$ numbers are
algebraically independent over $\kbar$.  In particular $\trdeg_{\kbar}\cP_\phi=r^2/s$.
\end{proposition}

\begin{proof}
For a period $w$, the identity in the proof of Lemma~\ref{lem:change}(c), with
all exponentials equal to zero and $P_a(t,0)=P_b(t,0)=0$, expresses
$\bG_w(\theta)$ as a $\kbar$-linear combination of the $\bG_{\omega_a}(\theta)$;
with Lemma~\ref{lem:anderson}(e) this gives the equality of fields.
Theorem~\ref{thm:exact} for $z=(\omega_1,\dots,\omega_h)$ gives transcendence
degree at least $rh$ for a field generated over $\kbar$ by $rh$ elements.
\end{proof}

The transcendence-degree assertion of Proposition~\ref{prop:periods}
is \cite[Theorem~1.2.2, arXiv v2]{CP12}. Our proof also identifies
the indicated generators and is independent of that theorem.

\section{Proofs of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}}
\label{sec:main}

\subsection{Theorem~\ref{thm:A}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part (i) is Proposition~\ref{prop:periods} and part (ii) is
Corollary~\ref{cor:unframed}.  For (iii) and (iv), let $u=(u_1,\dots,u_n)$,
choose a subtuple $\nu_1,\dots,\nu_d$ of $u$ whose images form an $E$-basis of
$(k\Lambda+\sum_iEu_i)/k\Lambda$, so that $d=d_\phi(u)$, and choose periods
$\omega_1,\dots,\omega_h$ forming an $E$-basis of $k\Lambda$.  The list
$\omega_1,\dots,\omega_h,\nu_1,\dots,\nu_d$ is linearly independent over $E$,
so by Theorem~\ref{thm:exact} and Proposition~\ref{prop:periods}
\[
 \trdeg_k k(\cP_\phi,\nu,e(\nu))
 \bigl(F_j(\nu_i):1\le i\le d,\ 1\le j<r\bigr)\ge r(h+d).
\]
Forgetting the $(r-1)d$ quasi-logarithms at the $\nu_i$, and none of the
quasi-periods, gives
\[
  \trdeg_kk\bigl(\cP_\phi,\nu,e(\nu)\bigr)\ge rh+d .
\]
The fields in
(iii) and (iv) contain these, which proves the two bounds.  If the $u_i$ are
linearly independent over $E$ and $U=\sum_iEu_i$, then
\[
  d=n-\dim_E(U\cap k\Lambda)\ge\max(0,n-h),
\]
and $d=n$ if they are independent modulo $k\Lambda$.  Sharpness is Proposition~\ref{prop:sharp} below.
\end{proof}

The same argument shows that the fields in (iii) and (iv) are algebraic over
the fields generated by $\cP_\phi$ and the data at the $\nu_i$, by
Lemma~\ref{lem:change}(c).

\begin{corollary}[Yu]
\label{cor:yu}
If $z\in\kbar$ is nonzero, then $e_\phi(z)$ is transcendental over $k$; that is,
$\cH_\phi\cap\kbar=\{0\}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:exact} with $b=1$,
$\trdeg_kk(z,e(z),F_1(z),\dots,F_{r-1}(z))\ge r$; if $z$ and $e(z)$ were both
algebraic, only $r-1$ coordinates would remain.
\end{proof}

This is a theorem of Yu \cite[Theorem~5.1, p.~514]{Yu86}; here it is a consequence of
Theorem~\ref{thm:exact}.  The set $\cH_\phi$ is an $E$-vector space: for
$c=db/a(\theta)$ with $b\in\End(\phi)$ and $0\ne a\in A$, $e(db\cdot w)=b(e(w))$,
and $e(w/a(\theta))$ is a root of $\phi_a(X)=e(w)$.  It contains $k\Lambda$.

\begin{proposition}
\label{prop:sharp}
Let $n\ge0$ and $0\le c\le\min(n,h)$.  Let $\omega_1,\dots,\omega_c$ be periods
linearly independent over $E$, let $a_1,\dots,a_{n-c}\in\kbar$ be linearly
independent over $E$, and let $u=(\omega_1,\dots,\omega_c,a_1,\dots,a_{n-c})$.
Then $u$ is linearly independent over $E$,
$\dim_E(k\Lambda\cap\sum_iEu_i)=c$, and equality holds in
Theorem~\ref{thm:A}\textup{(iii)} and \textup{(iv)}.
\end{proposition}

\begin{proof}
If $\sum_ax_a\omega_a+\sum_iy_ia_i$ lies in $k\Lambda$ with $x_a,y_i\in E$, then
$\sum_iy_ia_i\in k\Lambda\cap\kbar\subseteq\cH_\phi\cap\kbar=\{0\}$ by
Corollary~\ref{cor:yu}, so all $y_i$ vanish.  This gives the independence and
the overlap $c$, so $d_\phi(u)=n-c$.  The field $k(\cP_\phi,u,e(u))$ is
generated over $\cP_\phi$ by the $n-c$ values $e(a_i)$, and the field with the
quasi-logarithms by the $r(n-c)$ values $e(a_i)$, $F_j(a_i)$; so the upper
bounds $r^2/s+(n-c)$ and $r^2/s+r(n-c)$ hold.  Elements as in the statement
exist because $\kbar$ has infinite dimension over $E$.
\end{proof}

\subsection{Rank one}
\label{subsec:rank-one}

Let $r=1$.  Then $\phi_T=\theta+\kappa_1\tau$, and for $c\in\kbar$ with
$c^{q-1}=\kappa_1$ the scalar $c$ is an isomorphism from $\phi$ to the Carlitz
module $C$, $C_T=\theta+\tau$, so that $e_\phi(z)=c^{-1}\eC(cz)$ and
$\Lambda_\phi=c^{-1}A\pit$ since $\Lambda_C=A\pit$. Here
$E_\phi=k$, $s=h=1$, the list of quasi-periods is empty and
$\cP_\phi=\kbar(\pit)$.
Theorem~\ref{thm:A}(ii) for $\phi$ is therefore the statement that
$\trdeg_kk(u,\eC(u))\ge\dim_k\sum_iku_i$ for all $u_i\in\Ci$, which is
\cite[Theorem~1]{Bak26a} (Denis's conjecture for the Carlitz module, in
Pellarin's form).  Part (i) is the transcendence of $\pit$, and parts (iii)
and (iv), which coincide, follow from \cite[Theorem~1]{Bak26a} applied,
through the isomorphism $c$, to the tuple $(\pit,c\nu_1,\dots,c\nu_d)$, which
is linearly independent over
$k$.  For $r=1$ the proof of the present paper differs from that of
\cite[Theorem~1]{Bak26a} only in the functional step
(Remark~\ref{rem:F-rank-r1}).

\subsection{Rank two}
\label{subsec:rank-two}

Let $r=2$, so that $F=F_1$, $h=2/s$ and $\cP_\phi=\kbar(\omega_1,\omega_2,
F(\omega_1),F(\omega_2))$ for an $A$-basis $\omega_1,\omega_2$ of $\Lambda$.
For a finite tuple $U$ choose a subtuple $w$ of $U$ that is an $E$-basis of
$\langle U\rangle_E$, and put $p_U=p(w)$, with $p$ as in
Theorem~\ref{thm:exact}.  By Lemma~\ref{lem:change}(c) the field
$k(U,e(U),F(U))$ is algebraic over $k(w,e(w),F(w))$, so
Theorem~\ref{thm:exact} gives $T(U;U)=2r_U+p_U$; in particular $p_U$ does not
depend on the choice of $w$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\emph{Upper bound.}  By Lemma~\ref{lem:change}(c), $U$ is algebraic over $\kbar$
and the $r_U$ entries of $w$, since $E\subset\kbar$; and if $w'$ is a subtuple
of $S$ forming an $E$-basis of $\langle S\rangle_E$, then $F(S)$ is algebraic over
$\kbar(e(U),U,F(w'))$.  Hence $T(U;S)\le\trdeg_kk(e(U))+r_U+r_S$.

\emph{Lower bound.}  Extend $w'$ to a subtuple $w$ of $U$ forming an $E$-basis of
$\langle U\rangle_E$.  By Lemma~\ref{lem:change}(c), $k(U,e(U),F(U))$ is algebraic
over $k(U,e(U),F(S),F(w_i):w_i\notin w')$, so
$T(U;U)\le T(U;S)+(r_U-r_S)$, and therefore
$T(U;S)\ge2r_U+p_U-(r_U-r_S)=r_U+r_S+p_U$.  Comparing with the upper bound for
$S=U$ gives $0\le p_U\le\trdeg_kk(e(U))$.

\emph{Consequences.}  For (a) take $U=(\omega_1,\omega_2,u_1,\dots,u_n)$, so that
$r_U=h+b$; with $S=(\omega_1,\omega_2)$, $r_S=h$ and $T(U;S)=\trdeg_kk(\cP_\phi,
u,e(u))\ge2h+b+p_U\ge4/s+b$; with $S=U$, $T(U;U)=4/s+2b+p_U$.  For (b) take
$S=(\omega_1,\omega_2,u_j:j\in J)$, so that $r_S=h+b_J$.  For (c) take $U=u$,
with $r_U=n$, and $S=\varnothing$ or $S=U$; the last inequality of (c) is
Theorem~\ref{thm:A}(iii).
\end{proof}

For a tuple $u$ of length $n$ put $c=\dim_E(\langle u\rangle_E\cap
k\Lambda)$ and $b=d_\phi(u)$. The attainable pairs are exactly
\[
 b,c\ge0,\qquad c\le 2/s,\qquad b+c\le n
 \qquad (b,c\text{ integers}).
\]
Indeed $b+c=\dim_E\langle u\rangle_E$, with equality to $n$
precisely for independent tuples. Conversely apply
Proposition~\ref{prop:sharp} at length $b+c$ with $c$ independent
periods and $b$ independent algebraic arguments, then append
$n-b-c$ zeros. Padding changes neither the spans nor the generated
fields, since $e(0)=F(0)=0$. Thus for
$U=(\omega_1,\omega_2,u_1,\dots,u_n)$ the two degrees in
Theorem~\ref{thm:B}(a) are $4/s+b$ and $4/s+2b$, respectively,
and $p_U=0$. In fact for every $J$ the same tuple attains
$4/s+b+b_J$ in (b). Only the $b$ endpoints of algebraic
arguments and the $b_J$ selected quasi-logarithms at those
arguments need be adjoined to $\cP_\phi$, giving the reverse bound.
For $s=1,2$ the two bounds in (a) are respectively
$(4+b,4+2b)$ and $(2+b,2+2b)$. Independence modulo periods
gives $b=n$. The case $s=2$ includes inseparable quadratic
multiplication in characteristic two.

\subsection{Iterated values}

\begin{lemma}
\label{lem:relative}
Let $z_1,\dots,z_N\in\Ci$ be linearly independent over $E$ modulo $\cH_\phi$.
Then
\[
  \trdeg_{B_\phi}B_\phi\bigl(e(z_i),\bY(z_i):1\le i\le N\bigr)\ge rN .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: finitely many logarithms.}  Let $w_1,\dots,w_a\in\cH_\phi$ be
linearly independent over $E$.  The list $w_1,\dots,w_a,z_1,\dots,z_N$ is
linearly independent over $E$: in a relation
$\sum_ic_iw_i+\sum_ld_lz_l=0$ with $c_i,d_l\in E$, the element
$\sum_ld_lz_l=-\sum_ic_iw_i$ lies in the $E$-vector space $\cH_\phi$, so all
$d_l$ vanish by the hypothesis on the $z_l$, and then all $c_i$ vanish.  By
Theorem~\ref{thm:exact},
\[
  \trdeg_kk\bigl(e(w),\bY(w),e(z),\bY(z)\bigr)\ge r(a+N).
\]
The $e(w_i)$ lie in $\kbar$, and $\kbar(\bY(w))$ is generated over $\kbar$ by
$ra$ elements, so it has transcendence degree at most $ra$.  Hence
\begin{equation}\label{eq:relative-finite}
  \trdeg_{\kbar(\bY(w))}\kbar\bigl(\bY(w),e(z),\bY(z)\bigr)\ge rN .
\end{equation}

\emph{Step 2: passage to $B_\phi$.}  The field $B_\phi(e(z),\bY(z))$ is
generated over $B_\phi$ by the $(r+1)N$ numbers $e(z_l)$, $z_l$,
$F_j(z_l)$.  Suppose that its transcendence degree over $B_\phi$ is less than
$rN$.  Then each of the finitely many $rN$-element subsets of these $(r+1)N$
numbers satisfies a nonzero polynomial with coefficients in $B_\phi$.  The
coefficients of these finitely many polynomials generate a finitely generated
subfield $B_0$ of $B_\phi$, and every $rN$-element subset is algebraically
dependent over $B_0$, so $B_0(e(z),\bY(z))$ has transcendence degree less
than $rN$ over $B_0$; the same then holds over every field containing $B_0$.
Taking the union of the finite sets of logarithms occurring in
algebraic equations for these generators, we obtain a single
finite $F_0\subset\cH_\phi$ over whose field
\[
 \kbar(F_0)\bigl(F_j(w'):w'\in F_0,\ 1\le j<r\bigr)
 =\kbar\bigl(\bY(w'):w'\in F_0\bigr)
\]
all the generators of $B_0$ are algebraic.
Choose elements $w_1,\dots,w_a$ of $F_0$ forming an
$E$-basis of the $E$-span of $F_0$, which lies in $\cH_\phi$.  For $w'\in F_0$,
Lemma~\ref{lem:change}(c) makes $\bY(w')$ algebraic over
$\kbar(e(w'),e(w_i),\bY(w_i):i)$, and the exponentials $e(w')$, $e(w_i)$ lie
in $\kbar$; so $B_0$ is contained in the algebraic closure of
$\kbar(\bY(w))$.  Since a transcendence degree does not change when the base
field is replaced by its algebraic closure, $\kbar(\bY(w))(e(z),\bY(z))$ has
transcendence degree
less than $rN$ over $\kbar(\bY(w))$, against \eqref{eq:relative-finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Write $B=B_\phi$.  By Corollary~\ref{cor:yu}, $\cH_\phi\cap\kbar=\{0\}$, so the
roots $a_1,\dots,a_n$, being linearly independent over $E$, are linearly
independent over $E$ modulo $\cH_\phi$.  We show by induction on $m\ge0$ that
the values at all vertices of depths $1,\dots,m+1$ are algebraically
independent over $B$.

Assume this for depths $1,\dots,m$ (for $m=0$ there is nothing to assume).
The list of all vertices of depths $0,\dots,m$ is linearly independent over
$E$ modulo $\cH_\phi$: in a relation $\sum_xc_xx\in\cH_\phi$ with $c_x\in E$,
the coefficients and the element of $\cH_\phi$ lie in $B$, as do the roots, so
the induction hypothesis forces $c_x=0$ for every non-root vertex $x$; what
remains is $\sum c_aa\in\cH_\phi\cap\kbar=\{0\}$, so all $c_a=0$.  Let $N$ be the
number of these vertices.  By Lemma~\ref{lem:relative} the field they generate
over $B$ together with their values under $e_\phi,F_1,\dots,F_{r-1}$ has
transcendence degree at least $rN$.  Every vertex of depth $0,\dots,m$ is a root,
which lies in $B$, or a child of an earlier vertex; so this field is generated
over $B$ by the values at the $rN$ vertices of depths $1,\dots,m+1$.  These are
therefore algebraically independent over $B$.  Every finite set of vertices
lies in some finite depth.
\end{proof}

For $r=2$ and the single root $1$, Theorem~\ref{thm:C} says that all nonempty
compositions of $e_\phi$ and $F$ evaluated at $1$ are algebraically independent
over $B_\phi$, hence over $\cP_\phi$; in particular $e_\phi(1)$,
$e_\phi(e_\phi(1))$, \dots\ are algebraically independent over $\cP_\phi$.

\section{Families of Drinfeld modules}
\label{sec:families}

For a Drinfeld module $\phi$ over $\Ci$ of characteristic
$T\mapsto\theta$ with an $A$-basis $\lambda_1,\dots,\lambda_r$
of $\Lambda_\phi$, put $U_\phi=(\bG_{\lambda_1}\ \cdots\ \bG_{\lambda_r})$.
Write $\cA_\phi$ for the companion block in
Proposition~\ref{prop:system}. The coefficient identity
\eqref{eq:rec}, obtained from the exponential equation, works
over $\Ci$ and gives
$\sigma U_\phi=\cA_\phi U_\phi$ and
$\det\cA_\phi=(-1)^{r-1}\kappa_r^{-q}(t-\theta^q)$.
For $\phi$ over $\kbar$, by
Lemma~\ref{lem:anderson}(e) and Proposition~\ref{prop:periods},
$\cP_\phi=\kbar(U_\phi(\theta))$.  For the Carlitz module $C$ with the fixed generator $\pit$ put
$G_C=f_{\pit}^{(1)}$; then $\sigma G_C=(t-\theta^q)G_C$ and $G_C(\theta)=-\pit$, by
Lemma~\ref{lem:anderson}(b) and (d).

\subsection{Two counterexamples}
\label{subsec:counter}

\begin{lemma}
\label{lem:fixed}
The fields $\KT$ and $\LL$ are linearly disjoint over $\QT$ inside $\Ci((t))$.
In particular the elements of $\LL$ fixed by $\sigma$ form the field $\QT$.  For
every field $K\supseteq\Fq$, the fields $\KT$ and $K(t)$ are linearly disjoint
over $\QT$ inside $K((t))$.
\end{lemma}

\begin{proof}
Let $c_1,\dots,c_N\in\KT$ be linearly independent over $\QT$ and suppose
$\sum_ia_ic_i=0$ with $a_i\in\LL$ not all zero.  Clearing a common denominator
we may take $a_i\in\Tate$ with maximal Gauss norm $1$.  The reductions
$\bar a_i$ modulo the maximal ideal of the valuation ring of $\Ci$ are
polynomials over the residue field $\Fbar$, not all zero, and since each $c_i$
has coefficients in $\Fq$ and finitely many negative powers, reduction gives
$\sum_i\bar a_ic_i=0$ in $\Fbar((t))$.  Expanding the finitely many
coefficients of the $\bar a_i$ in an $\Fq$-basis of the finite field they
generate gives a nontrivial relation over $\Fq[t]$, a contradiction.  An element
of $\LL$ fixed by $\sigma$ has its Laurent coefficients in $\Fq$, so lies in
$\LL\cap\KT$, which is $\QT$ by disjointness.  The last assertion is proved in
the same way, expanding the coefficients of a relation over $K[t]$ in an
$\Fq$-basis of the space they span.
\end{proof}

\begin{proposition}
\label{prop:counter1}
Let $\phi_T=\theta+\tau^2$.  Then $\phi$ has rank two, $E_\phi=\mathbb
F_{q^2}(\theta)$ and $s_\phi=2$, so that $1+r_\phi^2/s_\phi=3$ for the pair
$(C,\phi)$.  But $\pit\in\cP_\phi$, so
$\trdeg_{\kbar}\cP_C\cP_\phi=\trdeg_{\kbar}\cP_\phi=2$.
\end{proposition}

\begin{proof}
Every $\zeta\in\mathbb F_{q^2}$ commutes with $\phi_T$, so
$E_\phi\supseteq\mathbb F_{q^2}(\theta)$, and $s_\phi$ divides $r=2$.  By
Proposition~\ref{prop:system}(a), $\sigma\det U_\phi=-(t-\theta^q)\det U_\phi$.
Let $c\in\kbar$ with $c^{q-1}=-1$; then $\det U_\phi/(cG_C)\in\LL$ is fixed by
$\sigma$, hence lies in $\QT$ by Lemma~\ref{lem:fixed}, and it is nonzero by
Lemma~\ref{lem:tower}(a).  Its zeros and poles lie in $\Fbar$, and $\theta$ is
transcendental, so evaluating at $t=\theta$ gives $\pit\in\kbar(U_\phi(\theta))
=\cP_\phi$.  By Proposition~\ref{prop:periods}, $\trdeg\cP_\phi=r^2/s=2$.
Explicitly, $\phi$ is the Carlitz module of $\mathbb F_{q^2}[T]$, its lattice is
$\mathbb F_{q^2}[\theta]\omega$, and $\cP_\phi=\kbar(\omega,F_1(\omega))$, since
$F_1(\zeta\omega)=\zeta^qF_1(\omega)$.
\end{proof}

\begin{remark}
\label{rem:legendre}
The argument applies to every Drinfeld module $\phi$ over $\kbar$: with
$c^{q-1}=(-1)^{r-1}\kappa_r^{-q}$, the quotient $\det U_\phi/(cG_C)$ lies in
$\QT^\times$, and so $\pit\in\cP_\phi$.  Hence for every family of $n\ge2$
Drinfeld modules over $\kbar$,
$\trdeg_{\kbar}\cP\le\sum_ir_i^2/s_{\phi_i}-(n-1)$; for example, for the Carlitz
module and a rank-two module without complex multiplication the naive count is
$5$ and the true value is at most $4$.  On Tate modules the same computation
says that the determinant characters of all Drinfeld modules agree on an open
subgroup (Section~\ref{subsec:thmE}).
\end{remark}

\begin{proposition}
\label{prop:counter2}
Let $\Psi_S=\theta^{1/p}+\tau$, a Drinfeld $\Fq[S]$-module of rank one with
characteristic map $S\mapsto\theta^{1/p}$, and let $\chi$ be its restriction
to $A$ along $T=S^p$, so that $\chi_T=\Psi_S^{\circ p}$.  Then $\chi$ has rank
$p$, $E_\chi=k^{1/p}$, $e_\chi(z)^p=\eC(z^p)$, and
$\Lambda_\chi=\Fq[\theta^{1/p}]\,\pit^{1/p}$.  For every nonzero $z\in\kbar$,
$d_C(z^p)=d_\chi(z)=1$, but the four numbers $z^p$, $\eC(z^p)$, $z$, $e_\chi(z)$
generate over $\cP_C\cP_\chi$ a field of transcendence degree at most one.
\end{proposition}

\begin{proof}
The constant term of $\chi_T$ is $\theta$, its $\tau$-degree is $p$, and
$\Psi_S$ commutes with it, so $E_\chi\supseteq k(\theta^{1/p})$, of degree $p$
over $k$, and $s_\chi$ divides $p$.  The exponential of $\Psi$ satisfies
$e_\Psi(\theta z)=\chi_T(e_\Psi(z))$, so $e_\chi=e_\Psi$.  The $p$-th power of
the polynomial $\Psi_S(x)=\theta^{1/p}x+x^q$ is $\theta x^p+x^{qp}=C_T(x^p)$;
hence $w\mapsto e_\Psi(w^{1/p})^p$ is an $\Fq$-linear entire function with
derivative one satisfying the functional equation of $\eC$, and equals $\eC$.
Thus $e_\chi(z)^p=\eC(z^p)$ and $\Lambda_\chi=\{z:z^p\in A\pit\}$.  For
$0\ne z\in\kbar$, $z^p\notin k\pit$ and $z\notin k\Lambda_\chi=k^{1/p}\pit^{1/p}$
because $\pit$ is transcendental; so $d_C(z^p)=d_\chi(z)=1$.  The field in
question is generated over $\cP_C\cP_\chi$ by $e_\chi(z)$.
\end{proof}

So the inequality $\trdeg_kk(\cP,u,e(u))\ge\trdeg\cP+\sum_id_{\phi_i}(u_{i\bullet})$
fails for the pair $(C,\chi)$, which is not isogenous since the ranks differ;
the directions $z^p$ and $z$ coincide under the comparison
$P(x)=x^p$. Indeed $P\circ\Psi_S=C_T\circ P$, so iteration gives
$P\circ\chi_T=C_{T^p}\circ P$. On constants the comparison sends
$a\in\Fq$ to $a^p$. Thus it changes the coefficient action and
does not give an $A$-morphism $\chi\to C$.
Also $\pit\in\cP_\chi$, so the pure part
of the naive count for $(C,\chi)$ is $1+p$, while
$\trdeg\cP_C\cP_\chi=\trdeg\cP_\chi=p$ by Proposition~\ref{prop:periods}.

\subsection{A descent lemma for rational Frobenius systems}

\begin{lemma}
\label{lem:descent}
Let $K$ be a field finitely generated over $\Fq$, and let $\sigma$ act on
$K((t))$ by the $q$-th power on coefficients, fixing $t$.  Let
$M\in\Mat_N(K(t))$ be regular at $t=0$, and let $Y\in K((t))^N$, with its
coefficients in $K$ itself, satisfy $\sigma Y=MY$.  Then there are a finite
extension $K'/K$, vectors $Y_1,\dots,Y_b\in K'(t)^N$ and elements
$c_1,\dots,c_b\in\KT$, linearly independent over $\QT$, such that
\[
  Y=\sum_{\ell=1}^bc_\ell Y_\ell\qquad\text{and}\qquad
  \sigma Y_\ell=MY_\ell\quad(1\le\ell\le b).
\]
\end{lemma}

The conclusion is not that $Y$ is rational: a nonrational $h\in\OT$ satisfies
$\sigma h=h$.

\begin{proof}
Multiplying by a power of $t$, which $\sigma$ fixes, we may assume
$Y\in K[[t]]^N$.  Write $M=P/D$ with $P\in\Mat_N(K[t])$, $D\in K[t]$ and
$D(0)=1$, so that
\begin{equation}\label{eq:DY}
  D\,\sigma Y=PY ,
\end{equation}
and enlarge $K$ by a finite extension so that $D$ splits over $K$.  We use the
valuations $v\in\cV$ and the conjugates of Section~\ref{sec:northcott}, for
this enlarged field.

\emph{Step 1: growth of coefficients.}  Write $Y=\sum_{n\ge0}y_nt^n$ and let
$y^{[q]}$ denote the entrywise $q$-th power.  By \eqref{eq:DY},
$y_n^{[q]}=\sum_{i\ge0}P_iy_{n-i}-\sum_{j\ge1}D_jy_{n-j}^{[q]}$.  For a fixed
valuation and conjugate put $L_n=\log^+\|y_n\|$ and
$L^*_{n-1}=\max_{k<n}L_k$ (zero for $n=0$).  Then
$qL_n\le C_v+\max(L_n,qL^*_{n-1})$ with $C_v$ independent of $n$, so
$L_n\le L^*_{n-1}+C_v/(q-1)$.  Hence $Y$ has a positive radius of convergence at
every valuation and conjugate, and at the valuations where all coefficients of
$D$ and $P$ are integral in every conjugate, $C_v=0$ and every $y_n$ is
integral.  It remains to treat the finitely many other valuations.

\emph{Step 2: continuation to the open unit disc.}  Fix such a valuation and a
conjugate, and work in the completion of an algebraic closure, which is
perfect.  From $\sigma Y=MY$ we get $Y=M^{(-1)}Y^{(-1)}$, and by iteration
\begin{equation}\label{eq:iterate-back}
  Y=M^{(-1)}M^{(-2)}\cdots M^{(-j)}\,Y^{(-j)} .
\end{equation}
If $\rho>0$ is a radius of convergence of $Y$, then $Y^{(-j)}$ converges on
$|t|<\rho^{1/q^j}$, and the right side is meromorphic there, with possible poles
only at the points $b^{1/q^i}$, $1\le i\le j$, where $D(b)=0$; note $b\ne0$ since
$D(0)=1$.  The identities for different $j$ agree as formal series, so $Y$
extends meromorphically to the open unit disc.  For a given point $a$ with
$|a|<1$ and a given root $b$, at most one $i$ satisfies $b^{1/q^i}=a$, since the
absolute values $|b|^{1/q^i}$ are distinct when $0<|b|<1$.  Hence every pole of
an entry of $Y$ in the open unit disc has order at most $\deg D$.

\emph{Step 3. Exclusion of late poles.} Let $K_v$ be the completion
at the chosen prolongation and conjugate. Its value group for the
extended base valuation is discrete, since the extension is finite.
Write $w$ for the positive rescaling with $w(K_v^\times)=\mathbb Z$.
For a root $b\in K$ of $D$ with $0<|b|<1$ put $a_j=b^{1/q^j}$
and $e_j=[K_v(a_j):K_v]$. This is a purely inseparable degree,
so $e_j$ is a power of $p$ and $a_j^{e_j}\in K_v$. Hence
\[
 0<w(a_j^{e_j})=e_j w(b)/q^j\in\mathbb Z,\qquad
 e_j\ge q^j/w(b)\longrightarrow\infty .
\]
A nonzero power series $G$ over $K_v$ converging at $a_j$ and
vanishing there has order at $a_j$ divisible by $e_j$: write
$G(t)=\sum_{i<e_j}t^iG_i(t^{e_j})$, let $l$ be the least order of the nonzero
$G_i$ at $a_j^{e_j}$, and use $t^{e_j}-a_j^{e_j}=(t-a_j)^{e_j}$ and the linear
independence of $1,a_j,\dots,a_j^{e_j-1}$ over $K_v$; the order is $e_jl$.
Multiply $Y$ by a polynomial $J_0$ over $K$ clearing all the finitely many
candidate poles $b'^{1/q^i}$ of absolute value at most $|a_j|$; then $J_0Y$
converges on a disc containing $a_j$ and has coefficients in $K_v$, and $J_0$,
a polynomial over $K_v$, also has order at $a_j$ divisible by $e_j$.  Hence a
pole of $Y$ at $a_j$ has order divisible by $e_j$; by Step 2 it is at most
$\deg D$, so there is no pole at $a_j$ once $e_j>\deg D$.  So $Y$ has only
finitely many poles in the open unit disc at this valuation and conjugate.

\emph{Step 4: one denominator.}  There are finitely many valuations and
conjugates to consider, so a single nonzero polynomial $J\in K[t]$, a product
of powers of polynomials $t^{q^i}-b$, clears all these poles.  Then $Z=JY$ is
analytic on the open unit disc at each of them, its coefficients are integral
at all but finitely many valuations, and $\sigma Z=NZ$ with $N=(\sigma J/J)M$
rational over $K$.

\emph{Step 5: bounded coefficients.}  For $0<\varrho<1$ let $\|\cdot\|_\varrho$ be
the Gauss norm on the disc of radius $\varrho$.  Write $N=N_1/N_0$ with
polynomial $N_1$ and scalar polynomial $N_0$.  Then
$\|Z\|_\varrho^q=\|\sigma Z\|_{\varrho^q}$ and
$\|N_0\|_{\varrho^q}\|\sigma Z\|_{\varrho^q}=\|N_1Z\|_{\varrho^q}\le
\|N_1\|_{\varrho^q}\|Z\|_\varrho$, so for $Z\ne0$
\[
  \|Z\|_\varrho^{q-1}\le\|N_1\|_{\varrho^q}/\|N_0\|_{\varrho^q},
\]
which is bounded as $\varrho\to1$; zeros of $N_0$ inside the disc do not matter
for Gauss norms.  Letting $\varrho\to1$ bounds all Taylor coefficients of $Z$ at
this valuation and conjugate.

\emph{Step 6: conclusion.}  By Steps 1 and 5 and Lemma~\ref{lem:northcott}, the
entries of all Taylor coefficients of $Z$ lie in a finite subset of $K$.  Let
$\varepsilon_1,\dots,\varepsilon_\mu$ be an $\Fq$-basis of its span; then every
entry of $Z$ is $\sum_\nu\varepsilon_\nu h_\nu(t)$ with $h_\nu\in\OT$.  Dividing by
$J$ and by the preliminary power of $t$, and choosing a $\QT$-basis
$c_1,\dots,c_b$ of the span of the finitely many series $h_\nu$ so obtained, we
get $Y=\sum_\ell c_\ell Y_\ell$ with $Y_\ell\in K(t)^N$.  Then
$\sum_\ell c_\ell(\sigma Y_\ell-MY_\ell)=0$, and Lemma~\ref{lem:fixed} gives
$\sigma Y_\ell=MY_\ell$.
\end{proof}

\begin{remark}
\label{rem:descent-sharp}
The hypothesis that the coefficients of $Y$ lie in a finitely generated field
cannot be dropped.  The function $f=f_{\pit}$ of the Carlitz module satisfies
$\sigma f=(t-\theta)f$, and $t-\theta$ is regular at $0$.  If $y\in K'(t)$
satisfied $\sigma y=(t-\theta)y$ and $y\ne0$, then $g(a)=\ord_ay$ would satisfy
$g(a^{1/q})-g(a)=\delta_{a,\theta}$, so $g$ would be constant on each half of the
infinite orbit of $\theta$ under $a\mapsto a^q$, with constants differing by one,
and $y$ would have infinitely many zeros or poles.  So the lemma would force
$f=0$; it does not apply because the coefficients
$\eC(\pit/\theta^{m+1})$ generate an infinite extension of $k$.
\end{remark}

\subsection{Intertwiners and isogenies}

\begin{lemma}
\label{lem:intertwiner}
Let $\phi$ and $\phi'$ be Drinfeld $A$-modules of ranks $r$ and $r'$ defined over
a field $K\subset\Ci$ finitely generated over $k$.  Suppose that there is a
nonzero $D\in M_{r',r}(\OmT)$ with $D\rho_\phi(\gamma)=\rho_{\phi'}(\gamma)D$ for
all $\gamma$ in an open subgroup of $G_K$.  Then there is a nonzero morphism
$\phi\to\phi'$ defined over a finite extension of $K$; in particular $r=r'$.
\end{lemma}

\begin{proof}
The intertwining conditions are linear equations over $\KT$ in the entries of
$D$, so there is a nonzero solution over $\KT$; and replacing $K$ by a finite
separable extension we may assume the open subgroup is $G_K$.  Put
$Z=U_{\phi'}DU_\phi^{-1}$.  By Lemma~\ref{lem:tower}, $\gamma Z=Z$ for
$\gamma\in G_K$, so $Z$ has its coefficients in $K$, and
$\sigma Z=\cA_{\phi'}Z\cA_\phi^{-1}$.  The matrices $\cA_\phi^{\pm1}$,
$\cA_{\phi'}^{\pm1}$ are regular at $t=0$, since $\theta^q\ne0$.  By
Lemma~\ref{lem:descent} applied to the vectorized equation there is a nonzero
$Z_0$ over $K'(t)$, $K'/K$ finite, with $\sigma Z_0=\cA_{\phi'}Z_0\cA_\phi^{-1}$.

Let $\cA^0_\phi$ be the companion matrix whose first $r-1$ rows are shifts and
whose last row is $\kappa_r^{-1}(t-\theta,-\kappa_1,\dots,-\kappa_{r-1})$, so that
$\cA_\phi=\sigma\cA^0_\phi$, and similarly for $\phi'$.  Then
$B=(\cA^0_{\phi'})^{-1}Z_0\cA^0_\phi$ is nonzero and
\begin{equation}\label{eq:horizontal}
  \sigma B=\cA^0_{\phi'}B(\cA^0_\phi)^{-1}.
\end{equation}
Let $a\notin\Fbar$ be a finite point.  The order of $\sigma B$ at $a^q$, the
minimum of the orders of the entries, equals the order of $B$ at $a$; and if
$a^q\ne\theta$, the matrices $\cA^0$ and their inverses are regular and
invertible at $a^q$, so the right side of \eqref{eq:horizontal} has the same
order at $a^q$ as $B$.  Hence the order of $B$ is constant on each of the two
infinite halves of the orbit $\{a^{q^n}:n\in\mathbb Z\}$ separated by the edge
ending at $\theta$, and since $B$ is rational it has no pole at $a$.  So the
poles of $B$ lie in $\Fbar$, and multiplying by a nonzero element of $\Fq[t]$,
which $\sigma$ fixes, we may assume $B$ is a polynomial matrix.

Let $M_\phi=K'\{\tau\}$, with $K'[t]$ acting by $c\,t^j\cdot m=c\,m\,\phi_{T^j}$.
Comparing $\tau$-degrees shows that $M_\phi$ is a free $K'[t]$-module with basis
$1,\tau,\dots,\tau^{r-1}$, and from
$\tau^r=\kappa_r^{-1}(t-\theta)\cdot1-\sum_{i<r}\kappa_r^{-1}\kappa_i\tau^i$ the
matrix of left multiplication by $\tau$ in this basis, in row convention, is
$\cA^0_\phi$.  The relation \eqref{eq:horizontal} for the polynomial matrix $B$
says exactly that $B$ is the matrix of a $K'[t]$-linear map
$\mathsf f\colon M_{\phi'}\to M_\phi$ commuting with left multiplication by
$\tau$.  Such a map is left $K'\{\tau\}$-linear, so $\mathsf f(m)=mb$ with
$b=\mathsf f(1)\ne0$, and $K'[t]$-linearity at $m=1$ reads $\phi'_Tb=b\phi_T$.
So $b$ is a nonzero morphism $\phi\to\phi'$ over $K'$.
\end{proof}

Alternatively, after passage to the finite extension corresponding
to the open subgroup, with corresponding field $L$, descend the linear system to $\KT$ as above.
Multiplication by a sufficiently large power of $t$ gives a
nonzero integral intertwiner. The Tate homomorphism comparison
identifies $\operatorname{Hom}_{\OT[G_L]}(T_T\phi,T_T\phi')$ with
the scalar extension to $\OT$ of the module of morphisms over
that field. Thus there is a nonzero morphism. The field is
finitely generated and $(T)$ is away from the characteristic.
For the comparison, the credit to Taguchi and the Drinfeld
corollary see \cite[\S0, pp.~154--155, Remark~(ii), and
\S2, p.~157, Corollary]{Tam94}. We use the direct proof above.

\subsection{The pure comparison}

Let $\phi_1,\dots,\phi_n$ be Drinfeld modules over $\kbar$ of ranks $r_i$, with
chosen lattice bases, let $K_0\subset\kbar$ be finite over $k$ and contain the
coefficients of the $\phi_i$ and of their endomorphisms, and let
\[
  \rho=(\rho_1,\dots,\rho_n)\colon G_{K_0}\to\cG_{\rm amb}(\KT),\qquad
  \cG_{\rm amb}=\prod_i\GL_{r_i}.
\]
Let $H\subseteq\cG_{\rm amb}$ be the identity component of the Zariski closure of
$\rho(G_{K_0})$ over $\OmT$, and $g_*=\dim H$.  A finite-index subgroup of
$\rho(G_{K_0})$ has the same identity component of its closure, so $H$ and
$g_*$ do not change if $K_0$ is replaced by a finite extension, and they do not
change, up to conjugation, if the lattice bases are changed or a $\phi_i$ is
replaced by an isogenous module.  We replace $K_0$ by a finite extension so that
the Zariski closure of $\rho(G_{K_0})$ is connected.

\begin{lemma}
\label{lem:orbit}
Let $\phi_1,\dots,\phi_n$ be Drinfeld modules defined over a field
$K\subset\Ci$ finitely generated over $k$, and let $H_K$ be the Zariski closure
of $\rho(G_K)$.  Then
$\trdeg_{\Ci(t)}\Ci(t)(U_{\phi_1},\dots,U_{\phi_n})\ge\dim H_K$.
\end{lemma}

\begin{proof}
Let $\fa\subset\Ci(t)[X]$ be the ideal of polynomial relations of
$U=(U_{\phi_i})_i$, in matrix indeterminates $X$.  By
Lemmas~\ref{lem:tower} and~\ref{lem:descent-coef}, and since $\fa$ is finitely
generated, $\fa$ is generated by polynomials with coefficients in $K_1(t)$ for a
finite separable extension $K_1$ of $K$.  For $\gamma\in G_{K_1}$ these are
satisfied by $\gamma U=U\rho(\gamma)$.  So the locus of $U$ over $\Ci(t)$,
extended to an algebraic closure $\mathfrak M$ of $\Ci((t))$, contains
$U\rho(\gamma)$ for all $\gamma\in G_{K_1}$, hence $U\cdot H'$, where $H'$ is the
Zariski closure of $\rho(G_{K_1})$, of dimension $\dim H_K$.  Since $U$ is
invertible, this has dimension $\dim H_K$.
\end{proof}

\begin{theorem}
\label{thm:pure}
$\trdeg_{\Ci(t)}\Ci(t)(U_{\phi_1},\dots,U_{\phi_n})=g_*$, and
$\trdeg_{\kbar}\cP=g_*$ for the compositum $\cP$ of the $\cP_{\phi_i}$.
\end{theorem}

\begin{proof}
The lower bound is Lemma~\ref{lem:orbit}.  For the upper bound we first describe
$H$.  For each $i$ put $E_i=E_{\phi_i}$, let $m_i$ be the inseparable degree of
$E_i/k$, and $h_i=r_i/s_{\phi_i}$.  The separable closure $E_i^{\rm s}$ of $k$ in
$E_i$ has $E_i=E_i^{\rm s}(\theta^{1/m_i})$ (Lemma~\ref{lem:normal}(a) below), so
\[
  E_i\otimes_k\OmT\cong\prod_\eta\OmT[\epsilon]/(\epsilon^{m_i}),
\]
the product over the $k$-embeddings $\eta$ of $E_i^{\rm s}$ into $\OmT$, with
$\epsilon=\theta^{1/m_i}\otimes1-1\otimes t^{1/m_i}$.  Accordingly
$V_i\otimes\OmT=\bigoplus_\eta V_{i,\eta}$, each $V_{i,\eta}$ free of rank $h_i$
over $\OmT[\epsilon]/(\epsilon^{m_i})$, and the centralizer of $\End(\phi_i)$ is
$\prod_\eta\GL_{h_i}(\OmT[\epsilon]/(\epsilon^{m_i}))$.  The projection of $H$
to this centralizer is onto.  Indeed, the centralizer is obtained by extension
of scalars from the group $\Aut_{E_{i,T}}(V_i)$ of units of the
$\KT$-algebra $\End_{E_{i,T}}(V_i)$, where $E_{i,T}=E_i\otimes_k\KT$; this group
is the complement of the hypersurface $\det=0$ in the affine space
$\End_{E_{i,T}}(V_i)$ over $\KT$.  By Corollary~\ref{cor:open},
$\rho_i(G_{K_0})$ is open in $\Aut_{E_{i,T}}(V_i)$, so it contains a set
$1+t^NL$ for an $\OT$-lattice $L$ of $\End_{E_{i,T}}(V_i)$; in the linear
coordinates of an $\OT$-basis of $L$ this set is a product of infinite sets,
and by the one-variable zero bound, as in the proof of
Theorem~\ref{thm:F-rank}, no nonzero polynomial over $\OmT$ vanishes on it.
Hence the Zariski closure of $\rho_i(G_{K_0})$ over $\OmT$ is the whole
centralizer.  The projection of $H$, the Zariski closure of $\rho(G_{K_0})$,
is a closed subgroup of the centralizer containing $\rho_i(G_{K_0})$, so it is
the whole centralizer.
Let
$H_0$ be the image of $H$ in the product of the reduced blocks
$\GL_{h_i}(\OmT)$, obtained by $\epsilon\mapsto0$, indexed by $j=(i,\eta)$.  The
kernel of $H\to H_0$ is unipotent; $H_0$ is connected, maps onto every
$\GL_{h_i}(\OmT)$, and is reductive, since its unipotent radical maps to a
connected normal unipotent subgroup of each $\GL_{h_i}$, which is trivial.

We use the construction in Chevalley's theorem
\cite[Chapter~II, Theorem~5.1 and the following lemma, pp.~89--90]{Bor91}.
Let $V_L$ be the $\Fq$-space of polynomials of total degree at most
$L$ in all the matrix entries of $\cG_{\rm amb}$, acted on by
$(R_g f)(X)=f(Xg)$.  This is a representation over $\Fq$ since the
substitution is linear in $X$.  The coordinate ring over $\OmT$ is
obtained from the polynomial ring by inverting the block determinants.
Clear these unit denominators in finitely many generators of $I(H)$
and take $L$ at least the maximum of the resulting degrees, taking
$L=0$ for the zero ideal.  Then
\[
 U_H=I(H)\cap(V_L\otimes_{\Fq}\OmT)
\]
generates $I(H)$.  Right translation by $H$ preserves $U_H$.
Conversely, if $R_g$ preserves $U_H$, then
$f(g)=(R_g f)(1)=0$ for every $f\in U_H$, so $g\in H$.
This argument works over every extension of $\OmT$.

Put $d=\dim_{\OmT}U_H$, $W=\bigwedge^d V_L$ and choose
$0\ne v\in\bigwedge^d U_H\subset W\otimes_{\Fq}\OmT$.
The line $\OmT v$ has stabilizer $H$, since $u\in U_H$ exactly
when $u\wedge v=0$.  For $d=0$ the line is the zeroth exterior power
and $H=\cG_{\rm amb}$.

Write $\chi$ for the character of $H$ on this line and $\delta_j$
for the determinant on reduced block $j=(i,\eta)$.  We show that
$\chi^c=\prod_j\delta_j^{a_j}$ for some $c>0$ and $a_j\in\mathbb Z$.
Let $Z_0$ be the maximal central torus of $H_0$.  Its coordinates
are scalars $\varsigma_j$, since $H_0$ projects onto each block group.
The block scalar map $s$ that acts by $\varsigma_j$ on the whole
$V_{i,\eta}$ takes $Z_0$ into $H$.  Indeed, take $p^u\ge m_i$ for all $i$.
For $z\in Z_0(\OmT)$ choose a $p^u$-th root $z'$ in the torus and
lift $z'$ to $g\in H(\OmT)$.  On block $j$ the difference
$g-\varsigma_j(z')I$ has entries in $(\epsilon)$, so its $p^u$-th
power is zero and $g^{p^u}=s(z)$.  This proves the assertion since
$Z_0$ is reduced.

As $Z_0$ is a closed subtorus of the product of scalar tori, its
characters are generated by the $\varsigma_j$.  Thus $\chi\circ s$
is a product of powers of these coordinates.  Since
$\delta_j\circ s=\varsigma_j^{h_i}$, taking $c$ divisible by all
$h_i$ gives the desired equality on $s(Z_0)$.  It holds on the
kernel of $H(\OmT)\to H_0(\OmT)$ because every element there has
$p$-power order, and on commutators because both sides are characters.
The subgroup where the characters agree has closed image in $H_0$
\cite[Proposition~1.68]{Mil17}.  Its image contains $Z_0$ and all
commutators, hence the derived group.  These generate $H_0$ by
reductivity \cite[Proposition~21.60 and its proof]{Mil17}.  Since
the subgroup also contains the kernel on points, equality holds on
all of $H(\OmT)$ and thus on the reduced group $H$.

Let $D_i$ be the standard $\Fq$-representation of the $i$-th factor,
so that $D_i\otimes_{\Fq}\OmT$ identifies in our basis with
$\bigoplus_\eta V_{i,\eta}$.  The subspace
$\epsilon^{m_i-1}V_{i,\eta}$ and the quotient
$V_{i,\eta}/\epsilon V_{i,\eta}$ both carry reduced block $j$.
Taking the top exterior power of the former and of the dual of the
latter realizes $\delta_j$ and $\delta_j^{-1}$ on lines in
$\bigwedge^{h_i}D_i$ and $\bigwedge^{h_i}(D_i^\vee)$ after scalar
extension.  Here we dualize the projection from the full standard
space onto the indicated quotient.
Let $W'$ be the tensor product over $\Fq$ of the corresponding
ambient exterior powers, with repetitions and with the trivial
representation for the empty product.  In $W'\otimes_{\Fq}\OmT$ take
$0\ne b_0$ in the tensor product of the indicated lines, so that $H$
acts on $b_0$ by $\chi^{-c}$.
In $\cR=W^{\otimes c}\otimes W'$ the vector
$v^{\otimes c}\otimes b_0$ is fixed by $H$.  Every element fixing this
nonzero pure tensor preserves its first factor line $\OmT v$, so
its stabilizer is exactly $H$.

The fixed space after scalar extension is the common kernel of
$\cR(\rho(\gamma))-1$ for $\gamma\in G_{K_0}$, by density.
These matrices are over $\KT$ and finitely many rows span their row
space.  Choose a basis $w_1,\ldots,w_N$ of the kernel over $\KT$.
It remains a basis after scalar extension.  Its pointwise
stabilizer is $H$, since fixing the basis
fixes the tensor above.  Put $Y_\nu=\cR(U)w_\nu$ for
$U=(U_{\phi_i})_i$.  By Lemma~\ref{lem:tower},
$\gamma Y_\nu=\cR(U)\cR(\rho(\gamma))w_\nu=Y_\nu$.
The Laurent coefficients lie in $K_0^{\rm sep}$ by that lemma and
the invertibility of the constant matrices $U_{\phi_i}(0)$.  Being
fixed, they lie in $K_0$.
Since $\cR$ is defined over $\Fq$ and $\sigma$ fixes $\KT$,
$\sigma Y_\nu=\cR(\cA)Y_\nu$ for $\cA=(\cA_{\phi_i})_i$.
The matrix $\cR(\cA)$ is rational over $K_0$ and regular at $t=0$,
even for the dual factors, since every $\cA_{\phi_i}$ is regular
and invertible there.
By Lemma~\ref{lem:descent}, after a finite extension $K'$ of $K_0$ and
the choice of a common $\QT$-basis $c_1,\dots,c_b$ of the elements needed for all
$\nu$ and of the entries of the $w_\nu$, we have $w_\nu=\sum_\ell c_\ell w_{\nu\ell}$
with $w_{\nu\ell}\in\QT^{\dim\cR}$ and $Y_\nu=\sum_\ell c_\ell B_{\nu\ell}$ with
$B_{\nu\ell}\in K'(t)^{\dim\cR}$.  Then
$\sum_\ell c_\ell(\cR(U)w_{\nu\ell}-B_{\nu\ell})=0$ with coefficients in $\LL$,
and Lemma~\ref{lem:fixed} gives
\begin{equation}\label{eq:fixed-tensor}
  \cR(U)w_{\nu\ell}=B_{\nu\ell}(t)\qquad\text{for all }\nu,\ell .
\end{equation}
These are algebraic equations over $\Ci(t)$ satisfied by $U$.  Every invertible
$X$ over $\mathfrak M$ satisfying them has $\cR(X)w_\nu=\cR(U)w_\nu$ for all
$\nu$, so $U^{-1}X\in H$.  Hence the locus of $U$ over $\Ci(t)$, whose
invertible points are dense in it, has dimension at most $\dim H$.

For the second assertion apply \eqref{eq:frob-main} to the system
$\sigma U=\cA U$, flattened, with the tuple $\xi$ consisting of $\theta$, the
coefficients of the $\phi_i$ and the entries of $U(\theta)$; by
Proposition~\ref{prop:system} the marking is good and the branch value is
$U(\theta)$.  All coordinates of $\xi$ other than $\theta$ and $U(\theta)$ are
algebraic over $k$, so on the fixed-marking fibre they are locally constant, the
observations are then determined, and the incidence is the point $\xi$; so
$p_0=0$ and $\trdeg_kk(U(\theta))=g_*$.  Finally $\cP=\kbar(U(\theta))$.
\end{proof}

\subsection{Removing the inseparable part of the endomorphism field}
\label{subsec:normalize}

For a Drinfeld module $\psi$ and a power $m$ of $p$ we write $\psi^{[m]}$ and
$\psi^{[1/m]}$ for the modules obtained by raising the coefficients of $\psi_T$
to the powers $m$ and $1/m$.  Raising coefficients to a power of $p$ is a ring
homomorphism of $\kbar\{\tau\}$.

\begin{lemma}
\label{lem:normal}
Let $\phi$ be a Drinfeld module of rank $r$ over $\kbar$, $E=E_\phi$, and let $m$
be the inseparable degree of $E/k$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\theta^{1/m}\in E$; the field $E^m=\{x^m:x\in E\}$ is the separable
closure $E^{\rm s}$ of $k$ in $E$; and $E=E^{\rm s}(\theta^{1/m})$.
\item Let $\cO_E$ be the integral closure of $\Fq[\theta]$ in $E$.  Then
$\Lambda^*=\cO_E\Lambda_\phi$ is the period lattice of a Drinfeld module
$\phi^*$ over $\kbar$, there is an isogeny $\phi\to\phi^*$ with differential
$1$, and $d\End(\phi^*)=\cO_E$.  The stabilizer of $k\Lambda_\phi$ in $\Ci$ is
$E$.
\item There is a Drinfeld $\Fq[S]$-module $\Psi$ over $\kbar$ of rank $r/m$, with
characteristic map $S\mapsto\theta^{1/m}$, such that $\phi^*_T=\Psi_S^{\circ m}$.
The module $\psi=\Psi^{[m]}$, with $\psi_T=(\Psi_S)^{[m]}$, is a Drinfeld
$A$-module over $\kbar$ of rank $r/m$ with $e_\psi(z^m)=e_{\phi^*}(z)^m$,
$\Lambda_\psi=\{\lambda^m:\lambda\in\Lambda^*\}$ and $E_\psi=E^m$, which is
separable over $k$.
\item Conversely, if $\psi$ is a Drinfeld module of rank $n$ over $\kbar$ with
$E_\psi/k$ separable and $m$ is a power of $p$, then
$\chi_{\psi,m}=(\psi^{[1/m]})^{\circ m}$, the restriction to $A$ along $T=S^m$
of the $\Fq[S]$-module $S\mapsto\psi_T^{[1/m]}$, is a Drinfeld $A$-module of rank
$mn$ with $e_{\chi_{\psi,m}}(w)^m=e_\psi(w^m)$ and
$E_{\chi_{\psi,m}}=E_\psi^{1/m}$.  In \textup{(c)}, $\phi^*=\chi_{\psi,m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C$ be the full constant field of $E$.  It is finite over
$\Fq$, since adjoining any finite subextension of the constants to
$\Fq(\theta)$ preserves its degree, which is bounded by $[E:k]$.
In particular $C$ is perfect.  By
\cite[Proposition~3.10.2(c)(1), (d), p.~144]{Sti09},
$[E:E^{p^j}]=p^j$ for $j\ge1$, and for nonconstant $x\in E$
the extension $E/C(x)$ is separable exactly when $x\notin E^p$.
The same test holds over $\Fq(x)$ since $C(x)/\Fq(x)$ is finite
separable.

Write $m=p^a$ and $x_j=\theta^{1/p^j}$.  Starting with $x_0=\theta$,
we show that $x_j\in E$ and that $E/\Fq(x_j)$ has inseparable degree
$p^{a-j}$ for $0\le j\le a$.  If $j<a$, this degree is greater
than one, so the test gives $x_j\in E^p$ and hence $x_{j+1}\in E$.
The purely inseparable step $\Fq(x_{j+1})/\Fq(x_j)$ has degree $p$,
so multiplicativity of inseparable degrees gives the next assertion.
Thus $E/k^{1/m}$ is separable, also when $a=0$.  The $m$-th power
isomorphism now gives $E^m/k$ separable, so $E^m\subseteq E^{\rm s}$.
Both subfields have index $m$ in $E$, giving equality.  Finally
$E^{\rm s}/k$ is separable and $k^{1/m}/k$ purely inseparable, so
they are linearly disjoint over $k$.  Their compositum in $E$ has
degree $m$ over $E^{\rm s}$, whence $E=E^{\rm s}(\theta^{1/m})$.

(b) The ring $\cO_E$ is a finitely generated $A$-module containing $dR$, so
$a\cO_E\subseteq dR$ for some $0\ne a\in A$ and
$a\Lambda^*\subseteq\Lambda_\phi\subseteq\Lambda^*$; hence $\Lambda^*$ is a
discrete $A$-lattice of rank $r$, and Fact~\ref{fact:unif}(b) gives $\phi^*$ and
the isogeny with differential $1$, whose kernel $e_\phi(\Lambda^*)\subseteq
\phi[a]$ consists of algebraic points; so $\phi^*$ is defined over $\kbar$.  If
$ck\Lambda_\phi\subseteq k\Lambda_\phi$, then $ac\Lambda_\phi\subseteq
\Lambda_\phi$ for some $0\ne a\in A$, so $ac\in dR$ and $c\in E$.  A scalar
preserving $\Lambda^*$ therefore lies in $E$ and is integral over $A$, so lies in
$\cO_E$; conversely $\cO_E\Lambda^*=\Lambda^*$.

(c) Since $\theta^{1/m}\in\cO_E$, there is an endomorphism $\Psi_S$ of $\phi^*$ with
differential $\theta^{1/m}$, and $\Psi_S^{\circ m}=\phi^*_T$ because both have
differential $\theta$ (Lemma~\ref{lem:endo}(a)); its $\tau$-degree is $r/m$.  The
exponential of $\Psi$ is that of $\phi^*$.  The $m$-th power of the polynomial
$\Psi_S(x)$ is $\psi_T(x^m)$, so $w\mapsto e_{\phi^*}(w^{1/m})^m$ is an entire
$\Fq$-linear function with derivative one satisfying the functional equation of
$e_\psi$, hence equals $e_\psi$; this gives the formula for $\Lambda_\psi$.  The
ring $\End(\phi^*)$ is commutative and contains $\Psi_S$, so it equals the ring
of endomorphisms of $\Psi$, and raising coefficients to the $m$-th power
identifies it with $\End(\psi)$; so $E_\psi=E^m$.

(d) Let $\Psi'$ be the $\Fq[S]$-module over $\kbar$ with
$\Psi'_S=\psi_T^{[1/m]}$.  Its constant term $\theta^{1/m}$ is transcendental
over $\Fq$ and its $\tau$-degree is $n$, so it is a Drinfeld $\Fq[S]$-module of
rank $n$.  Write $\chi=\chi_{\psi,m}$, so that $\chi_T=(\Psi'_S)^{\circ m}$; its
constant term is $\theta$ and its $\tau$-degree is $mn$, so $\chi$ is a
Drinfeld $A$-module of rank $mn$ over $\kbar$.  The exponential of $\Psi'$
satisfies $e_{\Psi'}(\theta^{1/m}z)=\Psi'_S(e_{\Psi'}(z))$, hence
$e_{\Psi'}(\theta z)=\chi_T(e_{\Psi'}(z))$, and as an entire $\Fq$-linear
function with derivative one is determined by this functional equation,
$e_{\Psi'}=e_\chi$.  Raising to the $m$-th power is additive and
$(\kappa^{1/m}x^{q^i})^m=\kappa\,(x^m)^{q^i}$, so the $m$-th power of the
polynomial $\Psi'_S(x)$ is $\psi_T(x^m)$.  If $e_\chi(z)=\sum_lc_lz^{q^l}$, the
function $G(w)=e_\chi(w^{1/m})^m=\sum_lc_l^mw^{q^l}$ is entire and
$\Fq$-linear with derivative one, and
\[
  G(\theta w)=\Psi'_S\bigl(e_\chi(w^{1/m})\bigr)^m=\psi_T\bigl(G(w)\bigr);
\]
so $G=e_\psi$, that is, $e_\chi(w)^m=e_\psi(w^m)$.  Hence
$\Lambda_\chi=\{w:w^m\in\Lambda_\psi\}$, the image of $\Lambda_\psi$ under the
field automorphism $w\mapsto w^{1/m}$ of $\Ci$, which carries $k$ onto
$k^{1/m}=k(\theta^{1/m})$.  Since $\theta^{1/m}\lambda^{1/m}=(\theta\lambda)^{1/m}$,
the lattice $\Lambda_\chi$ is stable under multiplication by $\theta^{1/m}$, so
$k\Lambda_\chi=k^{1/m}\Lambda_\chi=(k\Lambda_\psi)^{1/m}$.  By the last
assertion of (b), whose proof uses only Fact~\ref{fact:unif}(b) and applies to
every Drinfeld module over $\kbar$, the field $E_\chi$ is the stabilizer of
$k\Lambda_\chi$ in $\Ci$ and $E_\psi$ is that of $k\Lambda_\psi$; applying
$w\mapsto w^{1/m}$ gives $E_\chi=E_\psi^{1/m}$.  Finally, in (c) we have
$\psi_T^{[1/m]}=\Psi_S$, so $(\chi_{\psi,m})_T=\Psi_S^{\circ m}=\phi^*_T$.
\end{proof}

\begin{definition}
\label{def:normal}
Let $\phi_1,\dots,\phi_n$ be Drinfeld modules over $\kbar$ and for
each $i$ take a finite list $u_{i1},\ldots,u_{iN_i}\in\Ci$,
possibly empty. For each $i$ let $m_i$ be the inseparable degree of
$E_{\phi_i}/k$ and $\psi_i$ the module of Lemma~\ref{lem:normal}(c).  Group the
$\psi_i$ into isogeny classes $\lambda$ over $\kbar$, choose a representative
$\psi_\lambda$ in each, and isogenies $\psi_i\to\psi_\lambda$, with differentials
$\beta_i$.  Put $n_\lambda=\rk\psi_\lambda$, $E_\lambda=E_{\psi_\lambda}$,
$s_\lambda=[E_\lambda:k]$, $h_\lambda=n_\lambda/s_\lambda$,
$M_\lambda=\max_{i\mapsto\lambda}m_i$, and $\chi_{\lambda,m}=\chi_{\psi_\lambda,m}$.
The \emph{normalized arguments} are $x_{ij}=\beta_iu_{ij}^{m_i}$.  Put
\[
  d_\lambda=\dim_{E_\lambda}\frac{k\Lambda_{\psi_\lambda}
  +\sum_{i\mapsto\lambda,\,j}E_\lambda x_{ij}}{k\Lambda_{\psi_\lambda}},
  \qquad d_*=\sum_\lambda d_\lambda .
\]
Within each class order the $x_{ij}$ by decreasing $m_i$ and \emph{retain} an
argument when it does not lie in the $E_\lambda$-span of $k\Lambda_{\psi_\lambda}$
and the arguments retained before it.  Write $x_{\lambda a}$ for the retained
arguments, $m_{\lambda a}$ for their levels, and put
\[
  R_*=\sum_{\lambda,a}n_\lambda m_{\lambda a},\qquad
  w_{\lambda a}=x_{\lambda a}^{1/m_{\lambda a}},\qquad
  \alpha_{\lambda a}=e_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}).
\]
The number of retained arguments in the class $\lambda$ is $d_\lambda$.
\end{definition}

At every threshold $M$ the retained classes of level at least $M$
are a basis for the span modulo periods of all classes of level
at least $M$, by the rule for retention. Their number is therefore
independent of tie order, and successive differences determine
the number at each level. Changing an isogeny to the same
representative multiplies its differential by an element of
$E_\lambda^\times$, since the ratio preserves the rational period
space. Changing representatives transports the space and all
these spans by a common homothety, up to such factors. Thus both
counts are intrinsic.

An isogeny $\psi_i\to\psi_\lambda$ with differential $\beta_i$ gives, by taking
$m_i$-th roots of coefficients, an isogeny
$\chi_{\psi_i,m_i}\to\chi_{\lambda,m_i}$ with differential $\beta_i^{1/m_i}$; with
Lemma~\ref{lem:normal}(b) and (d) we get an isogeny
$\phi_i\to\chi_{\lambda,m_i}$, $\lambda=\lambda(i)$, with differential
$\beta_i^{1/m_i}$, which carries $u_{ij}$ to $x_{ij}^{1/m_i}$.  If every
$E_{\phi_i}/k$ is separable and the $\phi_i$ are pairwise non-isogenous, then all
$m_i=1$, the classes are the single modules, one may take $\beta_i=1$, and
$d_*=\sum_id_{\phi_i}(u_{i\bullet})$.

\begin{lemma}
\label{lem:levels}
Let $\psi$ have separable endomorphism field, let $m=m'b'$ with $m',b'$ powers
of $p$, let $\chi_m=\chi_{\psi,m}$, $\chi_{m'}=\chi_{\psi,m'}$, and let
$z\in\Ci$.  Then for every $j\ge0$
\[
  \bigl(f^{\chi_{m'}}_{z^{b'}}\bigr)^{(j)}(t)
  =\sum_{s=0}^{b'-1}t^{b'-1-s}\Bigl(\bigl(f^{\chi_m}_{\theta^{s/b'}z}\bigr)^{(j)}(t)
  \Bigr)^{b'},
\]
where the outer power is the ordinary power of a series.  Consequently
$e_{\chi_{m'}}(z^{b'})=e_{\chi_m}(z)^{b'}$, the packet $\bY_{\chi_{m'}}(z^{b'})$
is algebraic over $\kbar(e_{\chi_m}(z),\bY_{\chi_m}(z))$, and
$\cP_{\chi_{m'}}\subseteq\cP_{\chi_m}^{\rm alg}$.
\end{lemma}

\begin{proof}
Put $x=z^m$.  The coefficient of $t^{K-1}$ in $f^{\chi_{m'}}_{z^{b'}}$ is
$e_{\chi_{m'}}(z^{b'}/\theta^K)=e_\psi(x/\theta^{m'K})^{1/m'}$.  Write $K=b'k-s$ with
$k\ge1$ and $0\le s<b'$; since $m'K=mk-m's$ and $1/m'=b'/m$, this equals
$e_\psi\bigl((\theta^{s/b'}z)^m/\theta^{mk}\bigr)^{b'/m}=
e_{\chi_m}(\theta^{s/b'}z/\theta^k)^{b'}$, which is the $b'$-th power of the
coefficient of $t^{k-1}$ in $f^{\chi_m}_{\theta^{s/b'}z}$.  Since $b'$ is a power
of $p$, $(\sum_ka_kt^k)^{b'}=\sum_ka_k^{b'}t^{b'k}$, and the identity follows for
$j=0$; twisting gives it for all $j$.  The first consequence is
$e_{\chi_{m'}}(z^{b'})^{m'}=e_\psi(z^m)=e_{\chi_m}(z)^m$.  For the second evaluate
at $t=\theta$ for $j\ge1$ and use Lemma~\ref{lem:change}(c) for $\chi_m$, noting
that $\theta^{s/b'}\in E_{\chi_m}$.  For the third, every period $w$ of
$\chi_{m'}$ is $(w^{1/b'})^{b'}$ with $w^{1/b'}\in\Lambda_{\chi_m}$.
\end{proof}

\begin{lemma}
\label{lem:reduce}
In the situation of Definition~\ref{def:normal}, let $\cF$ be the family of the
modules $\chi_{\lambda(i),m_i}$, $1\le i\le n$, without repetitions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cP^{\rm alg}$ is the algebraic closure of the compositum of the
$\cP_\chi$, $\chi\in\cF$, and the number $g_*$ of the family $(\phi_i)$ equals
that of $\cF$.
\item $\kbar\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij})\bigr)^{\rm alg}
=\kbar\bigl(\cP,w_{\lambda a},\alpha_{\lambda a}\bigr)^{\rm alg}$.
\item $\kbar\bigl(\cP,u_{ij},e_{\phi_i}(u_{ij}),F_{\phi_i,\ell}(u_{ij})\bigr)^{\rm alg}
=\kbar\bigl(\cP,\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a})
\bigr)^{\rm alg}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An isogeny with differential $c$ carries periods to periods multiplied by
$c$ and, by Lemma~\ref{lem:change}(a) for morphisms, the period packets of one
module linearly into those of the other; a reverse isogeny gives the reverse
inclusion.  So $\cP_{\phi_i}^{\rm alg}=\cP_{\chi_{\lambda(i),m_i}}^{\rm alg}$.  The
Galois representations of isogenous modules are conjugate over $\KT$, and
repeating a module does not change the dimension of the Zariski closure.

(b), (c) The isogeny $\phi_i\to\chi_{\lambda,m_i}$ carries $u_{ij}$ to
$w_{ij}=x_{ij}^{1/m_i}$ and $e_{\phi_i}(u_{ij})$ to $e_{\chi_{\lambda,m_i}}(w_{ij})$,
and by Lemma~\ref{lem:change}(a) and a reverse isogeny the packets correspond
algebraically.  The retained arguments are among the $x_{ij}$.  If $x_{ij}$ is not
retained, then $x_{ij}=\sum_ac_ax_{\lambda a}+\varpi$ with $c_a\in E_\lambda$,
$\varpi\in k\Lambda_{\psi_\lambda}$, and the sum over retained arguments of level
$m_{\lambda a}\ge m_i$.  Taking $m_i$-th roots,
\[
  w_{ij}=\sum_ac_a^{1/m_i}\,w_{\lambda a}^{m_{\lambda a}/m_i}+\varpi^{1/m_i},
\]
with $c_a^{1/m_i}\in E_{\chi_{\lambda,m_i}}$ and $\varpi^{1/m_i}\in
k^{1/m_i}\Lambda_{\chi_{\lambda,m_i}}\subseteq k\Lambda_{\chi_{\lambda,m_i}}$.
So $w_{ij}$ is algebraic over $\kbar(\cP,w_{\lambda a})$, and
$e_{\chi_{\lambda,m_i}}(w_{ij})^{m_i}=e_{\psi_\lambda}(x_{ij})$ is algebraic over
$\kbar(e_{\psi_\lambda}(x_{\lambda a}))=\kbar(\alpha_{\lambda a}^{m_{\lambda a}})$ by
Lemma~\ref{lem:change}(c).  For the packets, Lemma~\ref{lem:change}(c) for
$\chi_{\lambda,m_i}$ makes $\bY_{\chi_{\lambda,m_i}}(w_{ij})$ algebraic over the
field generated by $\cP$, the endpoints, and the packets
$\bY_{\chi_{\lambda,m_i}}(w_{\lambda a}^{m_{\lambda a}/m_i})$, and these are algebraic
over $\kbar(\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}))$ by
Lemma~\ref{lem:levels}.
\end{proof}

\subsection{Joint Kummer density}
\label{subsec:joint-kummer}

We keep the notation of Definition~\ref{def:normal} and let $\cF$ be as in
Lemma~\ref{lem:reduce}. Choose $K_0$ for $\cF$ as in the pure
comparison, with connected image closure. Let $K\subset\Ci$ be
finitely generated over $k$, containing $K_0$, the coefficients
of all modules of $\cF$ and of the $\psi_\lambda$, their
endomorphisms and the isogenies used, and the points
$\alpha_{\lambda a}$. Adjoining $K_0$ to a field containing
the other data is a finite extension, preserving the dimension
of the image closure. Let $\rho$ be the representation of $G_K$ on the Tate
modules of the modules of $\cF$, and for each retained $(\lambda,a)$ let
$c_{\lambda a}\colon G_K\to T_T\chi_{\lambda,m_{\lambda a}}$ be the cocycle of the tower
$e_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}/\theta^l)$, $l\ge1$.  Put
\[
  \cV=\bigoplus_{\lambda,a}V_T\chi_{\lambda,m_{\lambda a}}\otimes_{\KT}\OmT,
\]
of dimension $R_*$. After a finite extension of $K$ the Zariski
closure $\widetilde H$ of the image of
$\gamma\mapsto(\rho(\gamma),c(\gamma))$ in
$\cG_{\rm amb}\ltimes\cV$ is connected. Indeed the preimage of
the identity component is closed of finite index and hence open.
Put $L=K\cap K_0^{\rm sep}$. For a transcendence basis $\mathbf u$
of $K/K_0$ and each finite $L_0/K_0$ inside $L$ we have
\[
 [L_0:K_0]=[L_0(\mathbf u):K_0(\mathbf u)]
 \le [K:K_0(\mathbf u)]<\infty .
\]
Thus $L/K_0$ is finite. Restriction of $G_K$ to $K_0^{\rm sep}$
has closed image by compactness, with fixed field $L$, hence
finite index in $G_{K_0}$. Its linear image is therefore dense
in the connected group $H$ of $\cF$. Projection of
$\widetilde H$ onto the linear factors has closed image
\cite[Proposition~1.68]{Mil17}, so its image is $H$.
Let $U_{\rm tr}=\{v\in\cV:(1,v)\in\widetilde H\}$, a closed
subgroup of $\cV$, stable under $H$ by conjugation.

For $\psi$ with separable endomorphism field, $E_\psi\otimes_k\OmT\cong\OmT^{s_\psi}$
and $V_T\psi\otimes\OmT=\bigoplus_\eta V_{\psi,\eta}$ over the $k$-embeddings $\eta$
of $E_\psi$ into $\OmT$; by Corollary~\ref{cor:open} and the density argument
in the proof of Theorem~\ref{thm:pure}, the image of every open subgroup of
$G_K$ is Zariski dense in $\prod_\eta\GL(V_{\psi,\eta})$, so each
$V_{\psi,\eta}$ is an absolutely irreducible representation of it.  For a
representation $V$ over $\OmT$ and an integer $a$ we write $V^{[p^a]}$ for the
representation whose matrices have their entries raised to the power $p^a$.

For $\psi$ as above and a power $m$ of $p$ there is a bijection
\begin{equation}\label{eq:Theta}
  \Theta_m\colon T_T\psi\to T_T\chi_{\psi,m},\qquad
  (y_j)_{j\ge1}\longmapsto\bigl(y_{ml}^{1/m}\bigr)_{l\ge1},
\end{equation}
since a $T$-power tower of $\chi_{\psi,m}$ is the subsequence of an $S$-power
tower of $\psi^{[1/m]}$, and $m$-th roots carry $T$-towers of $\psi$ to $S$-towers
of $\psi^{[1/m]}$. This additive $G_K$-equivariant homeomorphism
is semilinear for $\sum c_nt^n\mapsto\sum c_n^{1/m}s^n$, with
$T_T\chi_{\psi,m}$ viewed over $\Fq[[s]]$, $s^m=t$.
For $m=1$ it is the identity. For $m>1$ it sends multiplication
by $t$ to multiplication by $s$, which differs from multiplication
by $s^m$ on this nonzero free $\Fq[[s]]$-module. Thus only at
level one is it $\OT$-linear for the original actions. The same formula carries
the $\psi$-towers above a point $y$ to $\chi_{\psi,m}$-towers above $y^{1/m}$, and
the analytic towers $e_\psi(x/\theta^j)$ to the analytic towers
$e_{\chi_{\psi,m}}(x^{1/m}/\theta^l)$.

\begin{lemma}
\label{lem:socle}
Let $\psi$ have separable endomorphism field and $m$ be a power of $p$.  Then
$V_T\chi_{\psi,m}\otimes_{\KT}\OmT$ is a free module of rank $\rk\psi$ over
$\OmT[\epsilon]/(\epsilon^m)$, compatibly with the Galois action, and each layer
$\epsilon^iV/\epsilon^{i+1}V$, in particular the socle $\epsilon^{m-1}V$, is
isomorphic to $(V_T\psi\otimes\OmT)^{[1/m]}=\bigoplus_\eta V_{\psi,\eta}^{[1/m]}$.
\end{lemma}

\begin{proof}
As an $\Fq((s))$-space $V_T\chi_{\psi,m}$ is the $S$-adic rational Tate module of
$\psi^{[1/m]}$, and $\Fq((s))\otimes_{\KT}\OmT=\OmT[s]/(s^m-t)
\cong\OmT[\epsilon]/(\epsilon^m)$ with $s=t^{1/m}+\epsilon$.  By \eqref{eq:Theta},
if $\rho_\psi(\gamma)$ has entries $a(t)=\sum c_nt^n$ in a basis of $T_T\psi$, then
in the transported basis $\gamma$ acts on $T_T\chi_{\psi,m}$ by the matrix with
entries $\sum c_n^{1/m}s^n$; modulo $\epsilon$ these become
$\sum c_n^{1/m}t^{n/m}=a(t)^{1/m}$.  The action is
$\OmT[\epsilon]/(\epsilon^m)$-linear, so multiplication by $\epsilon^i$ identifies
the head with each layer.
\end{proof}

\begin{lemma}
\label{lem:no-cross}
Let $\psi,\psi'$ be Drinfeld modules over $\kbar$ with separable endomorphism
fields that are not isogenous over $\kbar$.  Then for no integers $a,b$, no
embeddings $\eta,\eta'$ and no open subgroup of $G_K$ is there an isomorphism of
representations $V_{\psi,\eta}^{[p^a]}\cong V_{\psi',\eta'}^{[p^b]}$.
\end{lemma}

\begin{proof}
Replacing $K$ by a finite extension containing the coefficients of the modules
$\chi_{\psi',m}$ used below, which replaces the open subgroup by an open
subgroup, we may apply Lemma~\ref{lem:intertwiner}.
Twisting by a common power of the inverse Frobenius, which is legitimate over
the perfect field $\OmT$, and interchanging the modules if necessary, we reach
$V_{\psi,\eta}\cong V_{\psi',\eta'}^{[1/m]}$ with $m$ a power of $p$.  If $m=1$,
projecting $V_T\psi\otimes\OmT$ to the summand $V_{\psi,\eta}$ and including the
isomorphic image as a summand gives a nonzero intertwiner $V_T\psi\otimes\OmT\to
V_T\psi'\otimes\OmT$, and Lemma~\ref{lem:intertwiner} gives an isogeny, a
contradiction.  If $m>1$, Lemma~\ref{lem:socle} lets us include the image in the
socle of $V_T\chi_{\psi',m}\otimes\OmT$, giving a nonzero intertwiner
$V_T\psi\otimes\OmT\to V_T\chi_{\psi',m}\otimes\OmT$; by
Lemma~\ref{lem:intertwiner} there is a nonzero morphism $\psi\to\chi_{\psi',m}$.
A nonzero morphism identifies the stabilizers of the rational period spaces, so by
Lemma~\ref{lem:normal}(b) $E_\psi=E_{\chi_{\psi',m}}=E_{\psi'}^{1/m}$, which contains
$\theta^{1/m}$ and is not separable over $k$, a contradiction.
\end{proof}

\begin{lemma}
\label{lem:central}
For every class $\lambda$ there is $z\in H(\OmT)$ which acts on every block
$V_{i,\eta}$ of every module of $\cF$ as multiplication by a scalar $z_j\in\OmT^\times$,
with $z_j\ne1$ for the blocks of the modules $\chi_{\lambda,m}$.
\end{lemma}

\begin{proof}
With the notation of the proof of Theorem~\ref{thm:pure}, the central torus $Z_0$
of $H_0$ lies in the product of the scalar tori of the reduced blocks and
projects nontrivially to each of them, since each determinant $\delta_j$ is
nontrivial on $H_0$ and trivial on its derived group.  Choose $z_0\in Z_0$ with
all coordinates of the $\lambda$-blocks different from $1$, a $p^e$-th root
$z_0'\in Z_0$ with $p^e$ at least every nilpotence length $m_i$, and a lift
$g\in H$ of $z_0'$.  In each block $g$ is the scalar $z'_{0,j}$ plus a matrix with
entries in the nilpotent ideal, and the two commute, so $g^{p^e}$ is the scalar
$z_{0,j}$ in each block.  Put $z=g^{p^e}$.
\end{proof}

\begin{lemma}
\label{lem:proj-full}
For every class $\lambda$, the projection of $U_{\rm tr}$ to the
$\lambda$-part $\cV_\lambda=\bigoplus_aV_T\chi_{\lambda,m_{\lambda a}}\otimes\OmT$
of $\cV$ is all of $\cV_\lambda$.
\end{lemma}

\begin{proof}
The normalized endpoints $e_{\psi_\lambda}(x_{\lambda a})=\alpha_{\lambda a}^{m_{\lambda a}}$
satisfy \eqref{eq:R-indep} for $\psi_\lambda$, since the $x_{\lambda a}$ are linearly
independent over $E_\lambda$ modulo $k\Lambda_{\psi_\lambda}$.  By
Lemma~\ref{lem:kummer} for $\psi_\lambda$, the Kummer cocycle of these endpoints,
restricted to $N_\lambda=\ker\rho_{\psi_\lambda}$, has image containing an open
lattice of $(V_T\psi_\lambda)^{d_\lambda}$.  By \eqref{eq:Theta} the group
$N_\lambda$ acts trivially on every $T_T\chi_{\lambda,m}$, and the cocycles
$c_{\lambda a}$ are the images of the Kummer cocycles under $\Theta_{m_{\lambda a}}$.
So $\{\pr_\lambda c(\gamma):\gamma\in N_\lambda\}$ contains an open subgroup of
$\bigoplus_aT_T\chi_{\lambda,m_{\lambda a}}$, hence an open lattice.

Let $z$ be as in Lemma~\ref{lem:central} and $(z,v)\in\widetilde H$ a lift.  For
$\gamma\in G_K$, $z$ commutes with $\rho(\gamma)$, and comparing the products of
$(z,v)$ and $(\rho(\gamma),c(\gamma))$ in the two orders gives
\[
  (z-1)c(\gamma)-(\rho(\gamma)-1)v\in U_{\rm tr}.
\]
For $\gamma\in N_\lambda$ the second term has zero $\lambda$-projection.  Since
$z-1$ is invertible on $\cV_\lambda$, the projection of $U_{\rm tr}$ to
$\cV_\lambda$ contains the image of an open lattice under an invertible linear
map; an open lattice contains a product of infinite sets in suitable linear
coordinates, so this set is Zariski dense in $\cV_\lambda$.  The projection of
the closed subgroup $U_{\rm tr}$ is closed.
\end{proof}

\begin{lemma}
\label{lem:additive}
A proper Zariski-closed additive subgroup of a finite-dimensional vector space
over an algebraically closed field of characteristic $p$ is contained in the
zero set of a nonzero additive polynomial $\sum_{i,j}a_{ij}X_i^{p^j}$.
\end{lemma}

\begin{proof}
Let $P\ne0$ be of least total degree vanishing on the subgroup $W$.  For
$w\in W$, $P(X+w)-P(X)$ has smaller degree and vanishes on $W$, hence is zero.
The coefficients of the monomials $X^\beta$, $\beta\ne0$, in
$P(X+Y)-P(X)-P(Y)$ are polynomials in $Y$ of degree less than $\deg P$ vanishing
on $W$, hence zero, and the remaining coefficient is zero as well; so $P$ is
additive.  An additive polynomial is a sum of additive polynomials in the
separate variables, and in one variable its exponents are powers of $p$.
\end{proof}

\begin{theorem}
\label{thm:joint-kummer}
$U_{\rm tr}=\cV$.
\end{theorem}

\begin{proof}
If not, by Lemma~\ref{lem:additive} the space of additive polynomials of degree
at most some $p^J$ vanishing on $U_{\rm tr}$ is nonzero; it is an $H$-submodule of
$\bigoplus_{j\le J}(\cV^\vee)^{[p^j]}$.  Let $\cM$ be a simple submodule.  It is
not supported on the coordinates of a single class $\lambda$, since a nonzero
additive polynomial in the $\lambda$-coordinates alone would vanish on
$\pr_\lambda U_{\rm tr}=\cV_\lambda$ (Lemma~\ref{lem:proj-full}).  So $\cM$ has
nonzero projections to two different classes $\lambda\ne\lambda'$, and as $\cM$ is
simple these are isomorphic to $\cM$: the duals of the two $\lambda$-parts, after
Frobenius twists, share a simple constituent.  By Lemma~\ref{lem:socle} the
simple constituents of $V_T\chi_{\lambda,m}\otimes\OmT$ are the
$V_{\psi_\lambda,\eta}^{[1/m]}$; so after dualizing we obtain an isomorphism
$V_{\psi_\lambda,\eta}^{[p^a]}\cong V_{\psi_{\lambda'},\eta'}^{[p^b]}$ of
representations of an open subgroup of $G_K$, against Lemma~\ref{lem:no-cross}.
\end{proof}

\begin{proposition}
\label{prop:joint-rank}
Let $U$ be the tuple of the matrices $U_\chi$, $\chi\in\cF$, and $J$ the tuple of
the columns $\bG^{\chi_{\lambda,m_{\lambda a}}}_{w_{\lambda a}}$.  Then
$\trdeg_{\Ci(t)}\Ci(t)(U,J)=g_*+R_*$.
\end{proposition}

\begin{proof}
The upper bound is Theorem~\ref{thm:pure} and the count of the $R_*$ entries of
$J$.  By Lemma~\ref{lem:tower}, $\gamma U=U\rho(\gamma)$ and
$\gamma J_{\lambda a}=J_{\lambda a}+U_{\chi_{\lambda,m_{\lambda a}}}c_{\lambda a}(\gamma)$.
As in Lemma~\ref{lem:orbit}, the ideal of relations of $(U,J)$ is generated over a
finite separable extension of $K$, so the locus of $(U,J)$, extended to an
algebraic closure of $\Ci((t))$, contains $(Uh,J+Uv)$ for all $(h,v)\in\widetilde
H$, where $Uv$ means the tuple of the $U_{\chi_{\lambda,m_{\lambda a}}}v_{\lambda a}$.
By Theorem~\ref{thm:joint-kummer}, $\dim\widetilde H=\dim H+\dim\cV=g_*+R_*$, and
the map $(h,v)\mapsto(Uh,J+Uv)$ is injective.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}}

By Lemma~\ref{lem:reduce}(a) and Theorem~\ref{thm:pure} applied to $\cF$,
$\trdeg_{\kbar}\cP=g_*$.  Apply \eqref{eq:frob-ineq} with $X_0=X$ to the direct sum
of the systems of Proposition~\ref{prop:system} for the pure columns of the
modules of $\cF$, with endpoints $0$, and for the retained columns
$\bG^{\chi_{\lambda,m_{\lambda a}}}_{w_{\lambda a}}$, with endpoints
$\alpha_{\lambda a}$.  By Proposition~\ref{prop:system}, applied to each block, the
marking is good, the branch value is the ordinary value, and the matrices give a
regular parameter presentation; by Proposition~\ref{prop:joint-rank},
$D=g_*+R_*$.  Since the coefficients of the modules are algebraic over $k$, and
by Lemma~\ref{lem:anderson}(e), $\dim X-1$ is the transcendence degree over $k$ of
$k(\cP,\alpha_{\lambda a},\bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a}))$, and
\eqref{eq:frob-ineq} gives
\begin{equation}\label{eq:full-family}
  \trdeg_kk\bigl(\cP,\alpha_{\lambda a},
  \bY_{\chi_{\lambda,m_{\lambda a}}}(w_{\lambda a})\bigr)\ge g_*+R_* .
\end{equation}
By Lemma~\ref{lem:reduce}(c) this is the bound with quasi-logarithms.  The
packet of the retained argument $(\lambda,a)$ has $n_\lambda m_{\lambda a}$ entries,
the argument $w_{\lambda a}$ and $n_\lambda m_{\lambda a}-1$ quasi-logarithms;
forgetting all the quasi-logarithms, $R_*-d_*$ coordinates in all, and none of the
quasi-periods, gives $\trdeg_kk(\cP,\alpha_{\lambda a},w_{\lambda a})\ge g_*+d_*$,
which is the first bound by Lemma~\ref{lem:reduce}(b).  The case of separable
endomorphism fields and pairwise non-isogenous modules was noted after
Definition~\ref{def:normal}.

\emph{Sharpness.}  If all $u_{ij}$ are algebraic over $k$, then so are the
$w_{\lambda a}$, and by Lemma~\ref{lem:reduce} the two fields are, up to algebraic
extension, generated over $\cP$ by the $d_*$ numbers $\alpha_{\lambda a}$, and by the
$R_*$ numbers $\alpha_{\lambda a}$ and quasi-logarithms
$F_{\chi_{\lambda,m_{\lambda a}},\ell}(w_{\lambda a})$; so both bounds are equalities.
\qed

The bounds also hold for arbitrary indexed families of arguments
for the same finite list of modules, with dimensions and sums
read as cardinals. In each class extend a basis modulo periods
from each higher level to the next lower level using arguments
of that level. There are only finitely many levels. If $d_*$
is finite, the resulting finite selection realizes both counts
and the finite bounds apply to it. If $d_*$ is infinite then
$R_*=d_*$, since the weights are positive bounded integers.
Each finite sublist of the selected positions is independent
after normalization modulo periods in each class. By the finite
case of Theorem~\ref{thm:D}, its original argument and endpoint
pairs have transcendence degree over $\cP$ at least the length
of the sublist, since $\trdeg_k\cP=g_*$ is finite.
Over $\cP$ take a transcendence basis of the field
generated by all original arguments and endpoints. Each selected
original pair is algebraic over the field generated over $\cP$
by a finite subset of this basis. At most $d$ selected pairs
can use the same subset of size $d$, since any $d+1$ of them
would contradict this finite bound. A finite basis is thus impossible,
and an infinite basis has only its own cardinality of finite
subsets. This gives the desired lower bound also with
quasi-logarithms. For algebraic arguments the upper counts
follow as before, since each individual dependence uses only
finitely many selected arguments and Lemma~\ref{lem:reduce}
applies to that finite list.

\subsection{Modules without extra endomorphisms}
\label{subsec:thmE}

The family in Theorem~\ref{thm:E} has size $n\ge1$.  We use two facts from the theory of algebraic groups over an algebraically
closed field $\Omega$ of characteristic $p$.

\begin{fact}
\label{fact:goursat}
Let $S_1,\dots,S_n$ be nonabelian simple groups and $G\subseteq\prod_iS_i$ a
subgroup projecting onto every $S_i$.  If $G\ne\prod_iS_i$, there are $i\ne l$
such that the projection of $G$ to $S_i\times S_l$ is the graph of an isomorphism
$S_i\to S_l$.
\end{fact}

This is a form of Goursat's lemma; we include the proof.

\begin{proof}
For $i\ne l$ let $G_{il}$ be the projection of $G$ to $S_i\times S_l$, and
$N_{il}=\{x\in S_i:(x,1)\in G_{il}\}$.  Since $G_{il}$ projects onto $S_i$,
conjugating $(x,1)$ by elements of $G_{il}$ shows that $N_{il}$ is normal in
$S_i$, so $N_{il}$ is trivial or all of $S_i$.  If $N_{il}$ is trivial for
some pair, then for each $y\in S_l$ there is exactly one $x\in S_i$ with
$(x,y)\in G_{il}$, so $G_{il}$ is the graph of a surjective homomorphism
$S_l\to S_i$; its kernel $N_{li}$ is normal in $S_l$ and not all of $S_l$,
since $S_i$ is nontrivial, so it is trivial, and $G_{il}$ is the graph of an
isomorphism.

So we may assume $N_{il}=S_i$ for all $i\ne l$, which gives
$G_{il}=S_i\times S_l$, and we show by induction on $n$ that
$G=\prod_iS_i$.  For $n\le2$ this is clear.  Let $n\ge3$.  The projections of
$G$ to $\prod_{i<n}S_i$ and to $\prod_{i>1}S_i$ satisfy the same hypotheses,
so they are onto by induction.  Let $x,y\in S_1$.  Choose $g\in G$ with
$g_1=x$ and $g_i=1$ for $1<i<n$, and $h\in G$ with $h_1=y$ and $h_n=1$.  Then
the commutator $ghg^{-1}h^{-1}$ has first component $xyx^{-1}y^{-1}$ and all
other components equal to $1$.  A nonabelian simple group is perfect, so $G$
contains $S_1\times\{1\}\times\dots\times\{1\}$; together with the surjection
of $G$ onto $\prod_{i>1}S_i$ this gives $G=\prod_iS_i$.
\end{proof}

\begin{fact}
\label{fact:borel-tits}
For $h,h'\ge2$, an isomorphism of abstract groups $\PGL_h(\Omega)\to\PGL_{h'}(\Omega)$
whose graph is Zariski closed exists only for $h=h'$, and is then, up to
conjugation, of the form $g\mapsto g^{[p^e]}$ or $g\mapsto(g^{-\mathsf t})^{[p^e]}$
for some $e\in\mathbb Z$, where $[p^e]$ raises the matrix entries to the power
$p^e$.
\end{fact}

\begin{proof}
Give the closed graph $\Gamma$ its reduced structure in
$\PGL_h\times\PGL_{h'}$.  It is an algebraic subgroup, smooth since
$\Omega$ is perfect.  Each projection $\pi_i$ is bijective on
$\Omega$-points, hence surjective with finite, possibly nonreduced,
kernel.  Thus
\[
 \dim\Gamma=h^2-1=(h')^2-1,
\]
so $h=h'$.  The image of $\Gamma^\circ$ under $\pi_1$ is closed
\cite[Proposition~1.68]{Mil17} and has the full dimension of $\PGL_h$.
It is therefore all of $\PGL_h$.  Injectivity on points gives
$\Gamma=\Gamma^\circ$.  Its connected solvable radical maps trivially
to both semisimple factors, so $\Gamma$ is semisimple.

Choose a maximal torus $S$ of $\Gamma$ and conjugate in the two factors
so that $\pi_i(S)$ lies in the diagonal torus $D$ of $\PGL_h$.
Both projections are now isogenies of split reductive groups with
chosen maximal tori.  By \cite[Definition~23.1 and Proposition~23.5]{Mil17},
the pullbacks $u_i\colon X^*(D)\to X^*(S)$ are injective with finite
cokernel.  Each matches the roots of $\PGL_h$ bijectively with those
of $\Gamma$, pulling a root back to a nonnegative power of $p$ times
the corresponding root.  Consequently
$L=u_1^{-1}u_2$ on $X^*(D)\otimes\mathbb Q$ sends every root to
$p^e$ times a root, with $e\in\mathbb Z$ initially depending on the root.

Identify $X^*(D)$ with the sum-zero lattice in $\mathbb Z^h$.
The roots are the differences $e_s-e_t$ for $s\ne t$, as seen
by conjugating the elementary matrices by diagonal matrices.
For the basis $\beta_i=e_i-e_h$, $i<h$, write
$L\beta_i=c_i(e_{s_i}-e_{t_i})$, $c_i\in p^{\mathbb Z}$.
For $i\ne j$, the difference $L\beta_i-L\beta_j$ is again a multiple
of a root.  The two vectors are independent, so their supports cannot
coincide.  To leave just two nonzero coordinates they must share one
index, with cancellation there.  Thus $c_i=c_j$ and either $s_i=s_j$
or $t_i=t_j$.  If two pairs share their first index, their second
indices differ, so every other pair must share that first index.
The same argument applies with the indices reversed.  The other
indices are distinct and exhaust the remaining $h-1$ positions.
Thus $L$ is $p^e$ times a coordinate permutation, possibly followed by
negation.  For $h=2$ this follows from the single basis vector.

Hence $L=p^e\delta^*$ for an automorphism $\delta$ given by permutation
conjugation, possibly composed with inverse transpose.  Write $e=a-b$
with $a,b\ge0$ and let $F$ denote entrywise $p$-th power on $\PGL_h$.
On characters of $D$ the isogeny $F$ acts by multiplication by $p$.
Thus $F^b\circ\pi_2$ and $F^a\circ\delta\circ\pi_1$ induce the
same map on root data, since $p^bu_2=p^au_1\delta^*$.
By \cite[Proposition~23.7]{Mil17} they differ by an inner automorphism.
On $\Omega$-points $F^b$ is bijective, and its inverse carries
conjugations to conjugations.  Undoing the two initial conjugations
therefore gives the asserted forms.
\end{proof}

For $h=2$ a direct argument is given in Lemma~\ref{lem:pgl2-graph} below,
which is not used in this section; for $h=2$ the transpose-inverse is inner.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
Let $\phi_1,\dots,\phi_n$ be pairwise non-isogenous with $\End(\phi_i)=A$, so that
$E_{\phi_i}=k$, $s_i=1$, the normalized classes are the single modules, and
$d_*=\sum_id_{\phi_i}(u_{i\bullet})$.  We show $g_*=1+\sum_i(r_i^2-1)$; the rest
follows from Theorem~\ref{thm:D}.  Let $K\supseteq K_0$ be finitely generated, as
above, and also contain the coefficients of the Carlitz module and the elements
$f_i$ below; replace $K$ by a finite extension so that the closure of $\rho(G_K)$ is
the connected group $H$.

\emph{Upper bound: the determinant characters agree.}  Let
$c_i=(-1)^{r_i-1}\kappa_{i,r_i}^{-q}$ and $f_i\in\kbar^\times$ with
$f_i^{q-1}=c_i$.  As in Remark~\ref{rem:legendre}, $\det U_{\phi_i}/(f_iG_C)$ is a
nonzero element of $\QT$.  By Lemma~\ref{lem:tower}, for $\gamma\in G_K$,
$\gamma\det U_{\phi_i}=\det U_{\phi_i}\det\rho_i(\gamma)$ and
$\gamma(f_iG_C)=f_iG_C\,\rho_C(\gamma)$, while $\gamma$ fixes the element of $\QT$.
Hence $\det\rho_i(\gamma)=\rho_C(\gamma)$ for every $i$, and $H$ lies in the group
$\{(g_i):\det g_1=\dots=\det g_n\}$, of dimension $1+\sum_i(r_i^2-1)$.

\emph{The determinant has dense image.}  If $\rho_C^b$ were trivial on an open
subgroup for some $b\ne0$, then $G_C^b$ would have its coefficients in a finite
extension $K_1$ of $K$ and satisfy $\sigma(G_C^b)=(t-\theta^q)^bG_C^b$, and
Lemma~\ref{lem:descent} would give a nonzero $y\in K'(t)$ with
$\sigma y=(t-\theta^q)^by$.  The order of $y$ at the points of the orbit of
$\theta$ would then change by $b$ across one edge of the orbit and be constant
elsewhere, as in Remark~\ref{rem:descent-sharp}, which is impossible.  So the
image of $\rho_C$ has Zariski closure $\Gm$.
(Alternatively, the Carlitz character over $k$ maps onto
$\OT^\times$ by projection of the adelic character
\cite[\S1.4]{Zyw11}.  Its restriction to $G_K$ still has finite-index
image.  Indeed, inside $\Ci$ put $L=K\cap k^{\rm sep}$ and choose a
transcendence basis $\mathbf u$ of $K/k$.  For every finite
subextension $L_0/k$ of $L/k$,
\[
 [L_0:k]=[L_0(\mathbf u):k(\mathbf u)]\le [K:k(\mathbf u)]<\infty,
\]
since adjoining indeterminates preserves degree.  Thus $L/k$ is
finite.  As $k^{\rm sep}\subseteq K^{\rm sep}$, the restriction
of $G_K$ to $k^{\rm sep}$ has compact, hence closed, image in $G_k$
with fixed field $L$.  Its index is therefore $[L:k]$ by Galois
correspondence.  The image under the Carlitz character has at most
this index in $\OT^\times$, so it is infinite and Zariski dense in
$\Gm$.)

\emph{The projective parts are independent.}  For $r_i\ge2$ the
projection of $H$ onto $\PGL_{r_i}$ is surjective by
Corollary~\ref{cor:open} and the density argument in the proof of
Theorem~\ref{thm:pure}.  Suppose the image in
$\prod_{r_i\ge2}\PGL_{r_i}(\OmT)$ is proper.  By
Fact~\ref{fact:goursat} applied to these simple groups, two factors
$i\ne l$ are linked by the graph of an isomorphism from the $i$-th
factor to the $l$-th.  This graph
is closed as the image of the algebraic group $H$ under the two-factor
projection \cite[Proposition~1.68]{Mil17}.  By
Fact~\ref{fact:borel-tits} we have $r_i=r_l=h$.  Put
$a=\max(e,0)$ and $b=\max(-e,0)$ for the exponent of this isomorphism.
After conjugation, the projectivizations of $\rho_i^{[p^a]}$ and
$\rho_l^{[p^b]}$ agree on $G_K$, with $\rho_l$ replaced by its
contragredient in the inverse-transpose case.
The representation
$\cT(V)=V^{\otimes h}\otimes(\det V)^{-1}$ factors through $\PGL_h$, so we obtain an
isomorphism of representations of $G_K$ over $\OmT$ between
$\cT(V_i)^{[p^a]}$ and $\cT(V_l)^{[p^b]}$ or $\cT(V_l^\vee)^{[p^b]}$, and,
taking $a,b\ge0$ so that the matrices have entries in $\KT$, the intertwiners
form the extension of scalars of a $\KT$-space on which the determinant does
not vanish identically; as $\KT$ is infinite, there is an invertible
intertwiner $D$ over $\KT$.  The matrix
$Z=\cT(U_{\phi_l})^{p^b}D\,(\cT(U_{\phi_i})^{p^a})^{-1}$ (respectively with
$\cT(U_{\phi_l}^{-\mathsf t})$), where powers of matrices are entrywise, is fixed
by $G_K$, has coefficients in $K$, and satisfies
$\sigma Z=\cA_2Z\cA_1^{-1}$ with $\cA_1=\cT(\cA_{\phi_i})^{p^a}$ and
$\cA_2=\cT(\cA_{\phi_l})^{p^b}$ (respectively $\cT(\cA_{\phi_l}^{-\mathsf t})^{p^b}$),
rational and regular at $t=0$.  By Lemma~\ref{lem:descent},
$Z=\sum_\ell c_\ell Z_\ell$ with rational $Z_\ell$ satisfying the same equation; since
$\det Z\ne0$, the polynomial $\det(\sum_\ell x_\ell Z_\ell)$ is not identically zero,
and as $\QT$ is infinite we find $x_\ell\in\QT$ with $Z_0=\sum_\ell x_\ell Z_\ell$
invertible and $\sigma Z_0=\cA_2Z_0\cA_1^{-1}$.

Compare elementary divisors on the orbit of $\theta$.  The entries of
$\cA_1^{\pm1},\cA_2^{\pm1}$ lie in $\kbar[t,(t-\theta^q)^{-1}]$, so these
matrices are invertible over the local ring at every finite point other than
$\theta^q$.
From $\sigma Z_0=\cA_2Z_0\cA_1^{-1}$, the elementary divisors of $Z_0$
at $P^q$ equal those at $P$ whenever $P\ne\theta$.  Since $Z_0$ is rational, its
elementary divisors vanish at all but finitely many points, and propagating
along the orbit from both ends shows that $Z_0$ is invertible over the local rings
at $\theta$ and at $\theta^q$; so is $\sigma Z_0$ at $\theta^q$.  Hence
$\cA_1$ and $\cA_2$ have the same elementary divisors at $\theta^q$.  The companion
matrix $\cA_{\phi}$ has elementary exponents $(0,\dots,0,1)$ at $\theta^q$, since its
first $r-1$ rows are independent and its determinant has a simple zero there.
Hence $\cT(\cA_\phi)$ has extreme exponents $-1$ and $h-1$, $\cT(\cA_\phi^{-\mathsf t})$
has extreme exponents $1-h$ and $1$, and the entrywise power $p^a$ multiplies all
exponents by $p^a$.  In the first case this forces $a=b$.  In the second it forces
$p^a=(h-1)p^b$ and $p^b=(h-1)p^a$, so $h=2$, where the contragredient is inner.
So after cancelling the common Frobenius power, which is legitimate over the
perfect field $\OmT$, the projective representations of $\rho_i$ and $\rho_l$ are
conjugate: $\rho_l(\gamma)=\omega(\gamma)Q\rho_i(\gamma)Q^{-1}$ with a scalar
character $\omega$.  Taking determinants and using the upper bound step,
$\omega^h=1$, so $\omega$ is trivial on an open subgroup (it is continuous,
since $\omega(\gamma)I=\rho_l(\gamma)Q\rho_i(\gamma)^{-1}Q^{-1}$ with $Q$ over a
finite extension of $\KT$, and it takes values in the finite group of $h$-th
roots of unity), where $\rho_i$ and $\rho_l$
are then isomorphic over $\OmT$.  Lemma~\ref{lem:intertwiner} gives an isogeny
$\phi_i\to\phi_l$, a contradiction.

\emph{Conclusion.}  The image of $H$ in $\prod_{r_i\ge2}\PGL_{r_i}$ is the full
product.  Lifting elements supported in a single factor, whose components in the
other factors are scalars, and taking commutators shows that $H$ contains
$\prod_{r_i\ge2}\SL_{r_i}$, since the commutators of lifts of elements of
$\PGL_h$ generate $\SL_h$.  Together with the density of the common determinant,
$\dim H\ge\sum_i(r_i^2-1)+1$.
\end{proof}

At most one of the $\phi_i$ in Theorem~\ref{thm:E} has rank one, since every Drinfeld
module of rank one over $\kbar$ is isomorphic to the Carlitz module.  For one
module the theorem is $g_*=r^2$, the case $s=1$ of Proposition~\ref{prop:periods}.

\section{The Drinfeld modular function}
\label{sec:modular}

Besides Theorem~A of \cite{Bak26a}, Fact~\ref{fact:pink} and the
results of Sections~\ref{sec:prelim} to~\ref{sec:families}, we use the
analytic description of $\Omega$ and the lattices $A+Az$
\cite[(2.1)--(2.6), (5.1)--(5.2), Proposition~5.4 and
Examples~5.9--5.10]{Gek88}.  For the analytic implicit function theorem
over $\Ci$, apply the inverse function theorem to
$(x,y)\mapsto(x,F(x,y))$ at a point where the derivative in $y$
is invertible, shrinking the ball as in
\cite[Theorem~2.4 and Remark~2.5(d)]{Glo08}.
On the connected normal rigid space $\Omega$, the identity theorem
applies on any nonempty admissible open
\cite[Lemma~2.1.4]{Con99}.

In a pure $d$-dimensional analytic germ, every component cut out by
$\ell$ equations has dimension at least $d-\ell$.  Indeed the local
rings are excellent \cite[Theorem~1.1.3]{Con99}, so this follows on
each component by catenarity and Krull's height theorem
\cite[Tag~0BBZ]{Stacks}.  At a $\Ci$-point of an algebraic variety
the analytic and algebraic local dimensions agree by comparison of
completions \cite[Lemma~5.1.2(2)]{Con99}.

\subsection{Normalized rank-two modules}

For $z\in\Omega$ the lattice $\Lambda_z=A+Az$ is discrete of rank two, and its
Drinfeld module is $\theta+g(z)\tau+\Delta(z)\tau^2$ with $g,\Delta$ analytic on
$\Omega$ and $\Delta$ nowhere zero; $j=g^{q+1}/\Delta$.  Near a given point choose
an analytic $c(z)$ with $c^{q^2-1}=\Delta(z)$, possible because $q^2-1$ is prime
to $p$.  The lattice $c\Lambda_z$ has the module
\[
  \phi_b=\theta+b\tau+\tau^2,\qquad b=b(z)=g(z)c(z)^{1-q},\qquad
  b^{q+1}=j(z),
\]
with the period basis $\lambda=c$, $\mu=cz$.  For $b\in\Ci$ we write $e_b$,
$F_{b,1}$ for the exponential and the quasi-periodic function of $\phi_b$, and
for a period $\omega$ put $\eta_\omega=F_{b,1}(\omega)$, $\eta=\eta_\lambda$,
$\nu=\eta_\mu$.
We use Lemma~\ref{lem:tower} over the coefficient field in question.
For $\phi_b$ the series calculations of Lemma~\ref{lem:anderson}
and the shifted system of Proposition~\ref{prop:system} apply with
$b$ among the coefficient data. The affine change of variables is
over $\kbar(b,\alpha)$, and the convergence and inverse calculations
use only $\kappa_2=1$ and the prescribed marking. In
Lemma~\ref{lem:change}(a)--(b) one includes the coefficients of
any morphism and its target in the coefficient field, as is clear
from the substitution and elimination in \eqref{eq:rec}.
From Remark~\ref{rem:legendre} we use only the determinant identity.
Indeed, for $c_0^{q-1}=-1$ the quotient
$\det U_{\phi_b}/(c_0G_C)$ is fixed by $\sigma$ and nonzero by
Lemma~\ref{lem:tower}(a), hence lies in $\QT^\times$ by
Lemma~\ref{lem:fixed}.

\begin{lemma}
\label{lem:normalized}
Let $z\in\Omega$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\End(\phi_{b(z)})=A$ if and only if $z$ is not quadratic over $k$.
\item For non-quadratic $z,z'\in\Omega$ the modules $\phi_{b(z)}$, $\phi_{b(z')}$
are isogenous if and only if $z'=\gamma z$ for some $\gamma\in\GL_2(k)$.
\item If $z$ is not quadratic, then $b(z)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:normal}(b), whose proof of the last assertion uses only
Fact~\ref{fact:unif}(b) and so applies over $\Ci$, $E_{\phi_b}$ is the
stabilizer of $k+kz$ in $\Ci$.
If
$x\notin k$ stabilizes it, then $x=a+\beta z$ and $xz=c'+dz$ with $a,\beta,c',d\in k$
and $\beta\ne0$, so $\beta z^2+(a-d)z-c'=0$; conversely, if $z$ is quadratic,
$k(z)$ stabilizes $k+kz$.  If $E_{\phi_b}=k$, then $\End(\phi_b)=A$, since it is
integral over the integrally closed ring $A$.  This gives (a).  By
Fact~\ref{fact:unif}(b), isogenous modules have homothetic rational period
spaces, and $x(k+kz)=k+kz'$ means $z=\gamma z'$ with $\gamma\in\GL_2(k)$; this gives
(b).  If $b=0$, then $\phi_b=\theta+\tau^2$ has endomorphisms by $\mathbb F_{q^2}$
(Proposition~\ref{prop:counter1}), so $z$ is quadratic by (a).
\end{proof}

Write $U_b=(\bG_\lambda\ \bG_\mu)$, with $\bG=(f^{(1)},f^{(2)})^{\mathsf t}$ for
$\phi_b$, and $\cA_b=\begin{pmatrix}0&1\\t-\theta^q&-b^q\end{pmatrix}$.  Then
$\sigma U_b=\cA_bU_b$, and by Lemma~\ref{lem:anderson}(d), with $e_b(\omega)=0$,
\begin{equation}\label{eq:Ub-theta}
  U_b(\theta)=\begin{pmatrix}\eta&\nu\\-\lambda-b\eta&-\mu-b\nu\end{pmatrix},
  \qquad k\bigl(b,U_b(\theta)\bigr)=k(b,\lambda,\mu,\eta,\nu).
\end{equation}

\emph{Continuation in the coefficient.}  The coefficients $c_l(b)$ of
$e_b(x)=\sum_lc_l(b)x^{q^l}$ are determined by
$(\theta^{q^l}-\theta)c_l=bc_{l-1}^q+c_{l-2}^{q^2}$, and the series converge locally
uniformly in $b$.  Indeed, for $B>0$ put $M_l=\sup_{|b|\le B}|c_l(b)|$, with
$c_0=1$ and $c_{-1}=0$.  Since $|\theta^{q^l}-\theta|=q^{q^l}$ for $l\ge1$, the
recursion gives $M_l\le q^{-q^l}\max(BM_{l-1}^q,M_{l-2}^{q^2})$.  Put
$\gamma_l=q^{-l}\log_qM_l$, with $\log_q0=-\infty$, and
$\beta=\log_q^+(B)/(q-1)$.  Then
$\gamma_l\le-1+\max(q^{-l}\log_q^+B+\gamma_{l-1},\gamma_{l-2})$, and induction on
$l\ge1$, from $\gamma_0=0$ and $\gamma_{-1}=-\infty$, gives $\gamma_l\le\beta(1-q^{-l})-\lceil l/2\rceil$, so
$\gamma_l\le\beta-\lceil l/2\rceil$.  Hence $\sum_lM_lR^{q^l}$ converges for
every $R>0$, so $\sum_lc_l(b)x^{q^l}$ converges uniformly on $|b|\le B$,
$|x|\le R$.  As each $c_l$ is a polynomial in $b$, the map
$(b,x)\mapsto e_b(x)$ is analytic.  Since $\partial_xe_b(x)=1$, a period $\omega$ of $\phi_b$
continues by the implicit function theorem to an analytic family $\omega(b')$ of
periods of $\phi_{b'}$ for $b'$ near $b$.  Since
$f_\omega(t)=\sum_lc_l(b)\omega^{q^l}/(\theta^{q^l}-t)$ for $|t|<|\theta|$, the
twisted functions $f^{(j)}_{\omega(b')}$, $j\ge1$, depend analytically on $b'$,
uniformly on the closed disc of radius $|\theta|$.  Consequently the estimate in
the proof of Proposition~\ref{prop:system}(b) holds uniformly for $b'$ near $b$,
and the branch of the system $\sigma U=\cA_{b'}U$ defined by the local Frobenius
continuation at the parameter $b'$ is $U_{b'}$, built from the continued periods,
since $U_{b'}$ is a solution within $M_{b'}^{-1/(q-1)}$ of the seed for $b'$
near $b$, and the proof of Proposition~\ref{prop:system}(b) shows that the
solution in that ball is unique.  In detail, with $M_{b'}$, $\Delta_{b'}$ and
the seed $H_{b'}$ at the parameter $b'$ as in that proof, and $H=H_b$: the norm
$\|U_{b'}-H_{b'}\|$ tends to $\|U_b-H\|<M_b^{-1/(q-1)}$ as $b'\to b$, by the
uniform dependence just stated, and $M_{b'}$ depends continuously on $b'$, so
$\|U_{b'}-H_{b'}\|<M_{b'}^{-1/(q-1)}$ for $b'$ near $b$.  The estimate in that
proof gives $\|g_{b'}-H_{b'}\|\le\|\Delta_{b'}\|<M_{b'}^{-1/(q-1)}$ for the
branch $g_{b'}$.  So the two solutions $U_{b'}$ and $g_{b'}$ of
$g=\cA_{b'}^{-1}\sigma g$ are at distance less than $M_{b'}^{-1/(q-1)}$, and by
the uniqueness proved there they coincide.

\begin{lemma}
\label{lem:legendre2}
Put $L=\lambda\nu-\mu\eta$.  Then $L=\det U_b(\theta)=\kappa\pit$ with
$\kappa\in\kbar^\times$, and for two modules $\phi_b,\phi_{b'}$ the quotient
$\det U_b/\det U_{b'}$ lies in $\QT^\times$.  If the period basis is continued
analytically as $b$ varies, $\kappa$ is locally constant.
\end{lemma}

\begin{proof}
The first equality is \eqref{eq:Ub-theta}.  By Remark~\ref{rem:legendre},
$\det U_b=c_0Q_b(t)G_C$ with $c_0^{q-1}=-1$ and $Q_b\in\QT^\times$; evaluating at
$\theta$ gives $L=-c_0Q_b(\theta)\pit$ with $Q_b(\theta)\in k^\times$.
Fix $c_0$ once for the neighbourhood. Along the continued periods
the entries of $U_{b'}$ vary continuously in the Gauss norm
by uniform convergence on the larger closed disc above.
Thus $\det U_{b'}/(c_0G_C)$ varies continuously in the Gauss field,
since the divisor is fixed and nonzero. Each quotient lies in
$\QT^\times$ after shrinking so that the determinants remain
nonzero. Every nonzero polynomial over $\Fq$ has Gauss norm one,
and the same holds for each nonzero rational function over $\Fq$.
Distinct elements of $\QT$ therefore have distance one.
It follows that $Q_{b'}=Q_b$ near $b$, and hence that $\kappa$
is locally constant.
\end{proof}

\subsection{The jet of the modular function in period coordinates}

\begin{lemma}
\label{lem:deform}
There are $A_b(u),B_b(u)\in k(b)[[u]]$ with $A_b(0)=1$, $B_b(0)=0$, $[u]A_b=0$ and
$[u]B_b=-1$, such that for every period $\omega$ of $\phi_b$, continued
analytically,
\[
  \omega(b+u)=A_b(u)\,\omega+B_b(u)\,\eta_\omega .
\]
\end{lemma}

\begin{proof}
Write $f_{\omega(b+u)}(t)=\sum_{m\ge0}F_m(t)u^m$ for the generating function of the
continued period on $\phi_{b+u}$.  Its coefficient twist sends $u^a$ to $u^{qa}$, so
the identity $(t-\theta)f_\omega=bf^{(1)}_\omega+f^{(2)}_\omega$ of
Lemma~\ref{lem:anderson}(b) on $\phi_{b+u}$ gives
\[
  (t-\theta)F_m=b\,\mathbf 1_{q\mid m}F_{m/q}^{(1)}
  +\mathbf 1_{q\mid m-1}F_{(m-1)/q}^{(1)}+\mathbf 1_{q^2\mid m}F_{m/q^2}^{(2)},
\]
and for $m\ge1$ the indices on the right are smaller than $m$.  By induction,
each positive twist of each $F_m$ is a combination of positive twists of
$F_0=f_\omega$ with coefficients rational in $t$ and $b$ over $k$ and regular at
$t=\theta$, and each $F_m$, $m\ge1$, is $(t-\theta)^{-1}$ times such a
combination.  The function
$(\theta-t)f_{\omega(b+u)}(t)=\omega(b+u)+(\theta-t)\sum_{l\ge1}c_l(b+u)\,
\omega(b+u)^{q^l}/(\theta^{q^l}-t)$ is analytic in $(t,u)$ near $(\theta,0)$, so
its Taylor coefficients in $u$ may be evaluated at $t=\theta$.
Since $\omega=\lim_{t\to\theta}(\theta-t)f_\omega(t)$, the coefficient of
$u^m$ in $\omega(b+u)$ is the value at $\theta$ of $(\theta-t)F_m$, a $k(b)$-linear
combination of values $F_{b,j}(\omega)=f^{(j)}_\omega(\theta)$, $j\ge1$.  These lie in
$k(b)\omega+k(b)\eta_\omega$, by Lemma~\ref{lem:anderson}(d) and the twists of the
identity above at $t=\theta$, and the coefficients do not depend on $\omega$.  For
$m=1$, $(t-\theta)F_1=F_0^{(1)}$, which gives $[u]\omega(b+u)=-\eta_\omega$.
\end{proof}

For $q=2$ the recursion gives $F_2=bF_0^{(2)}/((t-\theta)(t-\theta^q))$ and
$[u^2]B_b=-b^2/(\theta^q-\theta)$, while for $q>2$, $F_2=0$; the extra term in
characteristic two is genuine, and the proof does not use its vanishing.

Put $X=\eta/\lambda$, $R=\lambda^2/(s_0L)$ and $T_b(u)=B_b(u)/A_b(u)=-u+O(u^2)$.
Applying Lemma~\ref{lem:deform} to $\lambda$ and $\mu$ and taking the ratio gives
\begin{equation}\label{eq:ratio}
  z(b+u)-z(b)=\frac{L}{\lambda^2}\,\frac{T_b(u)}{1+XT_b(u)},\qquad
  \frac{dz}{db}=-\frac{L}{\lambda^2}\ne0 ,
\end{equation}
so $b\mapsto z(b)=\mu(b)/\lambda(b)$ is a local analytic isomorphism.  For $z'$
near $z$ the period basis $c(z'),c(z')z'$ of $\phi_{b(z')}$ is near
$(\lambda,\mu)$, so by the uniqueness in the implicit function theorem it is
the continued basis at $b(z')$, and $z(b(z'))=z'$; hence $z\mapsto b(z)$ and
$b\mapsto z(b)$ are inverse local branches, and $b$ is a local analytic
coordinate on $\Omega$.

\begin{proposition}
\label{prop:jet}
Let $T_b^{-1}$ denote the compositional inverse and define $C_\ell(b)$ by
\[
 (b+T_b^{-1}(V))^{q+1}=b^{q+1}+\sum_{\ell\ge1}C_\ell(b)V^\ell .
\]
Then $C_\ell(b)\in k[b]$ and for every $m\ge1$
\[
 J_m(z)=R^mP_m(b,X),\qquad
 P_m(b,X)=\sum_{\ell=1}^m\binom{m-1}{\ell-1}C_\ell(b)X^{m-\ell}.
\]
The coefficient of $X^{m-1}$ is $-b^q$. Thus the degree in $X$ is
$m-1$ over the rational function field $k(b)$ and at every
specialization with $b\ne0$. At $b=0$ the first $q$ polynomials
vanish and $P_{q+1}(0,X)=1$. For $m\ge q+1$ the degree there is at
most $m-q-1$, with equality precisely when $\binom{m-1}{q}\ne0$ in $k$
(taking the degree of zero to be $-\infty$).
In particular $J_1=-b^qR$. As functions on $\Omega$, all $J_m$
are algebraic over $k(j,J_1,J_2)$.
\end{proposition}

\begin{proof}
In the recursion of Lemma~\ref{lem:deform}, positive twists introduce
only denominators $t-\theta^{q^a}$ with $a\ge1$. For the untwisted
residue the factor $t-\theta$ cancels. At $t=\theta$ the reduction
to $\omega,\eta_\omega$ uses $f_\omega^{(2)}(\theta)=-\omega-b\eta_\omega$
and solves each twisted equation for its highest twist, of coefficient
one. Thus the coefficients of $A_b,B_b$ can be taken in $k[b]$.
Division by $A_b$ and reversion of $T_b$ use only the units $1$ and
$-1$ as constant and linear coefficients, respectively.
Put $w=z+\epsilon/s_0$ and let $u$ be the corresponding increment of $b$.  By
\eqref{eq:ratio}, $\epsilon/s_0=(L/\lambda^2)T/(1+XT)$ with $T=T_b(u)$, that is,
$T=R\epsilon/(1-XR\epsilon)$.  Hence
$j(w)=(b+T_b^{-1}(T))^{q+1}=b^{q+1}+\sum_\ell C_\ell(b)\,(R\epsilon)^\ell
(1-XR\epsilon)^{-\ell}$, and the coefficient of $\epsilon^m$ is
$R^m\sum_\ell\binom{m-1}{m-\ell}C_\ell X^{m-\ell}$.  Since $J_m(z)$ is the coefficient
of $\epsilon^m$ in $j(z+\epsilon/s_0)$, this proves the formula.
The term $\ell=1$ gives $C_1=-b^q$. At $b=0$ the quadratic term
computed after Lemma~\ref{lem:deform} vanishes even for $q=2$.
Thus $T_0^{-1}(V)=-V+O(V^3)$ and
$(T_0^{-1}(V))^{q+1}=V^{q+1}+O(V^{q+3})$.
This gives the asserted bound and equality criterion. More precisely,
the degree is $m-\ell$ for the least $1\le\ell\le m$ with
$\binom{m-1}{\ell-1}C_\ell(0)\ne0$, and the polynomial is zero if
there is no such index. In particular $J_1=J_2=0$ there, whereas
$J_{q+1}=R^{q+1}$ and $J_{q+2}=R^{q+2}X$ recover $R$
algebraically and then $X$, since $q+1=1$ in $k$.

On a nonempty coordinate disc with $b\ne0$, we have
\[
 R=-J_1/b^q,\qquad X=(C_2(b)-J_2/R^2)/b^q,\qquad b^{q+1}=j .
\]
Here $R\ne0$ by Lemma~\ref{lem:legendre2}. Thus $J_m$ is algebraic
over the restriction of $k(j,J_1,J_2)$ to the disc. Restriction to
meromorphic germs is injective by the identity theorem at the start
of this section. Clear denominators and apply the same theorem to
the resulting analytic identity on $\Omega$.
\end{proof}

For $1\le m<q$ the formula is $J_m=-b^qR^mX^{m-1}$; so for $q>3$,
$J_1J_3=J_2^2$, and the higher Hasse derivatives are not independent.

\begin{lemma}
\label{lem:coord}
Let $n\ge0$, let $z\in\Omega^n$ be free, and take $m_i\ge2$.
Write $\mathcal J_i=(j(z_i),J_1(z_i),J_{m_i}(z_i))$,
$\mathbf P_i=(b_i,\lambda_i,\mu_i,\eta_i,\nu_i)$ and
$L_i=\kappa_i\pit$ as in Lemma~\ref{lem:legendre2}. Then
\[
 \kbar(\pit,z,\mathcal J_1,\dots,\mathcal J_n)^{\rm alg}
 =\kbar(\pit,\mathbf P_1,\dots,\mathbf P_n)^{\rm alg}.
\]
On the variety $\lambda_i\nu_i-\mu_i\eta_i=\kappa_i\Pi$ restrict
to $\Pi\prod_i(b_i\lambda_i)\ne0$. In the target restrict to
$\Pi\prod_i(j_iJ_{1,i})\ne0$, with $j_i,J_{1,i}$ the corresponding
output coordinates. Between these opens the map
\[
  \alpha\colon\bigl((\mathbf P_i)_i,\Pi\bigr)\longmapsto
  \Bigl(\Pi,\ \bigl(\mu_i/\lambda_i,\ b_i^{q+1},\ -b_i^qR_i,\
  R_i^{m_i}P_{m_i}(b_i,\eta_i/\lambda_i)\bigr)_i\Bigr),
  \qquad R_i=\frac{\lambda_i^2}{s_0\kappa_i\Pi},
\]
with $s_0=1$ or $-\Pi$ according to the normalization, is finite
and sends the actual tuple to $(\pit,z,\mathcal J)$. In particular
\[
 \trdeg_k k\bigl(\pit,(b_i,U_{b_i}(\theta))_{i=1}^n\bigr)
 =\trdeg_k k(\pit,z,\mathcal J_1,\dots,\mathcal J_n).
\]
For $n\ge1$ one may omit $\pit$ on the period side of both equalities.
For $n=0$ the map is the identity on $\Gm$, and omitting $\pit$
on that side would lower its transcendence degree from one to zero.
\end{lemma}

\begin{proof}
The inverse steps are $b_i^{q+1}=j_i$, $R_i=-J_{1,i}/b_i^q$,
$\lambda_i^2=s_0\kappa_i\Pi R_i$, $P_{m_i}(b_i,X_i)=J_{m_i,i}/R_i^{m_i}$, which is an
equation of degree $m_i-1\ge1$ in $X_i$ with invertible leading coefficient, and
$\mu_i=z_i\lambda_i$, $\eta_i=X_i\lambda_i$, $\nu_i=z_i\eta_i+\kappa_i\Pi/\lambda_i$.
Over the target open, adjoining $b_i$ is integral and
$b_i^{-1}=b_i^q/j_i$. Thus $R_i$ is a unit. Adjoining $\lambda_i$
is integral and $\lambda_i^{-1}=\lambda_i/(s_0\kappa_i\Pi R_i)$.
By Proposition~\ref{prop:jet} the coefficients of $P_{m_i}$ are
regular here and division by $-b_i^q$ makes the equation for $X_i$
monic. All remaining coordinates are given by the displayed
substitutions. These finitely many integral generators prove
finiteness, including for $p=2$. The actual point belongs to the
opens by Lemmas~\ref{lem:normalized}(c) and~\ref{lem:legendre2}.
The parametrizations agree by \eqref{eq:ratio} and
Proposition~\ref{prop:jet}, with the $\kappa_i$ locally constant.
The inverse steps give the field equality, and \eqref{eq:Ub-theta}
gives the equality of degrees. For $n\ge1$ use
$\pit=(\lambda_1\nu_1-\mu_1\eta_1)/\kappa_1$.
For $n=0$ only $\Pi$ remains, and $\pit$ is transcendental by
Theorem~\ref{thm:A}(i) for the Carlitz module.
\end{proof}

In characteristic two the step $\lambda_i^2=s_0\kappa_i\Pi R_i$ is purely inseparable;
only its finiteness is used.

\subsection{Joint monodromy}

\begin{lemma}
\label{lem:pgl2-graph}
Let $\Omega'$ be an algebraically closed field of characteristic $p$ and
$\alpha$ an automorphism of the abstract group $\PGL_2(\Omega')$ whose graph is
Zariski closed.  Then, after composing with an inner automorphism and possibly
replacing $\alpha$ by $\alpha^{-1}$, $\alpha$ is $g\mapsto g^{[p^e]}$ for some $e\ge0$.
\end{lemma}

\begin{proof}
The nontrivial elements of order $p$ are the nontrivial unipotent elements; each
fixes a unique point of $\PP^1(\Omega')$, and its centralizer is the root group at
that point.  So $\alpha$ permutes the root groups, which gives a permutation $\pi$ of
$\PP^1(\Omega')$ with $\alpha(g)\pi(x)=\pi(gx)$.  After an inner automorphism $\pi$
fixes $\infty,0,1$.  The translations show that $\pi$ is additive on $\Omega'$ and
the diagonal group that it is multiplicative; so $\pi|_{\Omega'}$ is a field
automorphism $\varsigma$, and since $\PGL_2$ acts faithfully on $\PP^1$, $\alpha$ is
entrywise $\varsigma$.  The graph of $\varsigma$, the intersection of the graph of
$\alpha$ with the product of the translation groups, is closed in $\Aff^2$ and not
dense, since it has one point over each first coordinate; so a nonzero polynomial
relation $\sum c_{ab}x^a\varsigma(x)^b=0$ holds on $\Omega'$.  By the linear
independence of distinct characters of $\Omega'^\times$, two of the characters
$x^a\varsigma(x)^b$ coincide, so $\varsigma(x)^d=x^c$ for nonzero integers $c,d$,
which we may take coprime because $\Omega'^\times$ is divisible.  Comparing orders of
roots of unity of prime order $\ell\ne p$ shows that $c$ and $d$ are prime to every
such $\ell$, so they are $\pm$ powers of $p$; and $c/d<0$ is impossible because
$\varsigma$ is additive.  So $\varsigma(x)=x^{p^e}$ with $e\in\mathbb Z$.
\end{proof}

\begin{proposition}
\label{prop:monodromy}
Let $n\ge0$ and let $z\in\Omega^n$ be free, $b_i=b(z_i)$, and let $K\subset\Ci$ be finitely
generated over $k$ and contain the $b_i$.  Let $H$ be the identity component of the
Zariski closure of the image of $G_K$ in $\prod_i\GL_2(\KT)$ on the Tate modules of
the $\phi_{b_i}$. Then
\[
 \dim H=D=\trdeg_{\Ci(t)}\Ci(t)\bigl(U_{b_1},\dots,U_{b_n}\bigr)
 =\begin{cases}0& n=0,\\3n+1& n\ge1.\end{cases}
\]
\end{proposition}

\begin{proof}
For $n=0$ the empty product is the trivial group and the field of
functions is $\Ci(t)$ itself. Assume henceforth that $n\ge1$.
By Lemma~\ref{lem:normalized} the $\phi_{b_i}$ have endomorphism
ring $A$ and are pairwise non-isogenous. By Fact~\ref{fact:pink}
each $\rho_i(G_K)$ is open in $\GL_2(\OT)$. Write
$\rho=(\rho_i)_i$ and take the identity component $H$ over $\OmT$.
Put $\Gamma=\rho^{-1}(H(\OmT))$. It has finite index since there
are finitely many components. It is closed since polynomial
equations over $\OmT$ are continuous on $\KT$-points, and hence
open since its complement is a finite union of closed cosets.
Each $\rho_i(\Gamma)$ is compact of finite index in $\rho_i(G_K)$
and by the same argument is open in $\GL_2(\OT)$. It is Zariski
dense in $\GL_2$ by the product-of-infinite-sets argument in
Theorem~\ref{thm:pure}. Thus $H$ projects onto every $\GL_2$
and its projective image is a subdirect product of the simple
groups $\PGL_2(\OmT)$. Here and for the two-factor projections
we use closedness of the image \cite[Proposition~1.68]{Mil17}.
By Lemmas~\ref{lem:legendre2} and~\ref{lem:tower}, the quotients
of determinants of the comparison matrices are fixed under
$G_K$, so $\det\rho_i=\det\rho_l$ on $G_K$ for all $i,l$.

If the projective image of $H$ is proper, Fact~\ref{fact:goursat}
gives a pair with closed graph. By Lemma~\ref{lem:pgl2-graph},
after possibly interchanging $i,l$, there are $e\ge0$ and
$Q\in\GL_2(\OmT)$ such that for every $\gamma\in\Gamma$
\[
 [\rho_l(\gamma)]=[Q\rho_i(\gamma)^{[p^e]}Q^{-1}]
 \quad\text{in }\PGL_2(\OmT).
\]
The function $\upsilon(M)=(\tr M)^2/\det M$ is invariant under
scalars and conjugation and commutes with entrywise Frobenius.
If $e>0$, all its values on $\rho_l(\Gamma)$ lie in
$\KT^p=\Fq((t^p))$. By openness choose a sufficiently large
$a$ prime to $p$ with $D_a=\diag(1+t^a,1)\in\rho_l(\Gamma)$.
Then $\upsilon(D_a)=4+t^{2a}/(1+t^a)$. For $p\ne2$ its first
nonconstant exponent $2a$ is prime to $p$. For $p=2$ the
coefficient at the odd exponent $3a$ is one. Both contradict
membership in $\KT^p$. Thus $e=0$ and on $\Gamma$ we have
$\rho_l(\gamma)=\omega(\gamma)Q\rho_i(\gamma)Q^{-1}$ for a
scalar character $\omega$. The common determinant gives
$\omega^2=1$. The matrix
$\omega(\gamma)I=\rho_l(\gamma)Q\rho_i(\gamma)^{-1}Q^{-1}$
varies continuously over a finite extension of $\KT$ containing
the entries of $Q$. Its image is finite, so $\ker\omega$ is
open in $\Gamma$ and hence in $G_K$. Applying
Lemma~\ref{lem:intertwiner} on this kernel gives an isogeny,
a contradiction.

Hence the projective image is the full product, and as at the end of the proof of
Theorem~\ref{thm:E}, $H\supseteq\SL_2^n$.  The common determinant on $\rho(\Gamma)$ contains the determinants
of all sufficiently small diagonal perturbations of the identity
in the first projection, hence is Zariski dense in $\Gm$.
So $H=\{(g_i):\det g_1=\dots=\det g_n\}$ and
$\dim H=3n+1$.  By Lemma~\ref{lem:orbit}, $D\ge3n+1$; and by
Lemma~\ref{lem:legendre2} the $n-1$ quotients $\det U_{b_i}/\det U_{b_1}$ lie in
$\QT$, which gives $D\le4n-(n-1)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:F}}

\begin{lemma}
\label{lem:all-loci}
Let $B\subset\Ci$ be an algebraically closed field, $W\subseteq\Ci^n$ open, and
$G\colon W\to\Ci^N$ analytic; put $x=(z,G(z))$ for a point $z\in W$, and
$X=\Loc_B(x)$.  Suppose that the germ at $z$ of $\{w:(w,G(w))\in X\}$ has dimension
$\dim X-N$.  Then for every irreducible variety $V$ over $B$ containing $x$, every
local irreducible component through $z$ of $\{w:(w,G(w))\in V\}$ has dimension
$\dim V-N$.
\end{lemma}

\begin{proof}
Replace $V$ by its Zariski closure.  A locally closed $V$ is open
in its closure and contains $x$, so this preserves its dimension
and its germ at $x$.

Put $d=\dim V$.  Since $B$ is algebraically closed, $V_{\Ci}$ is
integral of dimension $d$.  At its closed point $x$, let $R$ and
$S$ be the algebraic and analytic local rings, respectively.  The
ring $R$ is a universally catenary local domain of dimension $d$,
being the local ring at a closed point of an integral variety over
a field.  Its completion is equidimensional by
\cite[Tags~0AW6 and~0AW1]{Stacks}, applied to the minimal prime
$(0)$.  By \cite[Lemma~5.1.2(2)]{Con99}, $\widehat S\simeq\widehat R$.
Completion preserves local dimension, so
$\dim S=\dim\widehat S=d$.

For each minimal prime $\mathfrak q$ of $S$, faithful flatness gives
a prime of $\widehat S$ above it.  A minimal prime $\mathfrak Q$
contained in that prime still contracts to $\mathfrak q$.  Hence
\[
 d=\dim(\widehat S/\mathfrak Q)
 \le\dim(\widehat S/\mathfrak q\widehat S)
 =\dim(S/\mathfrak q)\le d,
\]
where the middle equality uses completion of the quotient.
Thus the analytic germ is pure of dimension $d$.  Cutting it by
the $N$ equations $y_i-G_i(w)=0$ gives, by projection to $w$, the
incidence germ for $V$.  The height bound at the start of this
section gives dimension at least $d-N$ on every component.

For the reverse bound, $X\subseteq V$ and the local ring of $V$ at
the generic point of $X$ has dimension $c=d-\dim X$.  Choose a
system of $c$ parameters there.  On a Zariski open neighbourhood
of that generic point in $V$ defined over $B$, they are regular
and cut out $X$ setwise.
Indeed, locally at the generic point their ideal is contained in
the ideal of $X$ and contains a power of it.  Both inclusions hold
on such a neighbourhood by clearing finitely many denominators.
It contains $x$ by the definition of $\Loc_B(x)$, and the inclusions
persist after extension to $\Ci$ and passage to analytic germs.

Take any irreducible component of the incidence germ for $V$ through
$z$, of dimension $e$.  The $c$ functions pulled back along the
graph vanish at $z$.  Their zero germ on this component has dimension
at least $e-c$ by the same height bound and is contained in the
incidence germ for $X$.  The hypothesis gives
$e-c\le\dim X-N$, or $e\le d-N$, proving equality.
\end{proof}

In Theorem~\ref{thm:F} the input tuple has length $n\ge1$.  The selected
output subtuple in part (a) can have length zero.

\begin{proof}[Proof of Theorem~\ref{thm:F}]
(a) Let $b_i=b(z_i)$ and $Y_i=U_{b_i}(\theta)$, let
$\xi=(\theta,b_1,\dots,b_n,Y_1,\dots,Y_n)$ and $X=\Loc_{\Fq}(\xi)$.  The direct sum of the
systems $\sigma U=\cA_{b_i}U$ has good marking $\theta$, its branch value is
$(Y_i)_i$, and its branch at nearby parameters is the continued comparison
(Proposition~\ref{prop:system} and the continuation paragraph above).  By
Proposition~\ref{prop:monodromy}, $D=3n+1$, and \eqref{eq:frob-main} gives
\begin{equation}\label{eq:modular-exact}
  \trdeg_kk(b,Y_1,\dots,Y_n)=3n+1+p,
\end{equation}
where $p$ is the local dimension at $\xi$ of the incidence
$\cI_X=\{x\in X_\theta:Y(x)=U_{b(x)}(\theta)\}$.  The projection to the
$b$-coordinates identifies $\cI_X$ with $\{b'\text{ near }b:(\theta,b',U_{b'}(\theta))
\in X\}$.  Near $\xi$ the fibre $X_\theta$ agrees, as a reduced germ, with
$X'=\Loc_{\kbar}(b,Y)$: every component of $X_\theta\otimes\kbar$ through $\xi$
contains $X'$, and all have dimension $\dim X-1=\dim X'$.

Let $Z_*=\Loc_{\kbar}(\pit,z,\mathcal J(z))$ and $P_*=\Loc_{\kbar}(\mathbf P,\pit)$.
In the following comparison restrict $P_*$ and $Z_*$ to the source
and target opens of Lemma~\ref{lem:coord}, respectively, and $X'$
to the corresponding open under \eqref{eq:Ub-theta} and
$\Pi=(\lambda_1\nu_1-\mu_1\eta_1)/\kappa_1$.
These restrictions preserve the germs at the actual points.
By
\eqref{eq:Ub-theta} and Lemma~\ref{lem:legendre2}, $X'$ and $P_*$ correspond under
an invertible algebraic change of coordinates.  By Lemma~\ref{lem:coord}, $\alpha$
maps $P_*$ into $Z_*$, is finite, and $\dim P_*=\dim Z_*$; so $P_*$ is a component of
$\alpha^{-1}(Z_*)$, and every component of $\alpha^{-1}(Z_*)$ through the actual point
contains its $\kbar$-locus $P_*$, hence equals it.  For $w$ near $z$ let $\mathbf
P(w)$ be the period data of $\phi_{b(w)}$ on the continued branch; then
$\alpha(\mathbf P(w),\pit)=(\pit,w,\mathcal J(w))$ by Proposition~\ref{prop:jet}.
Hence $\{w:(\pit,w,\mathcal J(w))\in Z_*\}=\{w:(\mathbf P(w),\pit)\in P_*\}$ near
$z$, which is the image of $\cI_X$ under the local isomorphism $b\mapsto w$ of
\eqref{eq:ratio}.  With Lemma~\ref{lem:coord} we obtain
\begin{equation}\label{eq:modular-exact2}
  \trdeg_kk(\pit,z,\mathcal J(z))=3n+1+\dim_z\{w:(\pit,w,\mathcal J(w))\in Z_*\}.
\end{equation}
By Lemma~\ref{lem:all-loci} with $B=\kbar$ and $G(w)=(\pit,\mathcal J(w))$, every
irreducible $V$ over $\kbar$ containing $(z,\pit,\mathcal J(z))$ has every local
incidence component of dimension $\dim V-(3n+1)$.  For a subtuple $F$ of length $N$
and an irreducible $Z$ containing $(z,F(z))$, apply this to the cylinder over $Z$ in
the omitted coordinates, of dimension $\dim Z+3n+1-N$, whose incidence is that of
$Z$.  Taking $Z=\Loc_{\kbar}(z,F(z))$ gives $\trdeg_kk(z,F(z))=N+\dim_z\{\dots\}\ge N$.

(b) If all $z_i\in\kbar$, then $Z_*$ lies in $\{w=z\}$, so the incidence in
\eqref{eq:modular-exact2} is the point $z$, and $\trdeg_kk(\pit,\mathcal J(z))=3n+1$.
By Lemma~\ref{lem:coord}, $\kbar(\pit,b_i,R_i,X_i:i)^{\rm alg}=
\kbar(\pit,\mathcal J(z))^{\rm alg}$, so the $3n+1$ numbers $\pit,b_i,R_i,X_i$ are
algebraically independent.  Let $1\le a<b'$.  By Proposition~\ref{prop:jet},
$J_a^{b'}/J_{b'}^a=P_a(b,X)^{b'}/P_{b'}(b,X)^a$, a rational function of $X$ over
$k(b)$ whose numerator and denominator have degrees $(a-1)b'$ and $(b'-1)a$, which
differ; so it is not constant, and $X$ is algebraic over $k(b,J_a,J_{b'})$.  Since
$P_a(b,X)\ne0$, $R$ is algebraic over $k(b,X,J_a)$, and $b$ is algebraic over
$k(j)$.  Hence $\kbar(\pit,j(z_i),J_{a_i}(z_i),J_{b_i}(z_i):i)$ has transcendence
degree $3n+1$, and its $3n+1$ generators are algebraically independent.
\end{proof}

For $n=1$ and $z\in\Omega$ algebraic and non-quadratic over $k$,
Theorem~\ref{thm:F}(b) gives independence of $\pit,j(z)$ and
the two values $J_a(z),J_b(z)$ for any $1\le a<b$. Under the same hypotheses,
\cite[Theorem~A(i)]{Bak26b} gives independence of
$\pit,u(z),E(z),g_{\rm mod}(z),h_{\rm mod}(z)$ by dropping the
algebraic coordinate $z$ from its degree bound. In that normalization
$u(z)=1/\eC(\pit z)$, $E$ is the false Eisenstein series, and
\[
 g_{\rm mod}=\pit^{1-q}g,\qquad
 h_{\rm mod}^{q-1}=-\pit^{1-q^2}\Delta .
\]
Indeed, scaling $A+Az$ by $\pit$ conjugates its module by
multiplication by $\pit$. With $\pit$ included these changes
preserve transcendence degree.

\section*{Version note}

Versions~1, 1.1 and~1.2 appeared under the title \emph{Schanuel-type theorems
for Drinfeld modules of every rank at the infinite place}.
Version~1 (December 14, 2026) used the theorem, lemma and proposition labels
now used for Theorems~\ref{thm:B} and~\ref{thm:F}, Lemmas~8.1, 8.2, 8.3,
8.5, 8.6 and~8.8 and Propositions~8.4 and~8.7.  Versions~1.1 and~1.2
(December 15 and 16, 2026) called them claims.  Version~1.1 also reworded
the description of \cite{BNS26}.

In Version~2, Theorems~\ref{thm:E} and~\ref{thm:F} explicitly require
nonempty input, and the last assertion of Proposition~\ref{prop:jet}
explicitly concerns functions on $\Omega$.  The proofs of
Proposition~\ref{prop:system}(b), Lemma~\ref{lem:relative},
Lemma~\ref{lem:normal}(d) and the surjectivity step in the proof of
Theorem~\ref{thm:pure} are written out in more detail, and further steps are
written out in Sections~\ref{subsec:rank-one} and~\ref{subsec:joint-kummer},
in the proofs of Lemma~\ref{lem:no-cross} and Theorem~\ref{thm:E}, and in
Section~\ref{sec:modular};
Fact~\ref{fact:goursat} is given a proof; a sentence on the matrices
$\cA_1,\cA_2$ in the proof of Theorem~\ref{thm:E} is corrected, with no
change to the argument; the hypotheses of Pink's theorem are stated as they
are used (Fact~\ref{fact:pink}); and the numbers $d_*$ and $R_*$ are described
after Theorem~\ref{thm:D}.  In Section~\ref{subsec:related} the account of
\cite{CP12} is corrected, since its theorems, with the appendix by Conrad,
make no separability hypothesis on the endomorphism field (the same
correction is made after Proposition~\ref{prop:periods}); the discussion of
families now credits Papanikolas's theorem and the work on $t$-motives with
complex multiplication; the paragraph on characteristic zero is updated; and
a sentence on the finite places, which is not used here, is removed.  The
descriptions of the rank-one case and of Theorem~\ref{thm:C} in the abstract
are made precise, and further locators are given for references used in the
proofs. References to \cite{Bak26a} use the Version~2 manuscript,
whose Appendix~E contains the proof of Theorem~A.

Version~3 writes out a convergence estimate, adds exact locators and
corrects the description of \cite{CPTY10}; no result changes.

Version~3.1 corrects the description of the conjecture of \cite{Den95},
whose arguments are algebraic over $\ki$; no result changes.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}